\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.25in,textheight=8.65in,centering,headheight=14pt,headsep=22pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,longtable,array,enumitem,microtype}
\usepackage{fancyhdr,titlesec}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={Cases of the Agashe--Ribet--Stein Conjecture},pdfauthor={Hernandez Juan}}
\fancypagestyle{firstpage}{\fancyhf{}\fancyhead[RO]{\thepage}}
\titleformat{\section}{\normalfont\large\scshape}{\thesection}{1em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries}{\thesubsection}{1em}{}
\titleformat{\subsubsection}{\normalfont\normalsize\itshape}{\thesubsubsection}{1em}{}
\titlespacing*{\section}{0pt}{3.0ex plus .6ex minus .3ex}{1.5ex plus .2ex}
\titlespacing*{\subsection}{0pt}{2.4ex plus .5ex minus .2ex}{.9ex plus .2ex}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\newcommand{\Gm}{\mathbb G_m}
\newcommand{\Ga}{\mathbb G_a}
\newcommand{\calO}{\mathcal O}
\newcommand{\calH}{\mathcal H}
\renewcommand{\SS}{\mathrm{SS}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Jac}{Jac}

\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\im}{im}

\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\diag}{diag}
\newcommand{\Ha}{\mathrm{Ha}}

\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.4em,itemsep=.2ex,topsep=.6ex}
\setlist[itemize]{leftmargin=1.7em,itemsep=.2ex,topsep=.6ex}

\begin{document}

\thispagestyle{firstpage}
\begin{center}
{\large\scshape Cases of the Agashe--Ribet--Stein Conjecture\par}
\vspace{1.5em}
{\scshape Hernandez Juan\par}
\vspace{.6em}
{November 20, 2026\par}
\end{center}
\vspace{1.6em}
\begin{list}{}{\setlength{\leftmargin}{.35in}\setlength{\rightmargin}{.35in}}
\item[]
\textsc{Abstract.}
We prove the Agashe--Ribet--Stein inequality for optimal elliptic
curves over \(\Q\) at every prime \(p\geq5\), at \(p=3\) when
\(v_3(N)\leq4\), and at \(p=2\) when \(v_2(N)\leq3\), where
\(N\) is the conductor.
\end{list}
\vspace{1em}

\section{Introduction}\label{intro:section}

Let \(E/\Q\) be an elliptic curve of conductor \(N\), and let
\(\pi:J_0(N)\to E\) be an optimal quotient, meaning that
\(\ker\pi\) is connected.  The modular parametrization
\[
 \varphi:X_0(N)\longrightarrow E,\qquad
                  P\longmapsto\pi([P]-[\infty]),
\]
has degree \(m_E\).  Let \(f\) be the normalized weight-two newform
attached to \(E\).  Its congruence number \(r_E\) is the largest
positive integer \(r\) for which an integral Fourier cusp form
\(g\), Petersson orthogonal to \(f\), satisfies \(f\equiv g\pmod r\)
coefficient by coefficient.  Both invariants belong to the optimal
quotient at its conductor level; this is the convention of
\cite[\S1]{CK04} and \cite[\S2.1]{ARS12}.

The comparison of these invariants arose from the study of modular
parametrizations and congruence primes.  Zagier \cite{Zag85}
related the degree of a parametrization to periods and the Petersson
norm, and discussed the congruence interpretation of the projection
onto an elliptic factor.  The divisibility argument attributed there
to Ribet was developed through integral Hecke algebras and their
idempotents.  Cojocaru and Kani \cite[Theorem 1.1 and \S2]{CK04}
gave a proof of
\[
                              m_E\mid r_E.
\]
Their argument compares the denominator of the same rational
idempotent in the endomorphism ring of \(J_0(N)\) and in the integral
Hecke algebra.  At prime level, the corresponding equality of these
denominators also gives equality of the two invariants.

A second approach compares integral differential lattices.
Abbes and Ullmo \cite[\S\S1,3]{AU96} studied congruences in the
Fourier lattice and in the cotangent space of the N\'eron model of
\(J_0(N)\).  Their comparison proved that the Manin constant is a
unit at every prime of good reduction and established the Manin
conjecture for odd squarefree conductor.  Edixhoven's work on minimal
and stable models \cite{Edi90}, and subsequently on integral
structures in weight two \cite{Edi06}, made the geometry of the
special fibre central to these questions.  In particular, Fourier
integrality at \(\infty\) can be expressed as a condition along one
vertical component, whereas the N\'eron lattice imposes a global
integrality condition.  This distinction is especially visible at
the small primes, where wild stabilizers and weight-one forms affect
the comparison.

Frey and M\"uller asked whether \(m_E=r_E\) in general
\cite[Question 4.4]{FM99}.  Agashe, Ribet and Stein answered this
negatively and proposed a conductor bound for the discrepancy
\cite[\S2.1]{ARS12}.  Their examples include an optimal curve of
conductor \(54\) with \((m_E,r_E)=(2,6)\), and one of conductor
\(242\) with \((m_E,r_E)=(16,176)\).  They proved that
\(v_p(m_E)=v_p(r_E)\) whenever \(v_p(N)\leq1\), and related the
discrepancy to failures of multiplicity one in the modular Jacobian
\cite[Theorem 2.1 and Proposition 2.3]{ARS12}.  Their proposed
bound is the following, with \(v_p(p)=1\).

\begin{conjecture}[Agashe--Ribet--Stein]\label{intro:ars}
 For every optimal elliptic curve \(E/\Q\) of conductor \(N\)
 and every prime \(p\),
 \begin{equation}\label{intro:ars-bound}
             v_p(r_E/m_E)\leq
                       \left\lfloor\frac{v_p(N)}2\right\rfloor .
 \end{equation}
\end{conjecture}

This is \cite[Conjecture 2.2]{ARS12}, with an equivalent integer
right side.  The examples just given attain this bound at \(3\)
and \(11\), respectively.  The result of this paper is:

\begin{theorem}\label{intro:main}
 Let \(E/\Q\) be an optimal elliptic curve of conductor
 \(N\), with modular degree \(m_E\) and congruence number
 \(r_E\).  Inequality \eqref{intro:ars-bound} holds in
 each of the following cases:
 \begin{enumerate}
 \item \(p\geq5\);
 \item \(p=3\) and \(v_3(N)\leq4\);
 \item \(p=2\) and \(v_2(N)\leq3\).
 \end{enumerate}
\end{theorem}

The prime-to-\(p\) part of \(N\) is arbitrary in each case.
Throughout the paper \(d=v_p(N)\) is the conductor exponent,
and \(\delta=v_p(\Delta_{\min}(E))\) is the valuation of the
minimal discriminant.  For \(p\geq5\), one has \(d\leq2\);
the depth-two argument therefore completes all such primes.

\begin{corollary}\label{intro:global}
 If \(16\nmid N\) and \(243\nmid N\), then
 Conjecture~\ref{intro:ars} holds for \(E\) at every prime.
 Equivalently,
 \[
               \frac{r_E}{m_E}\ \bigm|\
                    \prod_{p\mid N}p^{\lfloor v_p(N)/2\rfloor}.
 \]
\end{corollary}

\begin{proof}
The two hypotheses place the small primes in the ranges of
Theorem~\ref{intro:main}.  Its first assertion covers every other
prime.  Since \(m_E\mid r_E\), the local inequalities are equivalent
to the displayed divisibility.
\end{proof}

To describe the differential comparison used in the proof, put
\(R=\Z_p\) and let \(S\subset S_2(\Gamma_0(N),\Q_p)\) be the
full \(R\)-lattice defined by integral Fourier coefficients at
\(\infty\).  We identify \(g\in S\) with
\(g(q)\,dq/q\).  Let \(i:E\hookrightarrow J_0(N)\) be the
polarized dual of \(\pi\), and let \(\omega_E\) be a N\'eron
differential.  The Manin constant \(c_E\) is defined by
\(\pi^*\omega_E=c_Ef(q)\,dq/q\).  Projection onto the line of
\(f\), together with \(\pi i=[m_E]\), gives
\begin{equation}\label{intro:lattice-identity}
                  i^*S=\frac{m_E}{c_Er_E}R\omega_E.
\end{equation}
We prove this identity in Lemma~\ref{prelim:lattice}.  It makes
\eqref{intro:ars-bound} equivalent to
\[
           p^{\lfloor d/2\rfloor}c_Ei^*S
                          \subseteq R\omega_E.
\]
Thus the relevant denominator is that of the projection of the
entire Fourier lattice onto the original elliptic direction.

Work on the Manin constant provides related integral comparisons.
Agashe, Ribet and Stein \cite{ARS06} established several bounds and
integrality results for the constant.  \v{C}esnavi\v{c}ius
\cite{Ces18Manin} proved the Manin conjecture in the semistable
case.  \v{C}esnavi\v{c}ius, Neururer and Saha
\cite[Theorem 5.15 and Proposition 6.2]{CNS24} proved canonical
integrality of normalized newform differentials and compared
canonical and N\'eron lattices through rational singularities.
These results supply integral-model tools for the present argument.
Recent work also treats adjacent comparisons: Hamidi
\cite[Theorems A and B]{Hamidi26} bounds localized congruence--modular
exponent ratios by a multiplicity-one defect; Jeon and Kwon
\cite{JK26} study degree divisibility and old homomorphism lattices
at higher levels; and the preprint of Chi, Liu and Nie
\cite[Theorem 1.1]{CLN26} states the general Manin-constant theorem.
Here \(c_E\) is retained in \eqref{intro:lattice-identity}, and the
proof constructs the required inclusion for every element of \(S\).

The local arguments begin with global old differentials.  An
old differential has zero pullback by \(i\), so it can be subtracted
from a given element of the Fourier lattice.  At odd conductor
depth two, intersection theory bounds its vertical poles on a fine
cyclic model.  Divided pullback from depth one identifies the whole
polar sheaf.  A Rosenlicht differential with the prescribed
restrictions then lifts to a global old differential.  For
\(p\geq5\), retaining all components of a full level-three marking
gives a trace of degree \(24\), which is a unit at \(p\).
At \(3\), the descent instead uses residues and the nodal special
fibre of the coarse depth-one model.

At ternary conductor depth three, the possible discriminant
valuations are \(3,5,9,11\).  Canonical orders and the original
good-reduction scaling treat the latter two.  For the first two,
explicit normalizations locate all positive-genus components of the
supersingular domains.  Proper de Rham pairings compute their
contributions.  The calculation at \(\delta=3\) includes the
fractional deformation of the cubic centers, its full polar trace,
and the common third coefficient of the target translation.
Global Cartier and Hecke relations, followed by the oriented Igusa
Artin--Schreier class and its relative boundary, annihilate the
resulting principal parts.  At ternary depth four, the proof
identifies the components supporting the elliptic quotient and
evaluates the remaining trace by a global meromorphic primitive
on the Igusa quotient.

At two, the depth-two construction lifts the two forms arising
from weight-one doubling and uses their stack canonical orders to
descend an old differential to the coarse model.  The depth-three
argument combines the four-branch local model with an explicit
integral comparison at level \(40\).  A residue-matched old lift
controls the poles, and the cotangent pairing with the local
unipotent Picard groups supplies the last factor of two.  All
these constructions use the fixed quotient \(E\), its N\'eron
differential, and the full lattice \(S\).

\begin{proof}[Proof of Theorem~\ref{intro:main}]
The cases \(v_p(N)\leq1\) are
\cite[Theorem 2.1]{ARS12}.  Theorem~\ref{odd:large-primes}
treats all the remaining primes \(p\geq5\).
At three, Theorems~\ref{odd:three-depth-two},
\ref{three:main}, and \ref{four:main} treat conductor
depths two, three, and four, respectively.
At two, Theorems~\ref{two:depth-two} and
\ref{two:depth-three} treat depths two and three.
Their lattice conclusions imply
\eqref{intro:ars-bound} by Lemma~\ref{prelim:lattice}
and \eqref{prelim:exact-ars}.
\end{proof}

\section{Congruence numbers and differential lattices}\label{prelim:section}

We first relate the original congruence number to the pullback of the
entire Fourier-integral lattice.  All the local arguments in this paper
will be applied to that lattice.

\subsection{The original lattice}

Let \(f=\sum_{n\geq1}a_nq^n\) be the normalized newform associated with
the optimal elliptic quotient \(\pi:J_0(N)\to E\).  Put
\[
 S_{\Z}=\left\{\sum_{n\geq1}b_nq^n\in S_2(\Gamma_0(N),\Q):
                    b_n\in\Z\text{ for every }n\right\}.
\]
We identify a cusp form \(g\) with the differential \(g(q)\,dq/q\).
The Petersson orthogonal complement of \(\Q f\) is defined over \(\Q\);
write it as \(W\).  In the notation of \cite[\S2.1]{ARS12},
\begin{equation}\label{prelim:congruence}
 r_E=\#\bigl(S_{\Z}/(\Z f+(S_{\Z}\cap W))\bigr).
\end{equation}
The quotient is cyclic.  This will also follow from the proof below.

Fix a prime \(p\), and initially let \(R=\Z_p\) and \(K=\Q_p\).
Write \(S=S_{\Z}\otimes_{\Z}R\).  Equivalently, \(S\) is the lattice
of rational weight-two cusp forms over \(K\) whose expansion at the
original cusp \(\infty\) belongs to \(R[[q]]\).  A finite unramified
extension of \(R\), or the completed strict henselization when local
coordinates are needed, may be used throughout: all lattice inclusions
under consideration descend by faithful flatness.

Let \(i:E\hookrightarrow J_0(N)\) be the dual of \(\pi\), using the
canonical principal polarizations.  Let \(\omega_E\) be a N\'eron
differential, and define the Manin constant by
\begin{equation}\label{prelim:manin}
 \pi^*\omega_E=c_E f(q)\frac{dq}{q}.
\end{equation}
Changing the sign of \(\omega_E\) changes the sign of \(c_E\), which is
irrelevant to every valuation below.  We use the known integrality
\(c_E\in\Z\setminus\{0\}\); see \cite[\S1]{CNS24}.

\begin{lemma}\label{prelim:lattice}
 With the preceding definitions,
 \begin{equation}\label{prelim:lattice-identity}
       i^*S=\frac{m_E}{c_Er_E}\,R\omega_E .
 \end{equation}
\end{lemma}

\begin{proof}
Let \(\varphi:X_0(N)\to E\) be the modular parametrization obtained
from \(\pi\) by sending the cusp \(\infty\) to the origin.  Its norm
and Picard pullback are \(\pi\) and \(i\), respectively.  The
norm--pullback identity for a finite map of curves gives
\(\pi i=[\deg\varphi]=[m_E]\).

The rational endomorphism
\[
                e=\frac{1}{m_E}i\pi
                  \in\End(J_0(N))\otimes\Q
\]
is an idempotent fixed by the Rosati involution.  On complex
holomorphic differentials, the polarization pairing is the Petersson
Hermitian pairing.  Thus \(e^*\) is the orthogonal projection onto
the line \(\Q f\), and \(\ker(i^*)=W\).  Both statements are rational
and therefore remain valid over \(K\).

Write \(g=\alpha(g)f+w\), where \(w\in W\otimes K\).  Since the first
Fourier coefficient of \(f\) is \(1\),
\(S\cap Kf=Rf\).  Projection consequently induces an isomorphism
\[
       S/(Rf+(S\cap(W\otimes K)))\ \simeq\ \alpha(S)/R.
\]
The image \(\alpha(S)\) is a rank-one fractional ideal of \(R\)
containing \(R\), so the right side is cyclic.  Its length is
\(v_p(r_E)\) by \eqref{prelim:congruence}; hence
\(\alpha(S)=r_E^{-1}R\).
Finally \eqref{prelim:manin} and \(\pi i=[m_E]\) give
\(i^*f=(m_E/c_E)\omega_E\).  Applying this to the decomposition of
\(g\) proves \eqref{prelim:lattice-identity}.
\end{proof}

In particular, for a nonnegative integer \(a\), the ARS bound
\(v_p(r_E/m_E)\leq a\) is equivalent to
\begin{equation}\label{prelim:exact-ars}
                   p^a c_E i^*S\subseteq R\omega_E .
\end{equation}
In several cases we prove the stronger assertion
\begin{equation}\label{prelim:sufficient}
                   p^a i^*S\subseteq R\omega_E ,
\end{equation}
which implies
\begin{equation}\label{prelim:valuation}
 v_p(c_Er_E/m_E)\leq a,\qquad v_p(r_E/m_E)\leq a.
\end{equation}
The first inequality is stronger than the required ARS inequality.
This distinction keeps the Manin constant in the comparison.

\subsection{Canonical and N\'eron lattices}

For a proper normal flat curve \(\mathcal X/R\) with smooth generic
fibre \(X\), let \(\omega_{\mathcal X/R}\) denote its relative
dualizing sheaf.  When \(\mathcal X\) is regular, this is invertible.
For a normal model it is understood as the rank-one reflexive
dualizing sheaf.  Let \(\mathcal J\) be the N\'eron model of \(\Jac(X)\),
and write
\[
 \calH_X=H^0(\mathcal J,\Omega^1_{\mathcal J/R})^{\mathrm{inv}}
            \subset H^0(X,\Omega^1_{X/K})
\]
for its invariant differential lattice.

We shall use the following precise comparison from
\cite[Proposition 6.2]{CNS24}.  If \(R\) is an excellent discrete
valuation ring, \(\mathcal X/R\) is proper, normal and flat with
geometrically irreducible smooth generic fibre, and its special fibre
has a smooth point, then
\begin{equation}\label{prelim:canonical-inclusion}
       \calH_X\subseteq H^0(\mathcal X,\omega_{\mathcal X/R}).
\end{equation}
Equality holds if and only if \(\mathcal X\) has rational
singularities; in this case its relative Picard identity component
is the N\'eron identity component.  In particular equality holds
for a regular model.  The smooth-point hypothesis will always be
provided by a smooth outer cusp or a smooth point of a
multiplicity-one outer component.

\begin{lemma}\label{prelim:trace}
 Let \(g:Y\to X\) be a finite morphism of smooth proper curves over
 \(K\).  Canonical trace maps \(\calH_Y\) into \(\calH_X\).
 Also \(i^*\calH_{X_0(N)}\subseteq R\omega_E\).
\end{lemma}

\begin{proof}
The Picard pullback \(g^*:\Jac(X)\to\Jac(Y)\) extends to a
homomorphism of N\'eron models.  Its cotangent map is
\(\Tr_g:H^0(Y,\Omega^1)\to H^0(X,\Omega^1)\), by Serre duality:
its tangent map is pullback on \(H^1(\calO)\).  Pullback of
invariant differentials on N\'eron models preserves their integral
lattices.  This proves the trace assertion with the stated
direction.  The same argument applied to the homomorphism
\(i:E\to J_0(N)\) proves the second assertion.
\end{proof}

For the normal modular model, integrality of the \(q\)-expansion
at \(\infty\) is equivalent to nonnegative differential order on
the irreducible component containing that cusp
\cite[Proposition 2.5]{Edi06}, for arbitrary \(N\).  After adding
prime-to-\(p\) auxiliary level, every outer component with
all-connected \(p\)-power subgroup maps to the original infinity
component.  Pullback is therefore integral on each of these
components.  This is a divisorial assertion on the original model,
followed by pullback, and applies even when the auxiliary marking
space is disconnected.

\subsection{Old differentials and global lifts}

For \(p\mid N\), a differential pulled back from \(X_0(N/p)\) by
either degeneracy map belongs to the \(p\)-old subspace.  Newform
orthogonality and Lemma~\ref{prelim:lattice} give
\begin{equation}\label{prelim:old-killed}
                 i^*\eta_{\mathrm{old}}=0 .
\end{equation}
Equation \eqref{prelim:old-killed} holds for every element of
the characteristic-zero old space, including rational scalar
multiples.  We construct the needed old differentials by globally
lifting their prescribed special-fibre restrictions.

Our convention for the operator \(V_\ell\) is
\[
        (V_\ell g)(q)=g(q^\ell).
\]
The degeneracy map \(\tau\mapsto\ell\tau\) pulls back the
\emph{differential} \(g(q)\,dq/q\) to
\(\ell(V_\ell g)(q)\,dq/q\).  These factors are retained explicitly
when a pullback is divided by \(p\).

\begin{lemma}\label{prelim:rosenlicht-lift}
 Suppose \(\mathcal Z/R\) is a proper flat normal curve whose
 special fibre is a reduced, geometrically connected nodal curve.
 Assume \(H^0(\mathcal Z,\calO_{\mathcal Z})=R\).
 Every Rosenlicht differential on \(\mathcal Z_k\) lifts to
 \(H^0(\mathcal Z,\omega_{\mathcal Z/R})\).
 In particular, for two smooth components meeting at nodes, a
 pair of meromorphic differentials with at most simple poles at
 the nodes and opposite residues there has such a lift.
\end{lemma}

\begin{proof}
The special fibre is proper, geometrically connected and reduced,
so \(H^0(\mathcal Z_k,\calO)=k\).  The exact sequence for
multiplication by a uniformizer on \(\calO_{\mathcal Z}\) then
shows that \(H^1(\mathcal Z,\calO)\) has no torsion.  Relative
duality gives \(H^1(\mathcal Z,\omega_{\mathcal Z/R})=R\).
In the reduction sequence for the dualizing sheaf, the obstruction
to lifting lies in the uniformizer torsion of this last module,
which is zero.

For a nodal fibre, its dualizing sheaf is the sheaf of
Rosenlicht differentials on the normalization: at a node the
two simple-pole residues must sum to zero.  Finally, prescribed
simple-pole residues on a smooth proper component are realizable
exactly when their sum, with residue-field traces, is zero.
This follows from the residue sequence and Serre duality, whose
last map is the sum of residues.  It supplies the pairs asserted
in the lemma.
\end{proof}

\subsection{Trace after a good-reduction extension}

We record a useful normalization for the small-prime arguments.
Suppose \(E\) has potentially good reduction, and put
\(\delta=v_p(\Delta_{\min})\).  Over a finite extension \(L/K\)
where \(E\) has good reduction, choose a minimal good
differential \(\omega_{\mathrm{good}}\).  With the valuation
extended by \(v_p(p)=1\),
\begin{equation}\label{prelim:good-scale}
 \omega_{\mathrm{good}}=a\omega_E,\qquad
                         v_p(a)=\delta/12.
\end{equation}
Indeed an admissible change of Weierstrass coordinates scales
the discriminant by the twelfth power and the invariant
differential by the inverse first power.

For the original parametrization \(\varphi:X_0(N)\to E\), the
map \(i^*\) is its canonical differential trace.  After a
semistable extension and regular resolution, the coefficient
of that trace on the good target is computed from the
nonconstant specialization maps of components.  Components
contracted by \(\varphi\) have no contribution at the generic
point of the target special fibre.  A source bound
\(v_p(\eta)\ge r\), relative to the canonical lattice at all
nonconstant components, consequently gives
\begin{equation}\label{prelim:scalar-rounding}
 i^*\eta=b\omega_E,\qquad v_p(b)\ge r+\delta/12 .
\end{equation}
To see that no ramification factor is suppressed, multiply
\(\eta\) by an element of \(L\) that clears its canonical order
at the relevant generic points.  Finite duality maps the
resulting integral canonical lattice into the integral
canonical lattice of the good target.  Divide by that same
element and then use \eqref{prelim:good-scale}.  This is a
codimension-one calculation, so the proper map may be replaced
by its finite restriction near the generic target point.
The coefficient \(b\) belongs to the original unramified field
\(K\).  Thus \(v_p(b)>-1\) implies \(b\in R\).

We shall also use finite duality in positive characteristic,
where the canonical trace need not be the field trace on
coefficients.  If \(h:C\to D\) is finite between smooth proper
curves, \(P\in C\), \(Q=h(P)\), and \(e_P\) is the local degree,
then projection formula gives the pole estimate
\begin{equation}\label{prelim:trace-poles}
 \Tr_h\bigl(\omega_C(nP)\bigr)
      \subseteq\omega_D\bigl(\lceil n/e_P\rceil Q\bigr)
\end{equation}
locally at \(Q\), with the largest of these bounds when
several points lie above \(Q\).  In fact
\(nP\le h^*(\lceil n/e_P\rceil Q)\), and ordinary canonical
trace preserves regular differentials.  This proof applies
also to inseparable maps.  On a smooth proper curve over an
algebraically closed field, a differential with only one possible
simple pole is regular: the residue theorem makes its sole
residue zero, and the coefficient of a simple pole is that residue.

\section{Odd primes at depth two}\label{odd:section}

This section constructs a global old differential that removes the
polar part of \(pS\).  The construction on a fine model works for
every odd \(p\).  At \(p\geq5\) it descends by a trace of unit degree.
The separate descent needed at \(p=3\) is treated afterwards.

\subsection{The fine cyclic tower}

Write \(N=p^2M\), with \(p\nmid M\), and choose a prime-to-\(p\)
auxiliary level that makes the moduli problem fine.  After an
unramified extension, work on one geometrically connected component
of the resulting proper tame curve \(B/R\).  Let \(\mathcal L\)
be its Hodge bundle, let \(w=\deg(\mathcal L_k)>0\), and let
\(\kappa>0\) be the degree of its reduced cusp divisor.  The
Kodaira--Spencer and Hasse identities give
\begin{equation}\label{odd:degrees}
 2g(B_k)-2=2w-\kappa,\qquad \deg(\SS)=(p-1)w.
\end{equation}

Let \(\mathcal X_1\) and \(\mathcal X_2\) be the normalized compact
fine models obtained by adding cyclic subgroups of order \(p\)
and \(p^2\), respectively.  We use the regular normalized models,
including their normalized cusp charts.  The fine cyclic model is
regular by \cite[Theorem 6.6.1]{KM85}; its compactification is
covered by \cite[Theorem 5.13]{Ces17}.  For a representable tame
moduli problem finite \'etale over the moduli stack of elliptic
curves in characteristic \(p\), the supersingular crossing equation
at depth \(n\) is
\begin{equation}\label{odd:km-crossing}
 (x-y^{p^n})(x^{p^n}-y)
 \prod_{\substack{a+b=n\\a,b\geq1}}
       (x^{p^{a-1}}-y^{p^{b-1}})^{p-1}=0;
\end{equation}
see \cite[Theorem 13.4.7]{KM85}.  The chosen auxiliary level makes
our moduli problem representable, and its prime-to-\(p\) subgroup
and basis markings are finite \'etale on the elliptic locus.
This theorem therefore applies at every odd prime.  At depths
one and two it gives
\begin{equation}\label{odd:fibres}
 (\mathcal X_1)_k=B_{\rm et}\cup B_{\rm conn},\qquad
 (\mathcal X_2)_k=C_0+(p-1)C_1+C_2 .
\end{equation}
The first fibre is nodal.  The reduced components in the second
fibre are smooth copies or Frobenius twists of \(B_k\).
The component \(C_2\) contains the all-connected subgroup and
lies over the original infinity component.

Here is the particular supersingular local information that will
be used.  The completed fine local ring has the form
\(R[[x,y]]/(F)\), with \(F=F_0+pF_1\), \(F_1\) a unit, and
\[
 \overline{F}_0=(x^{p^2}-y)(x-y^{p^2})(x-y)^{p-1}.
\]
The reduced tangent lines are \(y=0\), \(x=0\), and \(x-y=0\).
Thus the three reduced branches meet pairwise transversely at
each supersingular point.  There are no other intersections.
The total space is regular; its maximal ideal is generated by
\(x,y\).  The local equation just displayed is an equation
modulo \(p\), not an assertion that the mixed-characteristic
equation is its product of tangent lines.

Let
\(\beta:\mathcal X_2\to\mathcal X_1\) delete the first isogeny
in the cyclic chain.  Its generic degree is \(p\), and its
component data are
\begin{equation}\label{odd:beta-table}
\begin{array}{c|c|c|c|c}
 \text{component}&\text{image}&
  \text{vertical index}&\text{residual degree}&
  \text{canonical pullback order}\\ \hline
 C_0&B_{\rm et}&1&1&0\\
 C_1&B_{\rm et}&p-1&1&p-2\\
 C_2&B_{\rm conn}&1&p&1 .
\end{array}
\end{equation}
The residual map in the last row is Frobenius.
The different formula of \cite[\S5.9 and Proposition 5.12]{CNS24},
with source and target exchanged, gives orders \(0,p-2,2\) for
the full target projection at depth
two.  Its factorization through \(\beta\) subtracts the pullback
of the lower different, of orders \(0,0,1\), giving the last
column of \eqref{odd:beta-table}.  The different tower formula
used here includes inseparable residue extensions.

All component maps are nonconstant by the ordinary moduli
description, so the proper morphism \(\beta\) is finite.  Above
the generic point of \(B_{\rm et}\), the degree formula reads
\[
                    f_0+(p-1)f_1=p .
\]
Both residual degrees are positive, hence \(f_0=f_1=1\).
The two finite maps between smooth reduced components are
therefore isomorphisms.  We identify both \(C_0\) and \(C_1\)
with the \emph{same} \(B_{\rm et}\) using these actual maps.

\subsection{The integer pole bound}

The intersection matrix on \(\mathcal X_2\), divided by \(w\),
is
\begin{equation}\label{odd:intersection}
 \begin{pmatrix}
 -p(p-1)&p-1&p-1\\
 p-1&-2&p-1\\
 p-1&p-1&-p(p-1)
 \end{pmatrix}.
\end{equation}
Indeed its off-diagonal entries follow from
\eqref{odd:degrees}, and each row has zero product with the
fibre multiplicity vector \((1,p-1,1)\).

\begin{lemma}\label{odd:poles}
 If \(\eta\) is a holomorphic differential on the generic fibre
 of \(\mathcal X_2\), and \(v_2=\ord_{C_2}(\eta)\geq0\), then
 \[
               \ord_{C_0}(\eta)\geq-2,\qquad
               \ord_{C_1}(\eta)\geq-p.
 \]
 Consequently, for \(Y=C_0+C_1\) and \(Z=C_2\),
 \begin{equation}\label{odd:polar-line}
       p\eta\in H^0(\mathcal X_2,\omega_{\mathcal X_2/R}(Y-Z)).
 \end{equation}
\end{lemma}

\begin{proof}
Write \(v_j=\ord_{C_j}(\eta)\) and
\(b=(2g(B_k)-2)/w=2-\kappa/w<2\).
The horizontal part of the divisor of \(\eta\) is effective.
Its intersection with \(C_0\) and \(C_1\) is nonnegative.
Adjunction and \eqref{odd:intersection} therefore give
\begin{align}
 -p(p-1)v_0+(p-1)v_1
       &\leq p(p-1)+b-(p-1)v_2,\label{odd:ineq0}\\
 (p-1)v_0-2v_1
       &\leq 2+b-(p-1)v_2.\label{odd:ineq1}
\end{align}
The inverse of the coefficient matrix on the left has
nonpositive entries.  Multiplication gives
\[
 v_0\geq-2-\frac{b}{p-1}+v_2,\qquad
 v_1\geq-p-b+(p-1)v_2 .
\]
Since \(p\geq3\), the first lower bound is strictly greater
than \(-3\); integrality gives \(v_0\geq-2\).
Substitute this into \eqref{odd:ineq1}.  It yields
\[
               2v_1\geq-2p-b+(p-1)v_2>-2p-2,
\]
so \(v_1\geq-p\).  Multiplication by \(p\) adds the fibre
multiplicities \(1,p-1,1\) to the three orders.  The resulting
orders are at least \((-1,-1,1)\), proving
\eqref{odd:polar-line}.
\end{proof}

\subsection{The polar sheaf and its global sections}

Write \(\omega_2=\omega_{\mathcal X_2/R}\).
Adjunction supplies the polar exact sequence
\begin{equation}\label{odd:polar-exact}
 0\longrightarrow\omega_2(-Z)
 \longrightarrow\omega_2(Y-Z)
 \longrightarrow\omega_Y(-Z)\longrightarrow0.
\end{equation}
Since \(\beta^*B_{\rm et}=C_0+(p-1)C_1\) contains \(Y\),
the restriction of \(\beta\) factors through a map
\(\phi:Y\to B_{\rm et}\).  Its restrictions to both
normalization components are the isomorphisms already fixed.

\begin{lemma}\label{odd:polar-isomorphism}
 Divided pullback by \(\beta\) defines an isomorphism
 \begin{equation}\label{odd:delta}
          \phi^*\omega_{B_{\rm et}/k}
                   \ \xrightarrow{\ \sim\ }\ \omega_Y(-Z).
 \end{equation}
 Every global section on the right is the image of a unique
 \(h\in H^0(B_{\rm et},\omega_{B_{\rm et}/k})\).
\end{lemma}

\begin{proof}
Let \(h\) be a local regular differential on \(B_{\rm et}\).
The pair \((h,0)\) is a dualizing differential on the nodal
special fibre of \(\mathcal X_1\): its residues on both
branches at every node are zero.  Locally lift it to a
section \(\eta_h\) of \(\omega_{\mathcal X_1/R}\).
The table \eqref{odd:beta-table}, and the vanishing of
\(\eta_h\) on \(B_{\rm conn}\), show that
\[
                     \frac{\beta^*\eta_h}{p}
\]
has orders at least \((-1,-1,1)\) on
\((C_0,C_1,C_2)\).  It has no horizontal pole.  Regularity
of the total space and the codimension-one criterion for
a section of an invertible sheaf extend this assertion
over the supersingular closed points.

Changing \(\eta_h\) by \(p\zeta\) changes the divided
pullback by \(\beta^*\zeta\), whose orders are at least
\((0,p-2,1)\).  The change lies in \(\omega_2(-Z)\);
its polar class in \eqref{odd:polar-exact} is zero.
The polar class is therefore independent of the lift.
Multiplication by a local function on \(B_{\rm et}\)
commutes with this construction: lift that function to
the lower nodal model, and use the same independence
calculation to remove the difference between two lifts.
Thus the construction is \(\calO_{B_{\rm et}}\)-linear
and induces an actual sheaf morphism \eqref{odd:delta}.

On each component the exact different orders in
\eqref{odd:beta-table} show that the morphism is generically
nonzero.  The degree of \(\omega_Y\) on that component is
\(2g(B_k)-2+\deg(\SS)\), and the twist by \(-Z\) subtracts
\(\deg(\SS)\).  Both sides of \eqref{odd:delta} consequently
have degree \(2g(B_k)-2\).  The restriction is an isomorphism
on each smooth component.  Its local multiplier is then a
unit on each branch at a node, hence a unit in the nodal
local ring.  This proves the isomorphism on the whole of
\(Y\), including its gluing points.

The normalization sequence for the two copies of
\(B_{\rm et}\), tensored with \(\omega_{B_{\rm et}}\),
identifies a global section of the left side with a pair
\((h_0,h_1)\) of regular differentials whose values agree
along \(\SS\).  Their difference belongs to
\(H^0(B_{\rm et},\omega_{B_{\rm et}}(-\SS))\), which is zero
because
\[
       \deg\bigl(\omega_{B_{\rm et}}(-\SS)\bigr)
                     =(3-p)w-\kappa<0.
\]
Hence \(h_0=h_1\).  Conversely a single \(h\) pulls back
to such a pair, proving the last assertion.
\end{proof}

\begin{proposition}\label{odd:global-correction}
 For every generic holomorphic differential \(\eta\)
 integral on \(C_2\), there is
 \(\eta_h\in H^0(\mathcal X_1,\omega_{\mathcal X_1/R})\)
 such that
 \begin{equation}\label{odd:fine-inclusion}
 p\eta-\frac{\beta^*\eta_h}{p}
              \in H^0(\mathcal X_2,\omega_{\mathcal X_2/R}).
 \end{equation}
\end{proposition}

\begin{proof}
Lemma~\ref{odd:poles} places \(p\eta\) in the middle sheaf
of \eqref{odd:polar-exact}.  Lemma~\ref{odd:polar-isomorphism}
identifies its polar restriction with a unique regular \(h\)
on \(B_{\rm et}\).
Lemma~\ref{prelim:rosenlicht-lift}, applied to the reduced
nodal depth-one fibre, lifts the pair \((h,0)\) to a
\emph{global} canonical differential \(\eta_h\) on
\(\mathcal X_1\).  By its construction in
\eqref{odd:delta}, \(\beta^*\eta_h/p\) has exactly the same
polar restriction as \(p\eta\).  Their difference belongs
to \(H^0(\omega_2(-Z))\), which is contained in
\(H^0(\omega_2)\).
\end{proof}

\subsection{Descent and the primes at least five}

\begin{theorem}\label{odd:large-primes}
 If \(p\geq5\) and \(v_p(N)=2\), then
 \[
            pi^*S\subseteq R\omega_E,\qquad
                     v_p(c_Er_E/m_E)\leq1 .
 \]
 Consequently the Agashe--Ribet--Stein inequality holds
 for every prime \(p\geq5\).
\end{theorem}

\begin{proof}
Add a full level-three marking and retain every determinant
component and every relative-position component of the marking
space.  The generic degree of the forgetful map is
\[
                     |\mathrm{GL}_2(\F_3)|/2=24.
\]
This remains the degree when \(3\mid M\): a generic pair
\((A,C_M)\) has automorphisms \(\{\pm1\}\), and its 48
ordered bases of \(A[3]\) give 24 isomorphism classes.
After an unramified extension, apply
Proposition~\ref{odd:global-correction} on every connected
component of the fine tower.

Let \(g_2,g_1\) be the two marking maps, and
\(\widetilde\beta\) the fine degeneracy map.  For
\(\eta\in S\), the divisorial interpretation of its
original \(q_\infty\)-integrality shows that
\(g_2^*\eta\) is integral on every all-connected outer
component.  Thus the proposition gives, componentwise,
\[
       p g_2^*\eta
          =h+\frac{\widetilde\beta^*h_1}{p},
 \qquad
 h\in H^0(\mathcal X_2,\omega_2),\quad
 h_1\in H^0(\mathcal X_1,\omega_1).
\]
The fine models are regular, proper and have smooth outer
cusps.  Their canonical lattices are their N\'eron
lattices by \eqref{prelim:canonical-inclusion}.

The generic square of marking and degeneracy maps is
Cartesian.  Indeed a level-three basis on a quotient by
a \(p\)-isogeny pulls back uniquely since \(p\) is prime
to \(3\).  The Weil pairing is raised to the \(p\)-th
power, which permutes the determinant components that
we have retained.  The cyclic \(M\)-subgroup is
transported uniquely because \(p\nmid M\).
Finite trace base change therefore gives
\[
       \Tr_{g_2}\widetilde\beta^*
                   =\beta^*\Tr_{g_1}.
\]
Tracing the preceding equality and using
Lemma~\ref{prelim:trace}, we obtain
\[
             24p\eta=h_0+\frac{\beta^*\widetilde h_1}{p},
 \qquad h_0\in\calH_{X_0(N)} ,
\]
where \(\widetilde h_1\) is a generic lower-level
holomorphic differential.  Since \(24\in R^\times\),
\[
                   pS\subseteq \calH_{X_0(N)}+V_{\rm old}.
\]
Apply \(i^*\).  The N\'eron term is integral by
Lemma~\ref{prelim:trace}, and the actual old term
vanishes by \eqref{prelim:old-killed}.  This proves the
first inclusion; Lemma~\ref{prelim:lattice} proves the
valuation bound.

For an elliptic curve over \(\Q\), the conductor exponent
at \(p\geq5\) is at most two.  When it is zero or one,
\cite[Theorem 2.1]{ARS12} gives \(v_p(r_E/m_E)=0\).
When it is two, the preceding bound and the integrality
of \(c_E\) give \(v_p(r_E/m_E)\leq1\).  These are exactly
all the required cases.
\end{proof}

\subsection{Descent at three}\label{odd:three-descent}

The polar construction also proves the depth-two assertion at
three, but its descent must be made on the original coarse
curve.

\begin{lemma}\label{odd:coarse-node-three}
 For \(3\nmid M\), the reduced special fibre of the normal
 model \(X_0(3M)_{\Z_3}\) is nodal.  At a supersingular
 point its two branches are the normalizations of the
 two ordinary components.
\end{lemma}

\begin{proof}
Work over a strictly henselian unramified base.  The
universal full-two depth-one curve
\(X(\Gamma(2)\cap\Gamma_0(3))\) is the integral
split-Cartan conjugate of \(X_0(12)\); the integral
conjugacy is the one in \cite[Example 6.3]{CNS24}.
Its generic genus is zero.  The two reduced special
components are projective lines, meeting at the single
supersingular full-two point.

Let \(H\subseteq S_3\) be the stabilizer of a chosen
tame marking, and take the actual normal proper
\(H\)-quotient.  The action on either ordinary
component function field is faithful.  The associated
vertical extension has ramification index one, so the
two image components still have multiplicity one.
A normal two-dimensional local ring is
Cohen--Macaulay; its special fibre is therefore
Cohen--Macaulay and, being generically reduced, reduced.
Each normalized image component is \(\mathbf P^1\).
Away from their common supersingular point the
quotient is smooth; cusp inertia here is tame and
the normalized cusp charts are smooth.

The generic quotient again has genus zero.  Constancy
of Euler characteristic in a proper flat family gives
\(\chi(\calO_{\rm special})=1\), whereas the normalization
has Euler characteristic two.  The normalization
defect at the only possible singular point is thus
one.  A reduced two-branch curve singularity with
normalization defect one is the node: its completed
local ring consists of the pairs in
\(k[[u]]\oplus k[[v]]\) with equal constant terms.

Prime-to-three subgroup markings deform uniquely
over the completed elliptic deformation.  Hence
the completed coarse ring with any cyclic
\(M\)-marking is precisely the quotient by its
stabilizer \(H\) just considered.  This transfers
the nodal assertion to \(X_0(3M)\).  The argument
uses the actual normal quotient and does not
commute wild invariants with reduction modulo
three.
\end{proof}

\begin{theorem}\label{odd:three-depth-two}
 If \(v_3(N)=2\), then
 \[
                3i^*S\subseteq R\omega_E,
                   \qquad v_3(c_Er_E/m_E)\leq1 .
 \]
\end{theorem}

\begin{proof}
Use the full-two marking on the tame elliptic curve.
The central automorphism \(-1\) is ineffective on its
deformation curve; it has order prime to three.
One may first add full level four to obtain a
representable fine problem, apply
Lemmas~\ref{odd:poles}--\ref{odd:polar-isomorphism},
and descend through the effective kernel on the marking curves
from full-four to full-two level, retaining both determinant
components.  Its order is eight: the matrix kernel has order
sixteen, and its central subgroup \(\{\pm1\}\) acts ineffectively.
This is a tame
quotient and division by eight is permitted.
In particular the polar construction is valid
on the full-two deformation curve.  Only canonical
differentials and even-weight bundles are used
there.  The degree calculation can equivalently
be written with
\(w=(2g(B)-2+\kappa)/2\), so it requires no
descent of an odd-weight Hodge bundle.

For \(g\in S\), the polar section of \(3g\) gives
a unique regular differential \(h\) on the
full-two tame curve \(B\).  The construction is
natural under permutations of the marking, hence
\(h\) is invariant under the relevant marking
group.  It descends as a rational differential
\(h_0\) on the original coarse tame component.
At tame points an invariant regular differential
descends regularly.  At a wild supersingular
point put \(u=\lambda+1\), where \(\lambda\)
is the Legendre parameter.  Parameters for the
quotients by \(C_3\) and \(S_3\), respectively,
are
\[
         z=\frac{2u^3}{u^2-1},\qquad
         j=\frac{u^6}{(u^2-1)^2}.
\]
In characteristic three their valuations and
derivative valuations are
\[
        (e,d_{\rm diff})=(3,4),\qquad (6,7).
\]
For example \(dz/du\) has order four and
\(dj/du\) order seven at \(u=0\); these are
the differents of the separable local
function-field extensions.  If \(h_0\)
has order \(r\) below such a point, the
order of its pullback is \(er+d_{\rm diff}\).
Regularity above therefore implies \(r\geq-1\)
in both cases.  Thus the only possible poles
of \(h_0\) are simple poles at wild
supersingular points.

By Lemma~\ref{odd:coarse-node-three}, these
points are nodes on the original lower-level
fibre.  The residues of \(h_0\) sum to zero.
Choose a differential \(h_1\) on the other
normalization component with the opposite
residue at each node and no other poles.
Lemma~\ref{prelim:rosenlicht-lift} supplies
both this differential and an actual global
canonical lift \(\eta_h\) of the pair
\((h_0,h_1)\) on \(X_0(3M)_R\).

Set
\[
                         \Theta=\frac{\beta^*\eta_h}{3}.
\]
This is a characteristic-zero old differential
at the original level.  Pull it to the full-two
model.  On the two polar branches its polar
class is the same diagonal \(h\) as that of
\(3g\).  More explicitly, compare this lift
with a fine lift of \((h,0)\).  Their difference
reduces to \((0,h_1^{\rm fine})\), so vanishes
on the lower etale branch.  Its divided
pullback has orders at least \((0,1,0)\).
It is canonical and cannot change the polar
class.  Hence \(3g-\Theta\) is canonical
on the full-two model.

At each ordinary vertical generic point the
fine-to-coarse map has vertical index one,
separable residual extension and different
zero.  The preceding integrality therefore
implies nonnegative order on every coarse
vertical component.  The generic differential
is holomorphic, so there is no horizontal
pole.  The codimension-one criterion for the
reflexive dualizing sheaf shows that
\[
       3g-\Theta\in H^0(X_0(9M)_R,\omega).
 \]
By \cite[Theorem 6.12(b)]{CNS24}, this actual
coarse model has rational singularities.
Proposition 6.2 of the same paper identifies
its canonical lattice with its N\'eron lattice.
Apply Lemma~\ref{prelim:trace} and
\eqref{prelim:old-killed} to obtain
\(3i^*g\in R\omega_E\).
Lemma~\ref{prelim:lattice} gives the asserted valuation bound.
\end{proof}

\section{The prime three at conductor depth three}\label{three:section}

Throughout this section \(N=27M\), where \(3\nmid M\).  The elliptic
curve, the quotient, its polarized dual, and the N\'eron differential
are the original \(E,\pi,i,\omega_E\) of Section~\ref{prelim:section}.
In particular \(c_E\) always denotes the Manin constant.  A differential
multiplier of any other map will be denoted by \(\mu\).

\begin{theorem}\label{three:main}
If \(v_3(N)=3\), then
\[
                   3c_Ei^*S\subseteq\Z_3\omega_E .
\]
Consequently \(v_3(r_E/m_E)\leq1\).  This includes all four possible
minimal discriminant valuations
\[
                  v_3(\Delta_{\min})=3,5,9,11.
\]
For the last two valuations the stronger inclusion
\(3i^*S\subseteq\Z_3\omega_E\) holds.
\end{theorem}

We construct an integral old correction and compute its remaining
proper periods.  Throughout these calculations the source is an
arbitrary element of \(S\), paired with the pullback of \(\omega_E\).

\subsection{The marked modular model and the selected diagonal}

We may extend \(\Z_3\) unramifiedly to split the markings and write the
resulting ring as \(R\).  When \(M\) is odd, use the intermediate
auxiliary group
\[
 H_{27M}=\Gamma_0(27M)\cap\operatorname{red}_2^{-1}(A_3).
\]
Its curve has degree two over \(X_0(27M)\); adding full level two
above it has degree three.  When \(M\) is even, choose the component
of the full-two marking through the original infinity cusp.  Its
group is \(\Gamma_0(27M)\cap\Gamma(2)\), and its degree over the
original curve is again two.  There is then no stabilizer of order
three.  Additional full-four rigidification has degree a power of
two and can be removed by trace.  All such unit degrees are retained
until the last step.

Here is the underlying elliptic moduli interpretation.  Start with
\[
 {\mathcal E}_a:\quad v^2=t^3+at^2+t,
 \qquad
 {\mathcal E}'_a={\mathcal E}_a/\langle(0,0)\rangle:
       \quad v^2=t(t-a-2)(t-a+2).
\]
The modular object for the full-two marking is \({\mathcal E}'_a\).
The cyclic \(M\)-subgroup stays on this curve, also when \(M\) is
even.  The selected halving subgroup on \({\mathcal E}_a\)
has nonzero points with coordinate \(t=1\).
In the coordinate above a supersingular point, the original and
auxiliary Tate parameters satisfy \(q_{\rm original}=q_{\rm aux}^2\).

If \(r:X\to X_0(N)\) is this auxiliary map of unit degree
\(h\), set \(i_X=r^*i\) and \(\varphi_X=\varphi r\).  Then
\[
       i_X^*r^*\eta=h\,i^*\eta.
\]
We prove the claimed inclusion on pulled-back elements of \(S\);
the factor \(h\) is a unit and can be cancelled.  Below \(i,\varphi,g\)
denote these pulled-back objects when working on \(X\).  In particular
the Fourier multiplier on the original cusp remains \(c_E\), and
both numerator and denominator acquire the same factor two in every
ratio involving \(d\log j\).

On the original complex modular curve put
\[
 \mathsf U_0=\begin{pmatrix}1&1/3\\0&1\end{pmatrix},
 \qquad \mathsf L_0=\begin{pmatrix}1&0\\-9M&1\end{pmatrix}.
\]
On the marked curves use their lifts
\[
 \mathsf U=\mathsf U_0^4=\begin{pmatrix}1&4/3\\0&1\end{pmatrix},
 \qquad \mathsf L=\mathsf L_0^4
                  =\begin{pmatrix}1&0\\-36M&1\end{pmatrix}.
\]
Both matrices are the identity modulo four.  Their cubes lie in
\(\Gamma_0(27M)\cap\Gamma(4)\), and their commutator is
\[
 \begin{pmatrix}
 1-48M+2304M^2&64M\\1728M^2&1+48M
 \end{pmatrix}
          \in\Gamma_0(27M)\cap\Gamma(4).
\]
They therefore induce commuting automorphisms of order three
on every auxiliary cover used here, and project to the original
\(\mathsf U_0,\mathsf L_0\) actions.  Normalize them by
\[
                   \mathsf S=\mathsf L^M,\qquad
                   \mathsf T=\mathsf U.
\]
They are the two
coordinate deck transformations of the nonbacktracking chain
of three isogenies.  The coordinate norms annihilate the new elliptic
embedding:
\begin{equation}\label{three:old-norms}
 (1+\mathsf S+\mathsf S^2)i=(1+\mathsf T+\mathsf T^2)i=0.
\end{equation}
Indeed each norm is pullback followed by the actual degree-three
old quotient, and the quotient of \(i\) is zero by
\eqref{prelim:old-killed}.

There is one diagonal of this group that fixes \(i\).  Here are details
that also fix the arithmetic normalization.  Let \(\chi\) be the
quadratic character of \(\Q(\sqrt{-3})\).  Twisting \(E\) by \(\chi\)
preserves its conductor.  Away from three the character is unramified.
At three wild inertia acts nontrivially, since otherwise the conductor
exponent of a potentially good two-dimensional representation would
be at most two.  Its determinant is trivial on inertia.  A
one-dimensional wild-invariant space would therefore make both
characters trivial, so its wild-invariant space is zero.  A tame
quadratic twist changes neither that space nor the Swan conductor.
This proves the conductor assertion.

Write \(A=\mathsf T-\mathsf T^2\).  Equation~\eqref{three:old-norms} gives
\(A^2i=-3i\).  The homomorphism \(Ai\), composed with the twisting
isomorphism \(E^\chi\to E\), descends to \(\Q\); its image is the
newform factor of \(f\otimes\chi\).  The partial Fricke \(w_{27}\)
acts on these two rational
newform lines by signs \(\lambda,\lambda'\).  Thus, if
\(\epsilon_0=\lambda\lambda'\),
\[
              2\mathsf Ti=-i+Ai,\qquad
              2\mathsf Si=-i+\epsilon_0Ai.
\]
The group \(\Hom(E,J)\) has no torsion, so cancellation of two shows
that \(\mathsf Si=\mathsf Ti\) or \(\mathsf T^2i\).  One order-three diagonal fixes \(i\),
and the other has zero norm on it.  This uses newform
multiplicity one, as recalled in \cite[\S3]{ARS12},
together with the displayed normalizer identities.

Use the partial Fricke \(w_{27}\), so that even \(M\) causes no problem
with the auxiliary four-marking.  A matrix
\[
 W_{27}=\begin{pmatrix}27a&b\\27Mc&27d\end{pmatrix},
                \qquad 27ad-Mbc=1
\]
satisfies, modulo \(\Gamma_0(27M)\),
\[
 W_{27}\mathsf UW_{27}^{-1}=\mathsf L^M,\qquad
 W_{27}\mathsf LW_{27}^{-1}=\mathsf U^M.
\]
For example the lower-left entry after multiplying the first
conjugate by \(\mathsf L^{-n}\) is divisible by \(27M\) exactly when
\(n=Mc^2=M\pmod3\); the second congruence follows from
\(n=Mb^2=M\pmod3\).  Since \(M^2=1\pmod3\), \(w_{27}\) exchanges
\(\mathsf S,\mathsf T\).  These conjugation relations also hold
on the four-marked curve: their differences lie in
\(\Gamma_0(27M)\), and reduction modulo four puts them in
\(\Gamma(4)\), since \(\det W_{27}=27\) is a unit modulo four.
Choose the primitive cube root \(\zeta_3\) to be the multiplier
of \(\mathsf S\) on the left Kummer function \(u\) in
\eqref{three:kummer}; this action is verified below.

Call the selected diagonal \emph{same} if it multiplies both Kummer
coordinates by \(\zeta_3\), and \emph{opposite} if it multiplies them
by \(\zeta_3,\zeta_3^{-1}\).  Put \(\sigma=1,-1\), respectively.
Denote it by \(\mathsf K=\mathsf S\mathsf T^\sigma\).
The original map satisfies
\begin{equation}\label{three:translations}
 \varphi\mathsf K=\varphi+P_K,\quad 3P_K=0,\qquad
 \varphi w_{27}=\epsilon\varphi+P,\quad \epsilon\in\{1,-1\}.
\end{equation}
The differences are constant because their differentials vanish;
their values at infinity specify the displayed points.
The cusp \(w_{27}(\infty)\) has denominator \(M\) and is rational,
so \(P\in E(\Q)\).  The normalized conjugation gives
\(\epsilon P_K=\sigma P_K\).  In particular \(P_K\ne0\) implies
\(\epsilon=\sigma\).

\subsection{The local chain and its canonical module}

The cyclic-three equation on \({\mathcal E}_a\), in reciprocal
subgroup coordinate \(x\), is
\[
       x^4-6x^2-4ax-3=0.
\]
Put \(y=-3/x\).  The quotient and normalized dual have parameters
\[
       a=\frac{x^3-6x+y}{4},\qquad
       a'=\frac{y^3-6y+x}{4},\qquad xy=-3.
\]
These are the deformation coordinates of the cyclic isogeny, as
follows either from the subgroup calculation in
\cite[Propositions 2.1, 2.3 and Corollary 3.2]{Zhu14}, or from the
following normalized V\'elu expression.  For \(r=1/x\) and
\(F(t)=t^3+at^2+t\), set
\[
 {\mathcal V}_x(t)
 =t+\frac{2F'(r)}{t-r}+\frac{4F(r)}{(t-r)^2}
                         -(-2r+2/r).
\]
The isogeny is
\[
     (t,v)\longmapsto
       \bigl({\mathcal V}_x(t)/x^2,\,
                         v{\mathcal V}'_x(t)/x^3\bigr).
\]
Its differential multiplier is \(x\), its dual multiplier is \(y\),
and their composition is \([-3]\).  Substitution at \(t=1,-1\)
gives \({\mathcal V}_x(1)/x^2=1\) and
\({\mathcal V}_x(-1)/x^2=-1\).  Thus the chosen cyclic-four marking
is transported without exchanging its two halving subgroups.

The completed fine depth-three ring is
\begin{equation}\label{three:fine-ring}
 \begin{split}
 B_0&=R[[x,y]]/(xy+3),\\
 {\mathcal A}&=B_0[z,w]/(P_z,P_w),\\
 P_z&=z^3+xz^2+(x^2-6)z-y,\\
 P_w&=w^3+yw^2+(y^2-6)w-x .
 \end{split}
\end{equation}
It is completed at \((3,x,y,z,w)\).  Each monic cubic selects an
end extension different from the reversing isogeny.  Its rank over
\(B_0\) is nine.  The linear terms in the equations for \(P_z,P_w\)
eliminate \(y,x\), and the maximal ideal is generated by \(z,w\).
The two-dimensional local ring is therefore regular.  The generic
chain interpretation identifies this normal ring with the actual
fine modular normalization.

The following identities will be used repeatedly:
\begin{align}
 u&=\frac{4-(x+z)^2}{1-x^2},&
 v&=\frac{4-(y+w)^2}{1-y^2},&
 u^3&=1-y^2,&v^3&=1-x^2,\label{three:kummer}\\
 z&=\frac{(u-1)^2}{y},&
 w&=\frac{(v-1)^2}{x},&
 P_z'&=-xu^2(z-x),&
 P_w'&=-yv^2(w-y).\nonumber
\end{align}
They are verified by replacing \(z^3,w^3,xy\) using
\eqref{three:fine-ring}; thus every denominator is specified before
reduction.  We fix the chain orientation explicitly.  The original
elliptic curve in the moduli problem is the right endpoint \(E_3\);
the three arrows \(E_3\to E_2\to E_1\to E_0\) have normalized
multipliers \((-3/w,y,z)\).  The first two deletions
\(\gamma(\tau)=9\tau\) leave the left pair \((z,-3/z)\).
The matrices satisfy
\[
 \beta\mathsf T\beta^{-1}
       =\begin{pmatrix}1&4\\0&1\end{pmatrix}
                         \in\Gamma_0(9M)\cap\Gamma(4),
 \qquad \mathsf L\in\Gamma_0(9M)\cap\Gamma(4),
 \qquad \beta(\tau)=3\tau.
\]
Thus the upper-triangular \(\mathsf T\) fixes \(x,y,z\) and
permutes the three right extensions \(w\); the lower-triangular
\(\mathsf S\) fixes \(x,y,w\) and permutes the three left
extensions \(z\).  Since each cubic has degree three, these
actions are nontrivial.  The quotient
\(\mathsf S(u)/u\) is a constant primitive cube root by
\(u^3=1-y^2\) and \(z=(u-1)^2/y\), and
\(\mathsf S(v)=v\).  Reversal by \(w_{27}\) sends
\((x,y,z,w)\) to \((y,x,w,z)\), hence exchanges \(u,v\).
This is reversal on the marked model: the displayed V\'elu
formulas preserve the two halving subgroups, and the reverse
composition \([-3]\) is the identity on the four-marking.
Conjugation therefore gives
\[
        \mathsf S:(u,v)\longmapsto(\zeta_3u,v),\qquad
        \mathsf T:(u,v)\longmapsto(u,\zeta_3v).
\]
All subsequent choices of constants use this \(\zeta_3\).

With \(k=z-x,\ l=w-y\), put
\[
 U_x=(1-x^2)(1-x^2-2xk),\quad
 U_y=(1-y^2)(1-y^2-2yl),\quad
 a=k+4x,\quad b=l+4y .
\]
Then
\begin{equation}\label{three:fibre-factor}
 yU_x=k^2a,\qquad xU_y=l^2b,\qquad
                  -3=\frac{k^2l^2ab}{U_xU_y}.
\end{equation}
Modulo three, with \(D_0=1-k^2l^2\),
\[
 x=\frac{l^2(l+k^3)}{D_0},\quad
 y=\frac{k^2(k+l^3)}{D_0},\quad
 a=\frac{k+l^3}{D_0},\quad b=\frac{l+k^3}{D_0}.
\]
The components are \(C_0=(b)\), \(C_1=(l)\),
\(C_2=(k)\), \(C_3=(a)\), with infinity on \(C_3\), and
\[
                  F=\operatorname{div}(3)=C_0+2C_1+2C_2+C_3.
\]
The two adjacent contacts \(C_0\cap C_1,C_2\cap C_3\) have length
three at each supersingular point; every other contact has length
one.  This follows by setting respectively \(l=0,k=0\) in the
last two equations, and gives the full intersection matrix below.

The monic canonical generator is
\begin{equation}\label{three:canonical-frame}
                 \Omega_{\mathcal A}
                    =\frac{dx/x}{P_z'P_w'} .
\end{equation}
If \(F_0=k^2l^2(k+l^3)(l+k^3)\), its reduction is
\[
                 \overline{\Omega}_{\mathcal A}
                       =-D_0\,\frac{dk}{(F_0)_l}.
\]
To obtain the sign and unit, eliminate \(x,y\) in the two cubics.
Their implicit determinant reduces to \(D_0\), and the mixed
equation \(xy+3\) reduces to \(F_0/D_0^2\).  Differentiating this
equation in \(l\), with \(k\) fixed, before restriction to a
multiple component yields the formula.

\subsection{The original Fourier lattice and a global old correction}

Let \(w_B\) be the degree of the Hodge line on a fine tame component,
and let \(\kappa_B\) be the degree of its cusp divisor.  As in
\eqref{odd:degrees},
\[
          \deg\SS=2w_B,\qquad 2g(B)-2=2w_B-\kappa_B.
\]
The contacts just computed, together with \(F\cdot C_j=0\), give,
after deleting the infinity row and dividing by \(w_B\),
\[
 {\mathcal M}=
 \begin{pmatrix}18&-6&-2\\-6&6&-2\\-2&-2&6\end{pmatrix}.
\]
For a generic holomorphic differential integral at infinity let
\(-x_j\) be its order on \(C_j\), \(j<3\).
Adjunction and the effectiveness of its horizontal divisor give
\[
 {\mathcal M}(x_0,x_1,x_2)^{\mathsf t}
       \leq (18,6,6)^{\mathsf t}+b_B(1,1,1)^{\mathsf t},
                  \qquad b_B=2-\kappa_B/w_B<2.
\]
The inverse matrix is nonnegative: if \({\mathcal M}z\geq0\),
choose a minimum of \(z_j/e_j\), where \((e_0,e_1,e_2)=(1,2,2)\);
the positive omitted infinity intersections rule out a negative
minimum.  Solving the first row of the inverse inequality gives
\(x_0<4\), hence \(x_0\leq3\).  Inverting the remaining two rows
with \(x_0\leq3\) gives \(x_1<6\), hence \(x_1\leq5\).
The last row then gives \(x_2<4\), hence \(x_2\leq3\).
Thus, for every \(g\) in the full Fourier lattice,
\begin{equation}\label{three:pole-bound}
       3g\in H^0\bigl(\omega(W-C_3)\bigr),
                   \qquad W=2C_0+3C_1+C_2.
\end{equation}
This argument applies to all \(g\); no eigenform assumption occurs.

Here is the nonreduced polar calculation needed to turn this estimate
into a global oldform.  Put
\[
 A_0=C_0+2C_1+C_2,\quad Y=C_0+C_1,\quad G=C_2+C_3,
 \quad W=A_0+Y,\quad F=A_0+G,\quad Z=Y\cap G.
\]
Write local equations \(a_0,y_0,g_0\) for these divisors on the
regular surface.  Since \(y_0,g_0\) have no common prime divisor,
\[
 (a_0g_0)\cap(a_0y_0)=(a_0g_0y_0),\qquad
          (a_0y_0):(a_0g_0)=(y_0).
\]
Consequently, for \({\mathcal L}=\omega(W-C_3)\) and
\({\mathcal P}={\mathcal L}|_W\),
\begin{align}
 3\calO_W&\simeq\calO_Y(-F),&
 0\longrightarrow\calO_Z(-A_0)&\longrightarrow
       \calO_W/3\calO_W\longrightarrow\calO_{A_0}\longrightarrow0,
                                                        \label{three:polar-filtration}\\
 3{\mathcal P}&\simeq\omega_Y(-C_2-2C_3),&
 0\longrightarrow\omega_Y(-C_3)|_Z&\longrightarrow
       {\mathcal P}/3{\mathcal P}\longrightarrow
       \omega_{A_0}(Y-C_3)\longrightarrow0.\nonumber
\end{align}
Also \(9\calO_W=0\), and \(\operatorname{length}(Z)=8w_B\).
In particular the embedded term in the second line cannot be
deleted.

Let \(\gamma:X_3\to X_1\) delete the first two isogenies.
The monic frames in \eqref{three:canonical-frame}, or composition
of the two different formulas for one-step deletion, give
\[
 \operatorname{Diff}_{\gamma,\mathrm{vert}}
                =(0,1,3,2),\qquad
       \gamma^*(\text{lower connected component})=C_3 .
\]
For a lower Rosenlicht differential \((h,0)\), lift it to
\(\kappa_0\) and form \(\Theta_h=\gamma^*\kappa_0/3\).
Its orders are at least \((-1,-1,1,2)\).
Changing the lift by \(3\eta\) changes this form by
\(\gamma^*\eta\), which has zero polar class on \(Y\).
It therefore induces an actual sheaf map
\[
 \gamma|_Y^*\omega_B
            \longrightarrow\omega_Y(-C_2-2C_3).
\]
Both component maps \(Y\to B\) are isomorphisms.  The map is
nonzero at their generic points, and on each branch its two line
bundles have the same degree: the contact \(3\SS\) in adjunction
is cancelled by \(\SS+2\SS\).  Its determinant thus has no zero
on either branch, including the contact subscheme.  The map is an
isomorphism on all of \(Y\).  Its global sections are diagonal,
because the difference of the two restrictions lies in
\(H^0(B,\omega_B(-3\SS))=0\).
Every such \(h\) lifts globally by
Lemma~\ref{prelim:rosenlicht-lift}.  Applying this construction
to the polar class of \(9g\) supplies
\[
        \zeta_{\rm str}=9g-\gamma^*\kappa_0/3
                  \in H^0(\omega(-C_2-2C_3)).
\]
Locally its reduction is \(ka^2H_s\Omega_{\mathcal A}\).

At a wild marking point the fine marking action is
\[
             h(t)=\frac{t+3}{1-t}
                      \quad(t=x,y,z,w).
\]
On the lower one-step model its invariants are
\[
 n(x)=\frac{x(9-x^2)}{x^2-1},\quad
 n(y)=\frac{y(9-y^2)}{y^2-1},\qquad n(x)n(y)=-27.
\]
Thus the actual coarse node is
\(R[[n(x),n(y)]]/(n(x)n(y)+27)\), as also proved in
Lemma~\ref{odd:coarse-node-three}.  On its normalized branch,
\(n=t^3/(1-t^2)\), with different four.  The invariant fine
bottom differential therefore descends to a form \(h\) with
at most simple supersingular poles and no cusp poles.
Choose a form \(h'\) on the other lower component whose residues
are the negatives at the paired nodes.  It exists because the
residues of \(h\) sum to zero.  The pair \((h,h')\) is a
Rosenlicht differential.  Its global lift \(\kappa\) defines
\begin{equation}\label{three:actual-correction}
       \zeta=9g-\frac{\gamma^*\kappa}{3}
                  =9g-3V_9\kappa,\qquad i^*\zeta=9i^*g .
\end{equation}
The factor \(3V_9\) is the differential pullback \(9V_9\) divided
by three.

After pullback to the fine model, the difference from \(\kappa_0\)
reduces to \((0,h'_{\rm fine})\).  A logarithmic coarse pole
pulls back with order \(-3+4=1\), so \(h'_{\rm fine}\) is
holomorphic.  The divided pullback of the difference has orders
at least \((0,1,3,1)\).  Hence \(\zeta\) is canonical and has
orders at least one on both \(C_2,C_3\).  Along every vertical
prime the fine/coarse cover has ramification index one and
separable residue extension of degree three; its different there
is zero.  It is free on the generic curve and on the cusp discs.
Canonicality therefore descends at every height-one point and
then by reflexivity to the normal coarse model.  This descent
uses no division by the order of its wild stabilizer.

The precise difference between the two corrections will matter:
\begin{equation}\label{three:weak-strong}
 \zeta=kaH\Omega_{\mathcal A}\pmod3,\qquad
                  H=aH_s+k^2lJ .
\end{equation}
Indeed their coefficient difference lies in \(k^3l{\mathcal A}\),
and, in the reduced equation \(F_0=k^2l^2ab\), units being included
in \(H_s,J\),
\[
        (k^3l,F_0):(ka)=(k^2l,kl^2b).
\]
For an explicit verification, cancel \(k\); after subtracting a
multiple of \(kl^2b\), the product \(a(H-aH_s)\) is divisible by
\(k^2l\).  Since \(a\) is relatively prime to \(k^2l\), its
coefficient is divisible by \(a\), giving the first generator.
The second generator annihilates \(ka\) modulo \(F_0\).
This proves \eqref{three:weak-strong} for the chosen correction.

We may first replace \(g\) by its three-depletion
\(g-V_3U_3g\).  This is Fourier integral, its difference is an
actual oldform, and it does not change \(i^*g\).
If \(\alpha_j,\beta_j\) delete the last and first isogeny,
respectively, the corrected source then also satisfies
\begin{equation}\label{three:old-trace-source}
                  \Tr_{\beta_3}\zeta=-\beta_2^*\kappa .
\end{equation}
This follows by applying trace to \eqref{three:actual-correction}:
the degree-three trace of \(\beta_3^*\beta_2^*\kappa/3\) is
\(\beta_2^*\kappa\), and the trace of the depleted \(g\) is zero.

\subsection{The wild coarse order and its rational resolution}

At a wild point introduce invariant functions
\[
 r_c=-yv/u,\quad s_c=-xu/v,\quad t_c=(y-x)/(uv),\quad
 d_c=s_c-r_c,\quad k_c=t_c-d_c,\quad q_c=k_c^2/3 .
\]
The subscript \(c\) is retained throughout for these coarse functions;
\(R\) remains the coefficient ring, \(K=\operatorname{Frac}(R)\),
and \(S\) the full Fourier lattice.  The identities
in \eqref{three:kummer} give
\[
 r_c s_c=-3,\quad t_c^3=d_c(d_c^2-9),\quad
                 k_c^3+3d_c k_c^2+3d_c^2k_c+9d_c=0.
\]
The function \(q_c\) is integral: on each fine vertical branch
\(v(k_c)\geq1\), whereas the multiplicity of three is at most two.
The invariant order is
\begin{equation}\label{three:coarse-order}
 {\mathcal O}=B'\langle1,k_c,q_c\rangle,\qquad
 B'=R[[r_c,s_c]]/(r_c s_c+3),
\end{equation}
with multiplication
\begin{align}
 k_c^2&=3q_c,&
 k_c q_c&=-3d_c q_c-d_c^2k_c-3d_c, \label{three:coarse-multiplication}\\
 q_c^2&=2d_c^2q_c+(d_c^3-d_c)k_c+3d_c^2.\nonumber
\end{align}
These formulas prove closure and freeness over \(B'\).
They also prove normality.  At a vertical generic point \(d_c\)
is a unit, and the special equations are \(k_c=0\),
\(q_c(q_c+d_c^2)=0\).  At \(q_c=0\) the simple root gives a regular
branch of multiplicity one.  At \(q_c=-d_c^2\), solving for \(q_c\)
gives \(3=k_c^2/q_c\), a regular branch of multiplicity two.
The characteristic-zero curve is smooth, as is seen from
\(t_c^3=s_c^3-r_c^3,\ r_c s_c=-3\).  Thus the order is regular in
codimension one and, being free over the Cohen--Macaulay ring
\(B'\), satisfies \(S_2\).  It is normal.  Its fraction field
has degree three over that of \(B'\): the polynomial for \(k_c\)
is Eisenstein at \(d_c\) after three is inverted.  The actual
degree-three marking action fixes it, so
\({\mathcal O}={\mathcal A}^{\langle h\rangle}\).

We compute its canonical lattice explicitly.  Put
\[
     \mathfrak b=\frac{dr_c}{r_c t_c^2},\qquad
     \mathfrak e=\frac{k_c}{3}\mathfrak b.
\]
For \(f(k_c)=k_c^3+3d_c k_c^2+3d_c^2k_c+9d_c\), one has \(f'=3t_c^2\).
The monic trace-dual test, applied to
\(H=h_0+h_1k_c+h_2k_c^2\), is
\[
       \Tr\!\left(\frac{Hq_c}{f'}\right)
                       =h_0/3-d_c h_1+2d_c^2h_2 .
\]
Thus the allowable numerators have \(h_0\in3B'\), and
\begin{equation}\label{three:coarse-canonical}
 \omega_{\mathcal O}
    =\frac{(3,k_c,k_c^2)}{3t_c^2}\frac{dr_c}{r_c}
    ={\mathcal O}\mathfrak b+{\mathcal O}\mathfrak e
    =B'\langle\mathfrak b,\mathfrak e,q_c\mathfrak b\rangle .
\end{equation}
For example \(k_c\mathfrak e=q_c\mathfrak b\) and
\(q_c\mathfrak e=-d_c q_c\mathfrak b-d_c^2\mathfrak e-d_c\mathfrak b\);
these identities verify the last equality without assuming that
the ring is Gorenstein.

We include a resolution check because this canonical lattice
must be the original N\'eron lattice.  Blow up the maximal
ideal of \({\mathcal O}\).  Its exceptional support is
\(\mathbf P^1_{[r_c:s_c]}\).  In the \(r_c\)-chart put
\(s_c=r_c(1+d), k_c=r_c k,q_c=r_c q\); then \(3=-r_c^2(1+d)\), and the
strict transform has equations
\[
\begin{split}
 k^2+r_c(1+d)q&=0,\\
 kq+r_c d^2k-r_c d(1+d)-r_c^2d(1+d)q&=0,\\
 q^2+dk-2r_c d^2q-r_c^2d^3k+r_c^2d^2(1+d)&=0 .
\end{split}
\]
When \(d\) is a unit the third equation solves for \(k\).
Substitution in the other two leaves
\begin{equation}\label{three:resolution-cubic}
 q^3-r_c d^2q^2+r_c^2d^2\bigl((d+1)^2+1\bigr)q
                                      +r_c d^2(d+1)=0 .
\end{equation}
If also \(d+1\) is a unit, the coefficient of \(r_c\) is a
unit, so \(r_c=q^3\) times a unit and the central exceptional
component has multiplicity six.

At \(d=0\) the tangent equations are
\[
             k^2+r_c q,\quad kq-r_c d,\quad q^2+dk .
\]
Their projective curve is the twisted cubic
\([r_c:k:q:d]=[s^3:s^2t:-st^2:-t^3]\).
Blowing up the point resolves it: on its \(r_c\)-chart the
first and second equations solve the divided \(q,d\) with
unit derivatives; on its \(d\)-chart they solve the divided
\(k,r_c\).  The latter chart has
\(3=\text{unit}\,d^2q_1^6\).
It supplies one multiplicity-two exceptional component.
At \(d=-1\), put \(b=d+1\) and blow up \((r_c,b,q)\).
On the \(r_c\)-chart, \(b=r_c B,q=r_c Q\), the divided equation is
\[
 r_c Q^3-r_c d^2Q^2+r_c d^2(b^2+1)Q+d^2B=0;
\]
its \(B\)-derivative is a unit.  Its fibre is a unit times
\(r_c^4Q(Q+1)^2\).  On the \(q\)-chart the equation becomes
\[
 q\{1-rd^2+r^2d^2(b^2+1)\}+rd^2b_1=0,
\]
Near \(r=0\) the coefficient in braces is a unit, so
\(q=rb_1\) times a unit and
\(3=\text{unit}\,r^5b_1^4\).  On the \(b\)-chart it is
\[
 bq_1^3-brd^2q_1^2+br^2d^2(b^2+1)q_1+rd^2=0,
\]
so \(r=bq_1^3\) times a unit and
\(3=\text{unit}\,b^5q_1^6\).
The locus with \(r\ne0\), including \(r=-1\), is covered
by the preceding \(r_c\)-chart.  The \(s_c\)-chart gives the
reflected calculation.
These charts are regular and cover the exceptional locus.

The exceptional graph consequently has central component \(E_0\),
one arm \(F_0\), and two chains \(L_1,L_2\), \(R_1,R_2\).
Their multiplicities are \(6;2;5,4;5,4\).  All are rational;
their self-intersections are \(-2\), except \(F_0^2=-3\).
For the cycle
\[
                Z_0=3E_0+F_0+2L_1+L_2+2R_1+R_2
\]
the intersections are \((-1,0,0,0,0,0)\).
The addition order
\[
       E_0,F_0,L_1,L_2,R_1,R_2,E_0,L_1,R_1,E_0
\]
builds \(Z_0\) with every intersection of the preceding cycle
with the added component at most one.  In the exact sequence
for adding a rational component \(C\), the kernel is
\(\calO_{\mathbf P^1}(-D\cdot C)\), whose \(H^1\) vanishes
when \(D\cdot C\leq1\).  Induction proves \(H^1(\calO_{Z_0})=0\).
Repeating the same addition order, using \(Z_0\cdot C\leq0\),
proves \(H^1(\calO_{nZ_0})=0\) for every \(n\).
The intersection form is negative definite (its successive
principal minors have signs \(-,+,-,+,-,+\) and absolute
values \(2,5,7,9,9,9\)).  The cycles \(nZ_0\) are cofinal
among exceptional infinitesimal neighborhoods.  Formal functions
therefore gives \(R^1f_*\calO=0\).  The singularity is rational.
The other source charts are regular and the cusps are smooth.
The canonical--N\'eron comparison
\eqref{prelim:canonical-inclusion} now gives equality on the
actual global model.

The two branch orders of \(\zeta\) give useful additional
information.  Write \(\zeta=A\mathfrak b+B\mathfrak e\).
The branches \(C_2,C_3\) are respectively
\[
 (r_c,k_c,q_c)=(0,0,-s_c^2),\qquad (r_c,k_c,q_c)=(0,0,0).
\]
On \(C_2\), \(\mathfrak b\) has order one and
\(\mathfrak e\) has order zero, so \(B(0,s_c,0,-s_c^2)=0\).
On \(C_3\) the multiplication table gives
\[
       k_c/3=-d_c(q_c+1)/(q_c+d_c^2),\qquad
       B(0,s_c,0,0)=s_c A(0,s_c,0,0).
\]
The two evaluations of \(B\) differ by a multiple of \(s_c^2\);
hence \(A(0)=B(0)=0\).  Thus
\begin{equation}\label{three:branch-cancellation}
                 A,B\in\mathfrak m_{\mathcal O}.
\end{equation}
In the \(B'\)-basis of \eqref{three:coarse-canonical}, the same
conditions give a unique expression
\[
 \zeta=a_{\zeta}r_c\mathfrak b+b_{\zeta}r_c\mathfrak e+c_{\zeta}q_c\mathfrak b,
 \qquad a_{\zeta},b_{\zeta},c_{\zeta}\in B'.
\]
Indeed the middle branch makes the coefficient of
\(\mathfrak e\) divisible by \(r_c\), and the outer branch
then makes the coefficient of \(\mathfrak b\) divisible by \(r_c\).
We next determine the relation between the two constant
coefficients of this actual coarse section.

Differentiating \(u^3=1-y^2,\ v^3=1-x^2\), with \(xy=-3\),
gives the exact identity
\[
 \mathfrak b=\frac{dx/x}{3uv}
                 =-uvkl\,\Omega_{\mathcal A}.
\]
On the fine outer branch \(a=0\), the reduced formulas are
\[
 k=-l^3,\quad x=l^3,\quad y=z=0,\quad u=1,\quad v=1-l^2,
 \quad s_c=-\frac{l^3}{1-l^2},\quad
 U_x=(1-l^6)(1+l^6).
\]
Also \(y/a=k^2/U_x\), and the multiplication table gives
\(k_c/3=-1/s_c\) at its generic point.
Consequently the first outer coefficients are
\[
\begin{split}
 \left.\frac{r_c\mathfrak b}{a\Omega_{\mathcal A}}\right|_{a=0}
   &=-\frac{l^{10}(1-l^2)^2}{U_x},\\
 \left.\frac{r_c\mathfrak e}{a\Omega_{\mathcal A}}\right|_{a=0}
 =\left.\frac{q_c\mathfrak b}{a\Omega_{\mathcal A}}\right|_{a=0}
   &=-\frac{l^7(1-l^2)^3}{U_x}.
\end{split}
\]
Here the second equality uses \(q_c=3(k_c/3)^2\) and
\(3/a=-xk^2/U_x\).

Equation \eqref{three:weak-strong}, lifted to the fine regular
ring and divided by \(a\Omega_{\mathcal A}\), shows that the
restriction of \(\zeta/(a\Omega_{\mathcal A})\) to \(a=0\)
is zero modulo \(l^9\).  The strong summand contains \(a\);
the weak summand \(k^3lJ\) has order at least ten; and the
ambiguity from a multiple of three has order at least nine,
since
\[
             (3/a)|_{a=0}=-l^9/U_x.
\]
Every nonconstant \(B'\)-coefficient on this branch starts
in order at least three because \(r_c=0\) and
\(s_c=-l^3/(1-l^2)\).
The coefficient of \(l^7\) in the preceding display is
therefore
\(-\overline{b_{\zeta}}(0)-\overline{c_{\zeta}}(0)\), and must vanish.
Define
\begin{equation}\label{three:coarse-residue-coefficient}
 B_s=\overline{b_{\zeta}}(0)=-\overline{c_{\zeta}}(0).
\end{equation}
The resulting constant coefficient contribution is
\[
 \overline{a_{\zeta}}(0)r_c\mathfrak b
                   +B_s(r_c\mathfrak e-q_c\mathfrak b).
\]
The \(r_c\mathfrak b\) direction is removed by an actual old
differential in the coarse period calculation below.

\subsection{The two high discriminants}

Let \(\varpi_2^2=-3\), \(R'=R[\varpi_2]\), and
\(p_c=k_c/\varpi_2\).  The normalization of the preceding
coarse ring after this base change is
\begin{equation}\label{three:quadratic-normalization}
 {\mathcal O}'=
 R'[[r_c,s_c,p_c]]/(r_c s_c-\varpi_2^2,\,
                 p_c^3-d_c^2p_c+\varpi_2 d_c(1-p_c^2)).
\end{equation}
It is finite and birational over the base-changed order.
It is \(S_2\); at each vertical generic point \(d_c\) is a
unit and its reduced roots \(0,d_c,-d_c\) are distinct, so it
is regular there.  Its generic curve is smooth.  These
checks prove normality.  The derivative of the second
equation with respect to \(p_c\) is
\[
                 3p_c^2-d_c^2-2\varpi_2 d_c p_c=-(d_c+\varpi_2 p_c)^2=-t_c^2.
\]
Thus \(\mathfrak b\) generates its canonical module, and
\(\varpi_2\mathfrak e=-p_c\mathfrak b\).

We need the resolved canonical order here; the singularity
in \eqref{three:quadratic-normalization} is not rational.
Blow up \((\varpi_2,r_c,s_c,p_c)\).  The tangent equations
\(r_c s_c=\varpi_2^2,\ \varpi_2(s_c-r_c)=0\) describe four ruling lines.
In the \(p_c\)-chart put \(r_c=p_c r,s_c=p_c s,\varpi_2=p_c t\).  The strict
equations are
\[
 rs=t^2,\qquad
 p_c\{1-(s-r)^2\}+t(s-r)(1-p_c^2)=0.
\]
The second solves \(p_c\) as a unit times \(t(s-r)\).
Thus \(\varpi_2\) is a unit times \(rs(s-r)\).
Resolving \(rs=t^2\), in the chart \(s=rt_1^2,t=rt_1\),
gives
\[
                 \varpi_2=\text{unit}\,r^3t_1^2(t_1^2-1).
\]
There is a multiplicity-three central curve and arms at
\(t_1=0,1,-1,\infty\).  In the first blowup's \(r_c\)-chart,
\(s_c=r_c t^2,p_c=r_c p,\varpi_2=r_c t\), the equation is
\[
 r_c\{p^3-(t^2-1)^2p\}
       +t(t^2-1)(1-r_c^2p^2)=0.
\]
Its derivative at \(r_c=0,t=0,\pm1\) is a unit.  At \(t=0\)
it gives \(\varpi_2=\text{unit}\,r_c^2p(p-1)(p+1)\).
The symmetric chart gives the other end.  Two arms have
multiplicity two and meet the three corresponding outer
branches; two have multiplicity one.  The central curve has
self-intersection \(-2\), the arms have self-intersection
\(-3\), and the canonical discrepancy is
\[
                       -(2C+A_1+A_2+A_3+A_4).
\]
This can also be read from adjunction: its intersections
with the central curve and each arm are respectively zero
and one, exactly those of the displayed discrepancy.

Set \(\alpha=\varpi_2\zeta=(\varpi_2 A-p_c B)\mathfrak b\).
At the central divisor the valuations of
\((r_c,s_c,\varpi_2,p_c)\) are \((3,3,3,2)\); the original maximal
ideal has minimum value three.  By
\eqref{three:branch-cancellation} the coefficient has
value at least five there.  At every arm it has value
at least two.  Subtracting the canonical discrepancy
leaves orders at least two on the central component
and at least one on each multiplicity-two arm.  These
are exactly the coefficients of \(F-F_{\rm red}\).

At a fine point the quadratic normalization is instead
\[
 r^2=ab/(U_xU_y),\qquad \varpi_2=klr,\qquad
        \Omega_{\rm new}=kl\Omega_{\mathcal A}.
\]
Equation~\eqref{three:weak-strong} gives
\(\alpha=karH\Omega_{\rm new}\).
Resolving the ordinary double point gives exceptional
multiplicity three and coefficient order at least three.
At each end four reduced branches meet, so one more
point blowup is required.  In its \(l\)-chart
\(k=lK,r=lR\), one has \(a=\text{unit}\,lR^2\) and
\(K\in(l,R)^2\).  Thus \(kar\) has order at least eight;
the canonical pullback adds one.  In the \(k\)-chart,
\(l=kL,r=kR\), one has \(a=\text{unit}\,k\), giving
orders at least four and then five.  Each new fibre
multiplicity is \(3+1+1+1=6\), so the required order five
is obtained in both charts.  The resulting reduced fibre
is nodal.

We have proved on a regular proper model that
\(\bar\alpha\) belongs to \(\omega_{F_{\rm red}}\) inside
\(\omega_F\).  Its reduced Picard identity component is
semiabelian.  For \(\delta=9,11\), the elliptic curve is
still additive after \(K(\varpi_2)/K\).  Indeed its \((-3)\)-twist
has respectively discriminant valuation \(3,5\), and these
become \(6,10<12\) after the extension, so those equations
remain minimal and additive.  The twist isomorphism gives
\[
                    \omega_{E,K(\varpi_2)}
                              =\varpi_2\,(\text{unit})\,\omega_E .
\]
The map from the additive special elliptic identity
component to the semiabelian quotient is zero: a
homomorphism from \(\Ga\) to a torus is zero, and one to
an abelian variety is zero by properness and the extension
from \(\mathbf A^1\) to \(\mathbf P^1\).
Hence
\[
                    i^*\alpha\in
                      \varpi_2 R'\omega_{E,K(\varpi_2)}.
\]
Write \(i^*\zeta=a\omega_E\), with \(a\in R\), using the
canonical--N\'eron equality already proved.  The last
display says \(a\in\varpi_2 R'\cap R=3R\).
Together with \eqref{three:actual-correction}, this proves
\(3i^*S\subseteq R\omega_E\) for \(\delta=9,11\).

For completeness the list of discriminants used here follows
from the local algorithm and Ogg's conductor formula.  At
three a potentially multiplicative quadratic twist has
conductor at most two.  Types III, III* and \(I_0^*\) in
odd characteristic have conductor two: their discriminant
valuations are \(3,9,6\), respectively.  The remaining
additive types II, IV, IV*, II* have respectively
\(1,3,7,9\) geometric components, so
\(3=\delta+1-\#\text{components}\) gives
\(3,5,9,11\).  The completed-square II and IV tests and
the conductor formula are those of
\cite[Chapter 3, pp.\ 62--68]{Cremona97}.
Quadratic twisting by \(-3\) exchanges II with IV* and IV
with II*, as is also checked by substituting the completed-square
normal forms and removing the maximal powers of three.

\subsection{Proper periods for the two low discriminants}

Assume now \(\delta=3\) or \(5\).
The correction \(\zeta\) is in the original N\'eron lattice, so
\(i^*\zeta=a\omega_E\) with \(a\in R\).
If \(3\mid c_E\), then \(c_Ea\in3R\), and
\eqref{three:actual-correction} already proves the theorem.
For the rest of the section \(c_E\in\Z_3^\times\), with
\(\bar c_E\in\F_3^\times\).
The residue assertion follows from \(c_E\in\Q\).
The coefficients of \(g\) may belong to the chosen unramified extension.

In a completed-square original minimal equation write
\[
 E:\quad Y^2=X^3+a_2X^2+a_4X+a_6,\quad
       \omega_E=\frac{dX}{2Y},\quad \eta_E=X\omega_E.
\]
The proper de Rham representative of \(\eta_E\) has transition
\(Y/X\), since
\[
 \eta_E-d(Y/X)
            =(a_4/X+2a_6/X^2)\omega_E .
\]
Fix the cup orientation \(\langle\omega_E,\eta_E\rangle=-1\).
The coefficient of \(c_Ei^*\zeta\) is, up to this single fixed
sign, \(c_E\langle\zeta,\varphi^*\eta_E\rangle\).
After a good-reduction extension write
\[
 X=s_E+u_E^2X_g,\quad Y=u_E^3Y_g,\quad
 \omega_g=u_E\omega_E,\quad
       \eta_E=u_E\eta_g+(s_E/u_E)\omega_g .
\]
Here \(\eta_g=X_g\omega_g\).  We use the good-target formal parameter
\begin{equation}\label{three:good-formal-parameter}
 \theta_E=-X_g/Y_g=-u_E(X-s_E)/Y,\qquad \theta_E(O)=0,
\end{equation}
and the same symbol for its reduction on the good special fibre.
Global Hodge isotropy gives the exact identity
\begin{equation}\label{three:good-cup}
 c_E\langle\zeta,\varphi^*\eta_E\rangle
             =c_Eu_E\langle\zeta,\varphi^*\eta_g\rangle.
\end{equation}
The translation \(s_E\), the original target, and the original
scalar have all been retained.

Translate the second-kind pole on the good elliptic curve away
from the finitely many node images and images of constant
components.  This is a proper cohomological operation: if
\(P_*=(r,s)\) and \(\lambda_*=(Y+s)/(X-r)\), the chord formulas give
\[
 X_\Delta=\lambda_*^2-a_2-X-r,\qquad
       d\lambda_*=(X-X_\Delta)\omega_E .
\]
Thus the second-kind forms differ by \(d\lambda_*\); their
transitions differ by
\(\lambda_*+(Y_\Delta/X_\Delta)-(Y/X)\), which is regular at the
two pole sections.  The complete horizontal inverse divisor of
the chosen good pole is finite flat.  Relative residue there
uses the canonical finite trace, including collisions and
inseparable residue maps.  In particular it is integral on
integral canonical forms; there is no division by a geometric
degree.  This is the same-base pullback, trace, and cup duality
of \cite[Propositions 4.5--4.6 and Theorem 5.11]{Cais09}, applied
to regular proper models, whose cohomological flatness is supplied
by their smooth outer sections.

Every rational reduced component maps constantly to the good
elliptic curve.  Ordinary component normalizations are already
defined over \(K(\sqrt{-3})\): in
\eqref{three:quadratic-normalization} the ordinary roots
\(p_c=0,\pm d_c\) are simple, and the fine multiplicities one and
two become reduced over the same quadratic extension.
Further inertia therefore fixes these ordinary function fields
pointwise.  It acts nontrivially on the good target, since good
reduction over that quadratic field would make \(2\delta\)
divisible by twelve, whereas \(2\delta=6,10\).
A nonidentity origin-preserving elliptic automorphism has finite
fixed locus.  Equivariance forces the good image of each connected
ordinary component to be constant.  Ordinary components will
accordingly be treated outside, and separately from, the
supersingular configurations below.

There is also an exact reason to discard the two \emph{own}
elliptic components of each supersingular configuration.
For an actual old map \(q:X\to Y\), newness says
\(\varphi_*q^*=0\).  On the abelian quotients of the special
Picard identity components, the column associated with an
old elliptic component is the sum of its actual component
pullbacks.  In the charts below only one source component
dominates that old component, and its residue degree is three,
equal to the generic degree of \(q\).  The valuation degree
formula excludes any second component.  Its column is therefore
one isogeny, also when it is purely inseparable.  Composition
with \(\varphi_*\) is zero, so the good target map of the own
component is constant.

\subsection{All the positive-genus components}

Fix \(\iota^2=-1\) in an unramified coefficient extension, and use
\(\iota\) also for its residue.  Put
\[
 t^2=1+2\zeta_3,\quad t^4=-3,\quad
 \alpha^3=2,\quad \Lambda=\alpha+1,\quad
 L=\Lambda^2-\Lambda+1,\quad h_0=\alpha^2,\quad \rho=\Lambda/t.
\]
Then \(\Lambda^3=3L,\ t=-\rho^3/L,\ \Lambda=-\rho^4/L\), and
\(v_\rho(3)=12\).  Good scaling on the original target has
\(v_\rho(u_E)=\delta\), even if a further good extension is
needed.

First consider the coarse curve.  Set
\[
 r_c=t^2r,\quad s_c=t^2/r,\quad t_c=t^2Y/r,\qquad
               Y^3+r^6=1,
\]
and
\[
 h=r^2+Y,\ s=r^2-Y,\ H=(h-h_0)/t^2,\ Z=s/t,\qquad
                       U=H/h,\ V=Z/h .
\]
Its degree-two quotient and covering equation are
\begin{equation}\label{three:coarse-double}
 V^2=U^3+t^2U^2-U,\qquad
         r^2=\frac{h_0(1+tV)}{2(1-t^2U)}.
\end{equation}
For \(z_C=-U/V\), the three poles of the covering function
are \(z_C=0,\pm t\).  Its three zeros are
\[
 z_j=(1-h_0\zeta_3^j)/t,\quad
 V=-1/t,\quad U=(1-h_0\zeta_3^j)/t^2.
\]
The two triples have centers at distance of order \(\rho\),
and points in either triple are separated at order \(\rho^3\).
Blow up the base disc first at radius \(\rho\), then at radius
\(\rho^3\) in each cluster.  The base has its good elliptic
component, a central rational curve, and two rational leaves.
The normalized double cover splits over the good elliptic
component into two new elliptic curves \(r=\pm\iota\).
On the central curve its square class is a unit times
\((w-c)/w\), so its normalization is rational.
Each leaf is a double cover branched at its three marked points
and its attaching node; its equation is \(v^2=p^3-p\).
These are the two own elliptic components.
There are four central attachment nodes, all of \(\rho\)-thickness
one.  The three ordinary attachments to each own component have
thickness three.  The six displayed branch points exhaust the
double-cover branch divisor.

For example the own \(r_c\)-chart is
\begin{equation}\label{three:own-chart}
 \begin{split}
 r_c=t/v,\quad s_c=t^3v,\quad k_c=t^3p/v,\qquad
 {\mathcal F}&=p^3-(t^2v^2-1)^2p+v^2(t^2v^2-1)\\
             &\hspace{20mm}-t^2p^2(t^2v^2-1)=0 .
 \end{split}
\end{equation}
Its reduction is \(v^2=p^3-p\), and
\[
 \mathfrak b=t^{-2}v\,dv/{\mathcal F}_p,\quad
 \mathfrak e=-t^{-3}p\,dv/{\mathcal F}_p,\quad
 q_c\mathfrak b=-p^2v^{-1}dv/{\mathcal F}_p,\qquad
 {\mathcal F}_p=-\{t^2(p+v^2)-1\}^2.
\]
The action \(t\mapsto\iota t\) is exactly
\((t,p,v)\mapsto(\iota t,-p,\iota v)\), and fixes the original \(r_c,s_c,k_c\).

We now construct the extra components on the fine curve.
From \eqref{three:kummer},
\[
 r_c^3=\frac{y(y^2-9)}{y^2-1},\qquad
 {\mathcal K}=\frac{y-t^2}{y+t^2},\qquad
        {\mathcal K}^3=\frac{r^3+1}{r^3-1}.
\]
This is the actual degree-three marking cover.
Use the central parameter
\[
       q=\frac{r(h-h_0)}{\Lambda s-h+h_0}.
\]
Writing \(w_c=-(h-h_0)/(\Lambda s)\), the equation for its base is
\[
 -h_0^2\Lambda w_c+h_0\Lambda^2s w_c^2-Ls^2w_c^3
                                      +h_0s-\Lambda s^2w_c=0.
\]
At \(\Lambda=0\), its relevant branch is \(r=q^3\); its derivative
in \(r\) is a nonzero unit times \(q^6(q^2+1)^3\).
With
\[
 {\mathcal K}=\frac{r+1}{r-1}(1+\Lambda Z_c),\quad
 G(r)=\frac{-2r(r^2+1)}{(r+1)^2(r^2+r+1)},\quad
 g(q)=\frac{q(q^2+1)}{(q^2-1)^2},
\]
the complete equation is
\[
          LZ_c^3+\Lambda^2Z_c^2+\Lambda Z_c=G(r).
\]
Its first uncancelled residual after \(Z_c=g(q)\) is
\(\Lambda/g(q)\).  The differential of \(1/g\) is
\[
 d(1/g)=
       \frac{(q^2-1)(q^4+1)}{q^2(q^2+1)^2}\,dq .
\]
The six critical points are therefore
\[
                         (q^2-1)(q^4+1)=0.
\]

To construct actual integral neighborhoods also at \(q=\pm1\),
use the unit Kummer function \(J={\mathcal K}Y\), for which
\(J^3=-(r^3+1)^2\); at \(q=-1\) use \(Y/{\mathcal K}\).
The following approximation records every mixed-characteristic
carry needed:
\[
\begin{split}
 j_0&=-(q^3+1)^2,\\
 j_1&=\frac{q^{13}+q^{10}+q^9-q^8+q^7+q^5+q^4+q^3-q^2-1}
                  {q(q^2+1)},\\
 J_{\rm app}&=j_0+\Lambda j_1,\qquad
 \frac{-(r^3+1)^2}{J_{\rm app}^3}
                    =1-\Lambda^4/g(q)+O(\Lambda^5).
\end{split}
\]
These identities follow by substituting the base equation modulo
\(\Lambda^5\), using \(\Lambda^3=3L\).  On the disc at \(q=-1\), make the
explicit substitution
\[
 (r,q,{\mathcal K},J)\longmapsto
           (-r,-q,{\mathcal K}^{-1},Y/{\mathcal K});
\]
its approximation is \(j_0(-q)+\Lambda j_1(-q)\), whose reduction
at that disc is a unit.  The transformed cube is
\(-(r^3-1)^2\).  In these respective charts the denominators
are units and the zeros of the derivative are simple.
Hensel lifting, then factoring
\(F(q)-F(a)=(q-a)^2U(q)\) and taking a unit square root,
gives an integral parameter \(T\) with
\[
            J^3/J_{\rm app}^3=b^3+\Lambda^4T^2.
\]
Set \(\lambda=\zeta_3-1\), \(T=\rho x\), and
\(J/J_{\rm app}=b(1+\lambda Z)\).  The exact equation is
\begin{equation}\label{three:central-as}
 Z^3+(3/\lambda)Z^2+(3/\lambda^2)Z
                =C_0x^2,\qquad
 C_0=\Lambda^4\rho^2/(\lambda^3b^3),\quad \bar C_0=-1 .
\end{equation}
Its smooth proper reduction is \(Z^3-Z=-x^2\), of genus one.
Adjoin the six required constants \(b\) and take a common finite
extension.  The equations above then give six disjoint actual
genus-one affinoids; all valuations retain \(v_\rho(3)=12\).

There are four further, inherited, fine elliptic affinoids.
On either own chart the preceding fourfold model has
\(t=a^3z\) times a unit reducing to one, \(z^2=w^3-w\).
Its old map on this residue curve is
\[
        (w,z)\longmapsto
           \left(w/z,\ (w^2+1)/(w^2-1)\right);
\]
the inverse is obtained from \(V=w/z\) and
\(Z=(w^2+1)/(w^2-1)\) by
\(w=2V^2/(Z-1)\) and \(z=2V/(Z-1)\).
These identities follow from \(V^2=w/(w^2-1)\).
After \(a=\rho e\), its normalization has \(e^3z=-1\).
Putting \(V_f=-1/e,\ U_f=w-V_f^2\) gives
\[
           w=U_f^3,\quad z=V_f^3,\quad
                         V_f^2=U_f^3-U_f .
\]
The old map is the displayed isomorphism composed with
Frobenius of degree three.  This proves the single-column
old-map assertion used above.

Over each new coarse component let \(r_0=\pm\iota\) denote
its reduced value.  In the equation for \(Z_c\), put
\(Z_c=\rho T\).  Its reduction is \(T^3=r_0V\).
With \(U_f=U+T^2,\ V_f=r_0T\), one obtains
\[
           U=U_f^3,\quad V=V_f^3,\quad
                          V_f^2=U_f^3-U_f .
\]
The Jacobian of these two equations has rank two: the first
coarse equation has nonzero \(V\)-derivative, and the second
has nonzero \(U\)-derivative.  They are smooth normalized
affinoids.  Differentiating their actual equations gives
\begin{equation}\label{three:inherited-unit}
 \frac{\operatorname{pullback}(\omega_{\rm coarse})}{\rho^2}
       =\omega_f\pmod{\rho},\quad
 \rho^7\mathfrak b=\omega_f,\quad
 \rho^{11}\Omega_{\mathcal A}=-\omega_f,\quad
 (k,l,a)/\rho^2=(r_0,-r_0,r_0).
\end{equation}
Here \(G'(r_0)=1\), \(dr/\rho^3=-r_0\omega_{\rm coarse}\),
and \(\Lambda/\rho^2=-\rho^2+\cdots\); these give the factor
\(\rho^2\).  The same factor follows from the two nontrivial
deck displacements of \(T\), each of order one.  It is
unrelated to an incoming differential multiplier \(\mu\)
of a separate elliptic isogeny.

There are exactly ten positive-genus vertices in the fine
supersingular domain: two own, two inherited new, and six
central new.  Here is a degree argument that also checks
exhaustion.  The original field is the connected degree-nine
Kummer extension
\[
   x=-3/y,\quad u^3=1-y^2,\quad v^3=1-9/y^2 .
\]
Valuations at \(y=1\) and \(y=3\) show independence of the
two Kummer classes.  The six branch points are
\(1,-1,3,-3,0,\infty\), each with inertia three.
Riemann--Hurwitz gives
\[
             2g-2=-18+6\cdot3(3-1)=18,\qquad g=10.
\]
Every constructed elliptic affinoid has \(v(k),v(l)>0\);
they lie in the same strict supersingular domain and are
pairwise disjoint.  The semistable genus formula
\(g=\sum_vg_v+b_1\), and the fact that a positive-genus
type-two point belongs to every semistable vertex set,
\cite[Proposition 3.13 and Remarks 4.17--4.18]{BPR13},
leave only rational additional vertices.  The prime-to-three
marking is \'etale on the strict local deformation and
introduces no uncounted cover of these affinoids.
The genus-ten calculation applies to this strict supersingular
domain.  The ordinary components were treated by inertia above.

\subsection{The target equation and the discriminant-five periods}

On the original additive identity domain put \(w_E=X/Y\) and
\(z_E=1/X\).  If \(a_i=3A_i\), its smooth equation is
\[
 z_E=w_E^2(1+a_2z_E+a_4z_E^2+a_6z_E^3).
\]
It is a contraction in the coefficient ring for bounded \(w_E\).
Lagrange inversion supplies the integral convergent primitive
\[
 {\mathcal L}(w_E)=
 -\sum_{n\geq0}\frac{[z^n](1+a_2z+a_4z^2+a_6z^3)^n}
                         {2n+1}w_E^{2n+1},
                  \qquad d{\mathcal L}=\omega_E .
\]
Every numerator term has valuation at least \(\lceil n/3\rceil\).
For \(n\geq5\),
\(\lceil n/3\rceil-v_3(2n+1)\geq2\): when the latter
valuation is \(j\geq3\), the smallest possible index is
\((3^j-1)/2\), and the inequality increases thereafter;
\(j=0,1,2\) is immediate.  At \(n=2,3,4\) the only
possible exceptions are settled by
\[
 [z^4](1+a_2z+a_4z^2+a_6z^3)^4
       =a_2^4+12a_2^2a_4+6a_4^2+12a_2a_6.
\]
The extra factors of three make their reduction zero.
Consequently
\[
                 \overline{\mathcal L}
                      =-w_E-\bar A_2w_E^3 .
\]
The N\'eron mapping property extends the original modular map
on the smooth canonical ordinary component.  Thus
\(W=w_E(\varphi)/c_E\) is a rational function on its proper
tame normalization \(B\), regular away from supersingular
points, including the cusps.  The primitive has its full
three-depleted Fourier expansion.  For
\(\theta=d\log j\), \(D_\theta=d/\theta\), this proves
\begin{equation}\label{three:ordinary-ode}
 D_\theta^2W=W+\bar A_2\bar c_E^2W^3 .
\end{equation}
Indeed \(D_\theta^3=D_\theta\), by its logarithmic definition
or its full expansion \(-q\,d/dq\), and the square of this
operator fixes every exponent prime to three in the
primitive.  The two Weierstrass equations above have invariants
\[
\begin{array}{c|cc}
 &c_4&\Delta\\ \hline
 {\mathcal E}_a&16(a^2-3)&16(a^2-4)\\
 {\mathcal E}'_a&16(a^2+12)&256(a^2-4)^2.
\end{array}
\]
Thus
\[
 j({\mathcal E}_a)=\frac{256(a^2-3)^3}{a^2-4},\qquad
 j({\mathcal E}'_a)=\frac{16(a^2+12)^3}{(a^2-4)^2}.
\]
The modular object is \({\mathcal E}'_a\).  Reducing in its
fine cyclic-four parameter \(t_0=a\) gives
\begin{equation}\label{three:j-theta}
 j=j({\mathcal E}'_a)=\frac{t_0^6}{(1-t_0^2)^2},
 \qquad \theta=\frac{t_0}{1-t_0^2}\,dt_0.
\end{equation}
If \(\bar A_2\ne0\),
a pole of \(W\) has order at most two: at a simple zero
of \(\theta\), \(D_\theta^2\) increases a pole order by
at most four, whereas \(W^3\) triples it.

We record the complete target trace kernel.  For a monic
cubic \(P\),
\(\Tr(z^j/P')=(0,0,1)\), \(j=0,1,2\), by the residue
at infinity.  Applying this to both cubics in
\eqref{three:fine-ring}, newness of
\(\beta=\varphi^*\omega_E\) gives exactly
\begin{equation}\label{three:target-kernel}
                 \beta=(a+bz+cw+dzw)\Omega_{\mathcal A},
                      \qquad a,b,c,d\in B_0 .
\end{equation}
Here \(c\) is a coefficient function, not \(c_E\).
The two generic old squares with the unit-degree marking
cover are Cartesian: odd-degree isogenies transport their
two-torsion markings bijectively.  Hence these are the
actual global trace-zero conditions.

At the six central elliptic interiors, substitution in the
Kummer equation gives
\[
 \frac{x}{\rho^6}=-q^{-3},\quad
 \frac{y}{\rho^6}=-q^3,\quad
 \frac{k}{\rho^2}=-q,\quad
 \frac{l}{\rho^2}=-q^{-1},\quad
 \rho^{11}\Omega_{\mathcal A}\ \text{has order zero}.
\]
Changing \(J/J_{\rm app}\) by \(1+\lambda Z\) gives
increments \(\Delta u,\Delta v,\Delta k,\Delta l\) whose
leading terms on the reduction are
\[
 \overline{\Delta u/\rho^6}=-q^3Z,\quad
 \overline{\Delta v/\rho^6}=-q^{-3}Z,\quad
 \overline{\Delta k/\rho^4}=q^2Z,\quad
 \overline{\Delta l/\rho^4}=q^{-2}Z .
\]
Expand coefficients of \eqref{three:target-kernel} uniquely
as a constant plus pure \(x\)- and \(y\)-series, using \(xy=-3\).
Good-target integrality gives \(v_\rho(\beta)\geq-\delta\).
The numerator orders \(0,2,4\), with respective functions
\(1,\ b_0q+c_0/q,\ d_0\), force
\(a_0,b_0,c_0,d_0\in3R\), since these functions are independent
on the entire six-point critical scheme.  For \(\delta=3\)
the order-six functions \(a_xq^{-3}+a_yq^3\) also force
\(a_x,a_y\in3R\).  A coefficient that vanishes modulo \(\rho\)
is in \(3R\), since it belongs to the original unramified ring;
it gains twelve \(\rho\)-orders.

For \(\delta=5\), the completed-square type-IV normal form has
\(v_3(a_2)=1,\ v_3(a_4)\geq2,\ v_3(a_6)=2\).
Thus \(\bar A_2\ne0\) in \eqref{three:ordinary-ode}.
On the canonical outer component
\[
          (k,l,x,y,z,w)=(-t_0^3,t_0,t_0^3,0,0,t_0),
          \qquad \Omega_{\mathcal A}=dt_0/t_0^9.
\]
The unique order-six pole of \(\beta\) is
\(a_xt_0^{-6}dt_0\), whereas
\(\bar\beta=-\bar c_EdW\) has poles of order at most three.
Therefore \(a_x\in3R\).
The exact partial Fricke relation
\eqref{three:translations}, including its translation on the
whole N\'eron model, transports this pole bound to the
opposite outer component and gives \(a_y\in3R\) as well.

Equation~\eqref{three:weak-strong} permits the strong source
on all eight new fine interiors: its error has order at least
\(-1\), and its three-multiple error has order at least one.
Both are positive after multiplication by \(u_E\).
Put \(h=H_s(0,0)\) and \(v=\overline{u_E/\rho^5}\).
On a central component write its Morse inverse as
\(q(T)=q+\gamma T+\cdots\).  With
\(U=-Z,V=x,\omega_0=dU/(2V)=-dx\), one obtains
\[
 \overline{u_E\zeta}
       =\frac{v\gamma hq^4}{(q^2+1)^2}\omega_0,\qquad
 \overline{u_E\beta}
       =\frac{v\gamma(a_xq^{-2}+a_yq^4)}
                    {(q^2+1)^2}\omega_0=0 .
\]
At \(q=-1\) the symmetric Kummer chart changes both orientation
factors; their fourth powers agree:
\(\gamma^4=q^6(q^2+1)^6\).
On the two inherited new interiors
\eqref{three:inherited-unit} gives respectively
\[
        \overline{u_E\zeta}=vr_0h\omega_f,\qquad
        \overline{u_E\beta}
                   =-vr_0(a_x-a_y)\omega_f=0 .
\]
The reduced source forms extend holomorphically to the proper
elliptic curves.  A morphism between supersingular elliptic
curves with zero differential pulls back a second-kind proper
class into the Hodge line.  To see the assertion with its
normalization, on \(E_0:V^2=U^3-U\) put
\(\eta_0=U\omega_0\).  The proper transition is \(V/U\);
Frobenius gives
\[
       (V/U)^3\eta_0=(U-U^{-1})\,dU/2,
\]
whose residue period is one.  Hence
\(F^*\eta_0=\omega_0,\ F^*\omega_0=0\).
Also \(F^2=[-3]\).  Any homomorphism is defined over
\(\F_9\), since \(F^2\lambda=\lambda^{(9)}F^2\);
its Hodge-preserving matrix has opposite diagonal the cube
of its Hodge coefficient, by \(F\lambda=\lambda^{(3)}F\).
The assertion follows, including further inseparability.
Thus all eight complete fine proper periods vanish.

We supply the corresponding coarse estimate, including the
only Hodge localization that is needed.  The integral good
Hodge frame on the degree-two quotient is
\[
       \omega=\frac{dh}{2ths}=\frac{dU}{2h_0V}.
\]
Indeed, differentiation of \(Y^3+r^6=1\) gives
\(dh=-2rsh\,dr/Y^2\), whereas
\(dU=h_0\,dh/(t^2h^2)\) and \(V=s/(th)\).
Consequently \(\mathfrak b=-\omega/t^3\).
The original wild inertia fixes \(t,h,s\), and so fixes
this particular frame exactly.  Under \(t\mapsto\iota t\),
the original coordinates give \(r\mapsto-r\), \(Y\mapsto Y\);
hence \(h,s\) are fixed and \(\omega\mapsto \iota^3\omega\).
On its two new elliptic interiors the exact expressions are
\begin{equation}\label{three:coarse-orders}
 r_c\mathfrak b=-r\omega/t,\quad
 r_c\mathfrak e=((h_0-1)/t^3)\omega+(H/t)\omega,\quad
 q_c\mathfrak b=\frac{(h_0-1+t^2H)^2}{t^3r^2}\omega.
\end{equation}
Their orders are respectively \(-3,-5,-1\).
Every nonconstant \(B'\)-coefficient gains six orders.
There is an actual global integral Hodge form \(\kappa_s\)
that equals \(\omega\) modulo \(t^3\) on this entire
supersingular configuration and zero modulo \(t^3\) on
the others.  Here is the lifting argument.  The universal
good elliptic differential pulls back to a canonical form
on the actual modular curve.  To check each ordinary overlap,
use the own chart \eqref{three:own-chart}, where
\[
 r_c=t/v,\qquad
 \omega=-t^3\mathfrak b=-\frac{tv\,dv}{\mathcal F_p}
                  =\frac{t^3\,dr_c}{r_c^3\mathcal F_p}.
\]
On the overlap \(r_c\) is a unit, and \(\mathcal F_p\) is a
unit at all three finite attachments.  Thus this form is
divisible by \(t^3\); the other endpoint gives the same
calculation with \(s_c\).  Keeping this section on one
whole supersingular neighborhood and zero on the others
defines a global section modulo \(t^3\).  Relative duality
gives \(H^1(\omega)\) free, so it lifts globally.
Tame projection onto the character \(\iota^3\) is permitted
because its order is four.  The original wild inertia
then satisfies
\[
       (\gamma-1)\kappa_s\in t^3H^0(\omega),\qquad
                             \tau\kappa_s=\iota^3\kappa_s.
\]
If \(i^*\kappa_s=D_s\omega_E\), same-base integral canonical
trace over any further good extension gives
\[
 v_\rho(D_s)\geq\delta,\quad
 v_\rho((\gamma-1)D_s)\geq9+\delta,\quad
                               \tau D_s=\iota^3D_s .
\]
Write \(D_s=b_0+b_1\rho+b_2\rho^2\) over \(R[t]\).
The two nonconstant rows of the wild action, with
\(a=(1+t^2)/2\), \(\zeta_3-1=t^2a\), and
\(\gamma\rho=\zeta_3\rho-ta\), are
\[
 -ta b_1+t^2a^2b_2\in t^4R[t],\qquad
 t^2a b_1-2\zeta_3ta b_2\in t^4R[t].
\]
Elimination uses the unit \(t^2a-2\zeta_3\) and gives
\(b_1,b_2\in t^3R[t]\).  Hence \(D_s=b_0+\rho^{10}\calO\).
Its initial valuation is at least three, and its tame
character permits only powers \(t^{3\bmod4}\), so
\begin{equation}\label{three:localized-hodge}
                           v_\rho(D_s)\geq9 .
\end{equation}

Replace the first Hodge term of \(r_c\mathfrak e\) in
\eqref{three:coarse-orders} by this global \(\kappa_s\).
Its local error has order at least \(-5+9=4\); its global
original scalar has order at least \(-5+9=4\) by
\eqref{three:localized-hodge}.  The remaining \(H\omega/t\)
has order \(-3\), and \(q_c\mathfrak b\) has order \(-1\).
Multiplication by the actual \(u_E\), of order five,
makes every complete coarse polar block positive.
The own, ordinary, and rational components have constant
good image, and the preceding genus calculation exhausts
the other fine components.  Thus \eqref{three:good-cup}
belongs to the maximal ideal of the good extension.
Its coefficient lies in the original unramified ring,
whose intersection with that ideal is \(3R\).
We have proved
\begin{equation}\label{three:delta-five}
                   c_Ei^*\zeta\in3R\omega_E
                                      \qquad(\delta=5).
\end{equation}

\subsection[The remaining coarse period when delta = 3]{The remaining coarse period when \(\delta=3\)}

For the rest of the proof the original type-II equation is
\begin{equation}\label{three:type-ii}
       Y^2=X^3+3A_2X^2+3A_4X+3A_6,\qquad A_4,A_6\in R^\times .
\end{equation}
It remains minimal over \(R[t]\), \(t^4=-3\).
Indeed a scaling by \(t\) would require the translated constant
term to have \(t\)-valuation at least six, whereas its unique
smallest term has valuation \(0,3,4\) for a translation of
valuation \(0,1,\geq2\), respectively.  A larger scaling is
excluded by the discriminant valuation twelve.
Thus \(\omega_E\) is canonical over this fourfold extension.

We first check the original images at the own branches,
since their original additive values enter the coarse period.
In \eqref{three:own-chart} tame inertia fixes the branch and
acts as \((t,p,v)\mapsto(\iota t,-p,\iota v)\).
An image at the singular point of the additive Weierstrass fibre
would have
\(X=t^2x,\ Y=t^2(v_0+t^2y)\), with
\(v_0^2=-A_6\ne0\).  This follows by comparing the three
least terms in \eqref{three:type-ii}.  But inertia sends
\(Y/t^2\) to \(-Y/t^2\), and fixes its nonzero constant
residue \(v_0\), a contradiction.  Its original image is
therefore in the smooth additive identity domain.

Here is a trace calculation that controls the possible
closed functions in that image.  Write
\(\beta=a\mathfrak b+c\mathfrak e+d\,q_c\mathfrak b\)
in \eqref{three:coarse-canonical}.
The two old deck transformations have weights
\[
 \begin{array}{c|rrrr}
        &r_c&s_c&t_c&\mathfrak b\\ \hline
 \mathsf S&\zeta_3^2&\zeta_3&\zeta_3^2&\zeta_3^2\\
 \mathsf T&\zeta_3&\zeta_3^2&\zeta_3^2&\zeta_3^2
 \end{array}
\]
and
\[
 \beta=(a-c\,d_c/3+d\,d_c^2/3)\mathfrak b
       +(c-2d\,d_c)t_c\mathfrak b/3+d\,t_c^2\mathfrak b/3 .
\]
Use the unique constant-plus-pure-\(r_c,s_c\) expansions of
its coefficients.  Zero old traces give
\[
 d_0=0,\quad c_{s_c,1}=6d_{s_c,2},\quad
 c_{r_c,1}=-6d_{r_c,2},\quad a_{r_c,2}+c_{r_c,3}=-3d_{r_c,4}.
\]
For example the invariant \(s_c t_c\mathfrak b\) coefficient
is \((c_{s_c,1}-2d_0-6d_{s_c,2})/3\); the last relation
also uses \(r_c^4s_c^2=9r_c^2\), with \(r_c s_c=-3\) retained
throughout coefficient extraction.

Integrality on the own chart, at successive orders
\(t^{-3},t^{-2},t^{-1}\), forces
\(c_0,a_0,c_{r_c,1},a_{r_c,1},c_{r_c,2}\in3R\).
For instance the second order has coefficient
\(a_0v-c_{r_c,1}p/v\); the relation \(v^2=p^3-p\)
makes its two coefficients independent.  Substitution
of the displayed exact trace relations then gives the
complete reduced differential
\[
                     \bar\beta
                     =\bar c_{r_c,3}\,d\{1/(p^2-1)\}.
\]
At each of the three finite attachments the original
canonical form has pole order at most one: in a regular
node \(t=xy^m\) its frame on \(x=0\) is a unit times
\(dy/y^m\), and here \(m=1\).
The last differential has poles of order three at
\(p=\pm1\); hence it is zero.

At the generic point of this own component the actual
old extension has degree three, residue Frobenius, and
basis \(1,v,v^2\), with \(v^3\) in the old field.
This follows also from its original coordinate
\(r_c=t/v\): the old map has coordinate \(r_c^3=t^3/v^3\).
The monic algebra has residue a field of degree three
and uniformizer \(t\), so it is already the normalized
discrete valuation ring.  Its trace is three times
coefficient projection.  Thus \(\Tr/3\) is integral
on this particular old valuation ring.  Apply it to
\({\mathcal L}(w_E)\).  Its trace has zero derivative,
by the actual old trace of \(\beta\), and is therefore
constant.  Since \(\bar\beta=0\), the function
\(\bar w_E\) is a cube in the source residue field.
Projection is the identity on the Frobenius subfield.
Reduction of the one constant trace gives
\[
                 -\bar w_E-\bar A_2\bar w_E^3
                                      =\text{constant}.
\]
A rational function algebraic over the constant field
is constant.  This proves original constancy, including
the closed-cube ambiguity, on both own components.

On the two coarse new components,
\eqref{three:coarse-orders} and
\eqref{three:localized-hodge} leave, for \(\delta=3\),
only the constant \(r_c\mathfrak e\) coefficient multiplying
\(H\omega/t\).  The \(r_c\mathfrak b\) term is removed by
an actual old Hodge form as follows.  In the coarse coordinates
the old quotient has
\[
                   X=3t_c/s_c,\qquad Y=-27/s_c^3.
\]
The identities \(t_c^3=s_c^3-r_c^3\) and \(r_c s_c=-3\) give
\(Y^2=X^3-27\) and, by differentiation,
\(dX/(2Y)=r_c\mathfrak b\).  Both coordinates are fixed by
the actual deck transformation \(\mathsf T\), so this is
its degree-three old quotient.  On this curve the change
\(X=3+t^6X_g,\ Y=t^9Y_g\) gives
\(Y_g^2=X_g^3+t^2X_g^2-X_g\), and
\(\omega_{\rm old,g}=t^3\omega_{\rm old}\).
Its actual old pullback is \(r_c\mathfrak b\).  On the ordinary
overlap the integral good multiple is
\[
       t^3r_c\mathfrak b
        =\frac{t^2\,dv}{\mathcal F_p}
        =-\frac{t^3\,dr_c}{r_c^2\mathcal F_p}.
\]
It is zero modulo \(t^3\) there.  The same
\(H^1(\omega)\)-lifting localizes this Hodge form on one
entire old supersingular configuration.
Dividing its old pullback by \(t^3\) removes precisely
\(r_c\mathfrak b\), with integral canonical error.
Its new elliptic pairing is exactly zero.
All nonconstant coefficients gain six orders; all
remaining \(q_c\mathfrak b\) terms are positive.

The actual good target maps on these two new components
are inseparable.  Here is the stronger coefficient
check needed to see this.  Applying the own calculation
at both ends gives
\[
 a_0,c_0,a_{r_c,1},a_{s_c,1},c_{r_c,1},c_{s_c,1},
                             c_{r_c,2},c_{s_c,2}\in3R .
\]
The two invariant first coefficients are
\[
\begin{split}
 a_{r_c,1}+c_0/3+c_{r_c,2}+2d_{r_c,1}+3d_{r_c,3}-d_{s_c,1}&=0,\\
 a_{s_c,1}-c_0/3-c_{s_c,2}-d_{r_c,1}+2d_{s_c,1}+3d_{s_c,3}&=0.
\end{split}
\]
Modulo three these give \(d_{r_c,1}+d_{s_c,1}=0\) and
\(c_0/3=0\).  Thus \(c_0\in9R\), while \(d_0=0\).
The orders of \(\mathfrak b,\mathfrak e,q_c\mathfrak b\)
at a new coarse component are \(-9,-11,-1\), and
those of \(r_c,s_c\) are six.  Every term of \(\beta\)
therefore has order at least three, so
\(\overline{u_E\beta}=0\).

Normalize each good elliptic reduction to
\(E_0:Z^2=H^3-H\), and set
\(\omega_0=dH/(2Z)\), \(\eta_0=H\omega_0\).
For any homomorphism \(\psi:E_0\to E_0\), put \(z_C=-H/Z\)
on the source and write the target formal parameter as
\[
             \theta_E\psi=A z_C+Jz_C^3+O(z_C^5).
\]
Its proper de Rham matrix in \((\omega_0,\eta_0)\) is
\[
                      \begin{pmatrix}A&J^3\\0&A^3\end{pmatrix}.
\]
For a proof beyond the Frobenius calculation already given,
write \(A=m+n\iota\in\F_9\) and subtract the endomorphism
\([m]+[n]I\), where \(I(H,Z)=(-H,\iota Z)\).
Its third formal coefficient is zero and its matrix is
\(\operatorname{diag}(A,A^3)\).  The difference has zero
differential and factors through Frobenius.  The computation
\(F^*\eta_0=\omega_0\) then supplies the off-diagonal \(J^3\).
This also covers the zero map.  In particular an inseparable
map with formal leading coefficient \(Jz_C^3\) has
\(\langle\eta_0,\psi^*\eta_0\rangle=J^3\).

Let \(B_s\) be the residue-field coefficient defined in
\eqref{three:coarse-residue-coefficient}.  Put \(v=\overline{u_E/t}\).
The remaining full proper coarse contribution is
\[
 \bar c_EvB_s
   \bigl(\langle\eta_0,\psi_+^*\eta_0\rangle+
         \langle\eta_0,\psi_-^*\eta_0\rangle\bigr).
\]
Its endpoint normalization can be calculated without
choosing unrelated node units.  On the central component
put \(w_c=z_C/\rho\).  The reduction of
\eqref{three:coarse-double} gives
\(r^2=-(1+w_c^{-1})^3\).
Choose \(q^2=1+w_c^{-1}\), \(r=\iota q^3\); the new
attachments are \(q=\pm1\), the own attachments are
\(q=0,\infty\), and
\[
                    pz_C=\rho,\qquad \bar p=q^2-1.
\]
For \(f=\theta_E\varphi\), the complete target coefficient
bounds above give \(v_\rho(\beta)\geq4\) on the central
curve and hence \(v_\rho(df)\geq7\).
In fact \(v_\rho(f)\geq3\).
If \(0<m<3\) were its first order, its leading central
function would be a cube, with poles at the two new
nodes of order at most \(\lfloor m\rfloor\leq2\), and
with zero values at the own nodes, where \(f\) has
order at least three.  A cube cannot have a pole of
order one or two; it would be a constant vanishing at
an own node, a contradiction.  The proof applies to
fractional orders after any further extension: rational
chains contract to the same normal node and regular
functions descend through that contraction.

Thus \(\overline{f/u_E}\) is a closed cube with poles
of order at most three at \(q=\pm1\).  If the two
inseparable formal leading coefficients are \(J_+,J_-\),
the exact node equation, with its factors \(2q\), gives
\[
 \overline{f/u_E}
       =C+\frac{J_+}{v(q-1)^3}
                         -\frac{J_-}{v(q+1)^3}.
\]
At the own endpoints
\(f/u_E=-(X-s_E)/Y\) reduces to \(-w_E\).
Consequently
\[
             J_++J_-=v(w_{{\rm own},0}-w_{{\rm own},\infty}).
\]
The good linear coefficient in \eqref{three:type-ii} gives
\(v^4=\bar A_4\), since \(t^4=-3\).
The complete coarse contribution is therefore exactly
\begin{equation}\label{three:coarse-period}
 \bar A_4\bar c_E^4 B_s
            (W_{{\rm own},0}-W_{{\rm own},\infty})^3.
\end{equation}
This calculation includes both new components and their
proper transitions.  An incoming factor \(\mu\) in an
intermediate elliptic map multiplies its actual formal
coefficients; it is never divided out in this formula.

\subsection{The actual nodes of the eight fine new components}

For a central component in \eqref{three:central-as},
choose a constant \(d\) of \(\rho\)-valuation \(16/3\)
and put
\[
 z=Z/x,\qquad m=dT/(\lambda Z),\qquad
                         \tau=d\rho/\lambda .
\]
Then \(mz=\tau\), with \(v_\rho(\tau)=1/3\).
If \(V=z^3x\), its exact equation is
\[
 V^2+\{(3/\lambda)z^2-C_0\}V+(3/\lambda^2)z^4=0.
\]
At \(z=0\), the root \(V=C_0\) has unit derivative.
It therefore defines \(V(z)\) integrally, and
\[
 T=\frac{\lambda^3}{d^3\rho^2}V(z)m^3,\qquad
          \lambda Z=\frac{\lambda}{\tau^2}V(z)m^2 .
\]
The first coefficient is a unit and the second has
valuation \(16/3\).  The inverse Morse series and
\(J_{\rm app}\) are integral; thus the original chart
functions are integral in
\(\calO[[m,z]]/(mz-\tau)\).
Conversely \(m,z\) are the displayed rational functions,
and recover the original functions on the generic annulus.
This proves that this is the actual normal node.

The inherited new nodes require different rational
parameters.  Keep the exact \(r_0^2=h_0/2\), put
\[
 q=\frac{rU}{\rho V-U},\quad
 p=-(r+q)/q,\quad z=(Z_c-g(q))/\rho,\quad
                         m=\tau/z,\quad \tau^3=\rho.
\]
Let \(r=r_0+m^9R,\ q=-r_0+m^3Q\), and
\[
 A_0=r_0^2-r^2,\qquad D_0=r^2\Lambda-r_0^2p.
\]
The two original equations become
\[
 \begin{split}
 LA_0^2-A_0p^2D_0+\Lambda^2A_0D_0+\Lambda D_0^2&=0,\\
 LZ_c^3+\Lambda^2Z_c^2+\Lambda Z_c-G(r)&=0 .
 \end{split}
\]
Substitute \(\rho=(mz)^3,\ \Lambda=-\rho^4/L,\ 3=-\rho^{12}/L^4\).
The equations are divisible by \(m^{18}\) and \(m^9\).
The second has unit \(R\)-derivative because \(G'(r_0)=1\).
Modulo \(z^{12}\) its solution is exactly \(r=q^3\):
there \(\Lambda=3=0\), and \(G(q^3)=g(q)^3\).
The first divided equation is consequently divisible by
\(z^{12}\) as a whole formal series.
At \(m=0\) the two divided leading expressions are
\[
       -R^2+RQ^3+z^{12}Q^2,\qquad Q^3+z^{12}-R.
\]
Eliminating \(R\) and dividing by \(z^{12}\) gives
\(Q^2-Q^3-z^{12}\); its derivative at \(Q=1,z=0\)
is \(-1\).  Hensel's lemma solves \(Q,R\) in
\(\calO[[m,z]]/(mz-\tau)\).
The recovered \(U,V\) have poles at most \(z^{-6},z^{-9}\),
so \(t^2U,tV,\Lambda Z_c\) are integral and vanish at the node.
The original \(x,y,u,v\) are then integral by their unit
formulas.  The converse rational formulas above prove
birationality.  This identifies the actual inherited
node, also of \(\rho\)-length \(1/3\).

An infinitesimal displacement of order \(\rho^\nu\) on
any of these eight elliptic components has pole order at
most \(\lfloor3\nu\rfloor\) at its attachment.  Equality
at integral \(3\nu\) is excluded for a closed term whose
central reduction is zero.  The good image of the central
rational components is indeed \(O\): the original type-II
N\'eron fibre is connected additive, its map to the good
elliptic special fibre is zero, and the constants agree
along the ordinary and own connections.

\subsection{The fine period through the second and third jets}

We now give the complete jet calculation.  This is the
only case in which negative source orders survive the
good scaling.  Choose a root \(s_E\) of the cubic in
\eqref{three:type-ii}, and \(u_E^4=-f'(s_E)\).
Then \(v_\rho(s_E)=4,\ v_\rho(u_E)=3\), and the good
equation is
\[
 Y_g^2=X_g^3+\frac{3s_E+3A_2}{u_E^2}X_g^2-X_g .
\]
Its middle coefficient has order at least six.
Use the target formal parameter \(\theta_E\) of
\eqref{three:good-formal-parameter}.  The point \(P_K\) is a
three-torsion point and reduces to \(O\)
on the supersingular good reduction \(E_0\), so this parameter
is defined at \(P_K\).  Its formal group law is additive through
degree three: the first coefficient from \(a_4=-1\) has total
degree five, and the coefficient from \(a_2\) has valuation
at least six.
Equation~\eqref{three:central-as}, after its unit constant
normalization, is also constant to the required order:
\(3/\lambda\) has order six,
\(3/\lambda^2=-1+O(\rho^6)\), and
\(C_0=-1+O(\rho^4)\).
Thus the standard \(E_0\) formal coordinates apply
through order three.

At \(q=-1\) fix the symmetric chart by
\(Z\mapsto-Z,\ x\mapsto\iota x,\ T\mapsto\iota T\).
The uniform Morse coefficient is then
\[
        \gamma^2=-q^3(q^2+1)^3,\qquad
               q(T)=q+\gamma T+eT^2+\cdots
\]
on all six critical points.
Let \(h,h_k,h_l\) be the constant and first coefficients
of \(H_s(k,l)\), and let \(b_x,c_x,b_y,c_y,d_x,d_y\)
be the indicated original pure coefficients in
\eqref{three:target-kernel}.  Set \(v=\overline{u_E/\rho^3}\),
\[
 \begin{split}
 D_0&=(q^2+1)^2,\qquad F=-q^4/D_0,\\
 G&=(b_xq^{-1}+c_xq^{-3}+b_yq^5+c_yq^3)/D_0,\\
 H&=((b_x+c_x)q^{-2}+(b_y+c_y)q^4)/D_0 .
 \end{split}
\]
On \(E_0\), use \(U=-Z,V=x,\omega=-dx,\eta=Zdx\).
Write \(\psi\) for the reduced homomorphism and \(C\) for
the constant formal translation in the actual map.  The coefficients
used in the relative jets are
\begin{equation}\label{three:jet-table}
\begin{aligned}
 A&=-v\gamma G,&
 K&=-v(\gamma^2G'+2eG),\\
 L_1&=v\gamma H,&
 M_1&=-v\gamma(d_xq^{-2}+d_yq^4)/D_0,\\
 s_0&=-v\gamma hF,&
 s_1&=vh(\gamma^2F'+2eF),\\
 s_\eta&=-v\gamma hq^3/(q^2+1),&
 s_H&=-v\gamma(h_kq^5+h_lq^3)/D_0 .
\end{aligned}
\end{equation}
\paragraph{The central cubic constants.}

Put \(L_0=\operatorname{Frac}(R)(t,\alpha)\), enlarging its maximal unramified
subextension to contain the residue constants used below.  Its valuation is
normalized by \(v_\rho(\rho)=1\).  Thus
\[
 \Lambda=-\rho^4/L,\qquad 3=-\rho^{12}/L^4,
 \qquad L=\Lambda^2-\Lambda+1,
\]
and \(\rho\) is a uniformizer of \(L_0\).
The polynomials \(\Lambda^3-3\Lambda^2+3\Lambda-3\) and \(t^4+3\) are
Eisenstein of coprime degrees three and four.  Their compositum
has ramification index twelve, and \(v_3(\Lambda/t)=1/12\),
which proves the uniformizer assertion.  The jet coefficients below belong to the residue field and are lifted
to \(\mathcal O_{L_0}\); a coefficient error divisible by three has
\(\rho\)-valuation at least twelve.  Equations for the central cubic
constants retain their mixed-characteristic coefficients.

Let \(q\) range over the six critical residue points.  The critical
value of the cubic ratio defining the central cover is
\[
 b_q^3=1-c(q)\Lambda^4+O(\Lambda^5),\qquad
 c(q)=\frac{(q^2-1)^2}{q(q^2+1)}.
\]
Here the actual critical point, the Morse parameter, and the coefficients
of the inverse Morse series are defined over \(L_0\).  Indeed the
critical point equation has simple derivative after its displayed first
factor is removed, and the quadratic Morse coefficient is a unit; Hensel
lifting and the extraction of a square root therefore take place over an
unramified enlargement of \(L_0\).  Replacing the critical residue point
by its actual lift changes its value only by \(O(\Lambda^5)\) in this formula.
For \(q^4=-1\), reduction gives
\begin{equation}\label{three:central-cubic-identities}
 D_0=-q^2,\qquad c(q)=\frac{q}{q^2+1},\qquad
 c(q)^2=-1,\qquad c(q)(q+q^{-1})=1.
\end{equation}
For \(q^2=1\), the value of \(c\) is zero.

Using the fixed \(\iota\), choose one of the two critical values having
\(c=\iota\), and choose a cube root \(b_0\) of that value.  Write
\[
 \delta_b=b_0-1,\qquad \varpi_b=\delta_b/\rho^5,
 \qquad \epsilon_b=\delta_b/\rho^4=\rho\varpi_b.
\]
The equation
\[
 \varpi_b^3+\frac{3}{\rho^5}\varpi_b^2+
           \frac{3}{\rho^{10}}\varpi_b+
           \frac{1-b_0^3}{\rho^{15}}=0
\]
is Eisenstein: the valuations of its last three coefficients are
\(7,2,1\).  Consequently
\[
 v_\rho(\varpi_b)=1/3,\qquad v_\rho(\delta_b)=16/3,
 \qquad v_\rho(\epsilon_b)=4/3.
\]
The symbol \(\epsilon_b\) denotes this entire algebraic constant.

Every unit in \(1+\rho^{20}\mathcal O_{L_0}\) has a cube root in
\(1+\rho^8\mathcal O_{L_0}\).  To see this, for \(e\) of
valuation at least twenty solve
\[
 u=e/3-u^2-u^3/3
\]
on \(\rho^8\mathcal O_{L_0}\).  The right side preserves that
ball.  Its difference at \(u,u'\) is divisible by
\[
 (u-u')\left(u+u'+\frac{u^2+uu'+u'^2}{3}\right),
\]
and the parenthesis has valuation at least four.  Iteration converges
to the required solution of \((1+u)^3=1+e\).
It follows that the four roots may be chosen compatibly as
\[
 b_q=b_0^{\epsilon_q}h_q,\qquad
 \epsilon_q=c(q)/\iota\in\{1,-1\},\qquad
 h_q\in1+\rho^8\mathcal O_{L_0}.
\]
For these choices, and as identities of whole constants,
\begin{equation}\label{three:compatible-central-constants}
 \delta_{b,q}=b_q-1,\qquad \epsilon_{b,q}:=\frac{\delta_{b,q}}{\rho^4}
       =\epsilon_q\epsilon_b+O(\rho^4).
\end{equation}
For example, when \(\epsilon_q=-1\), use
\(b_0^{-1}-1=-\delta_b+\delta_b^2/(1+\delta_b)\), where
\(v_\rho(\delta_b^2)>8\).  For \(q=1,-1\) one may instead
choose \(b_q\in1+\rho^8\mathcal O_{L_0}\), so that
\(v_\rho(\epsilon_{b,q})\geq4\).  These choices fix the cube-root
ambiguity in the coordinates \(J/J_{\rm app}=b_q(1+\lambda Z)\).

\paragraph{The original functions and their differential.}
On the four components with \(q^4=-1\) all denominators in
\[
 y=t^2\frac{Y+J}{Y-J},\qquad
 x=t^2\frac{Y-J}{Y+J},\qquad
 u=\frac{2\sqrt{-J}}{Y-J},\qquad
 v=-\frac{2r\sqrt{-J}}{Y+J}
\]
are units after their indicated fixed powers of \(\rho\) have
been removed.  In these rational formulas and in \(d\log x\)
below, \(x,y,u,v\) denote the original chain functions.  In
\(T=\rho x\) and the resulting elliptic expansions, \(x\) is the
affine elliptic coordinate.  The target unit
\(v=\overline{u_E/\rho^3}\) is restored in the relative-jet paragraph.
At \(\Lambda=0\) the residues are
\[
 r=q^3,\quad Y=1-q^6,\quad J=-(q^3+1)^2,
 \quad \sqrt{-J}=q^3+1,
 \quad \frac{y}{\rho^6}=-q^3,\quad
 \frac{x}{\rho^6}=-q^{-3},\quad u=v=1.
\]
Write \(Y_0=1-q^6\) and \(j_0=-(q^3+1)^2\) in the
following coefficient calculation.
The first \(\Lambda\)-coefficients of \(r,Y\), obtained by
substitution in the exact base equation, are
\[
 r_1=\frac{(q^4+1)(q^6-1)}{q(q^2+1)},\qquad
 Y_1=\frac{q^{12}+q^8+q^6}{q^2+1}.
\]
With the displayed \(j_1\) in \(J_{\rm app}=j_0+\Lambda j_1\),
logarithmic differentiation of the last two unit formulas gives
\[
 u_\Lambda=\frac{j_1}{2j_0}-\frac{Y_1-j_1}{Y_0-j_0}=q^2,
 \qquad
 v_\Lambda=\frac{r_1}{q^3}+\frac{j_1}{2j_0}
                         -\frac{Y_1+j_1}{Y_0+j_0}=q^{-2}.
\]
Multiplying \(J\) by \(1+\delta_{b,q}\), while fixing the base
point, gives
\[
 u_{\delta_b}=\frac12+\frac{j_0}{Y_0-j_0}=q^3,
 \qquad
 v_{\delta_b}=\frac12-\frac{j_0}{Y_0+j_0}=q^{-3}.
\]
Thus \(u-1=\Lambda q^2+\delta_{b,q} q^3+\cdots\) and
\(v-1=\Lambda q^{-2}+\delta_{b,q} q^{-3}+\cdots\).  Inserting these
in \(k=(u-1)^2/y-x\) and \(l=(v-1)^2/x-y\) gives the
new terms.  The factor \(\lambda Z\) in \(J\) has the same
first variation as \(\delta_{b,q}\), and
\(\lambda/\rho^4=-\rho^2+O(\rho^6)\).
Writing the inverse Morse series as
\(q(T)=q+\gamma T+eT^2+\cdots\), with \(T=\rho x\),
therefore gives the full relative expansions
\begin{equation}\label{three:fractional-chain-functions}
\begin{split}
 \frac{k}{\rho^2}
   &=-q-\rho\gamma x-\epsilon_{b,q} q^2
                  +\rho^2(q^2Z-ex^2)+O_{>2},\\
 \frac{l}{\rho^2}
   &=-q^{-1}+\rho\gamma q^{-2}x-\epsilon_{b,q} q^{-2}
       +\rho^2\{q^{-2}Z+(eq^{-2}-\gamma^2q^{-3})x^2\}
                                                    +O_{>2}.
\end{split}
\end{equation}
Here and below \(O_{>r}\) means terms of valuation strictly
greater than \(r\) in the indicated normalized expansion.  Products
\(\rho\epsilon_{b,q}\) and \(\epsilon_{b,q}^2\) have valuations
\(7/3\) and \(8/3\), respectively, and belong to \(O_{>2}\).

For the monic canonical frame one must also check the numerator.
The coefficient of \(\delta_{b,q}\) in \(\log x\) is
\[
 -\frac{j_0}{Y_0-j_0}-\frac{j_0}{Y_0+j_0}
                    =q^{-3}-q^3.
\]
Its derivative in characteristic three is zero.  The leading
coefficient of \(d\log x\) has valuation five, coming from
\(\Lambda\,dq\); the derivative of its normalized \(\Lambda\)-coefficient
is \(-q^3\) on \(q^4=-1\).  The next contributions involving
\(\delta_{b,q}\) have relative valuation at least
\(v_\rho(\delta_{b,q})=16/3\): a \(\Lambda\)-term has the additional
factor \(\Lambda\delta_{b,q}\,dq\), and a \(dZ\)-term the factor
\(\lambda\delta_{b,q}\).  The characteristic-zero derivative of
\(q^{-3}-q^3\) is divisible by three.  None of these terms
affects the relative jet through order two.  Consequently the
relative \(\epsilon_{b,q}\)-correction to the monic frame is
\(-p_q\epsilon_{b,q}\), where \(p_q=q+q^{-1}\).  This follows from
\(\Omega_{\mathcal A}=-d\log x/(3u^2v^2kl)\) and
\(\Delta k/k=q\epsilon_{b,q}\),
\(\Delta l/l=q^{-1}\epsilon_{b,q}\).
For completeness, the coefficient before the critical-point
specialization is
\[
 W=-\frac{d}{dq}
 \left(\frac{Y_1-j_1}{Y_0-j_0}
                  -\frac{Y_1+j_1}{Y_0+j_0}\right)
   =\frac{q^{12}-q^{10}+q^8-q^6+q^4-q^2+1}
            {q^9-q^7+q^5}.
\]
With \(F=-q^4/(q^2+1)^2\), reduction modulo \(q^4+1\)
gives
\[
 W=-F/q^3,\qquad W''=0,\qquad
 \gamma^2W'+q^{-3}-q^3=-\gamma^2F'/q^3.
\]
These identities follow by putting the rational functions over
their displayed denominators and reducing their numerators.
Before this reduction, the numerator and denominator expansions
give
\[
 \rho^{11}\Omega_{\mathcal A}
  =\left\{q'(T)W(q(T))+
       \rho(q^{-3}-q^3)x+
       \rho^2\gamma W(q)p_q Z-\epsilon_{b,q}\gamma W(q)p_q\right\}dx
                                                        +O_{>2}.
\]
Here \(dZ=-x\,dx\).  In \(q'(T)W(q(T))\), the two
coefficients involving \(eW'\) in degree two add to
\(3e\gamma W'=0\), while the remaining degree-two coefficient
is \(\gamma^3W''/2=0\).  Thus the full monic frame is
\begin{equation}\label{three:full-fractional-canonical-frame}
 \rho^{11}\Omega_{\mathcal A}=
 \left\{-\frac{\gamma F}{q^3}
       -\rho\frac{\gamma^2F'+2eF}{q^3}\,x
       +\rho^2\frac{\gamma}{q^2+1}Z
       +\epsilon_{b,q}\frac{\gamma F}{q^3}(q+q^{-1})\right\}dx
                                                      +O_{>2}.
\end{equation}

\paragraph{The complete relative jet through order two.}
Return to the elliptic coordinates \(U=-Z,V=x\),
\(\omega=-dx\), and to \(v=\overline{u_E/\rho^3}\).
Retain the coefficient table
\eqref{three:jet-table}.  The strong numerator \(ka^2H_s\)
has the same \(\epsilon_{b,q}\)-jet as \(k^3h\), since
\(a-k\) has valuation six, hence relative valuation four,
and the variation of
\(H_s\) has valuation greater than two.  Its linear
\(\epsilon_{b,q}\)-coefficient is zero in characteristic three.
The additional scaled source term is therefore
\[
                         -\rho^{-2}\epsilon_{b,q} p_q s_0\omega.
\]
For the target, the leading numerator divided by \(\rho^8\) is
\[
 N=b_xq^{-2}+c_xq^{-4}+b_yq^4+c_yq^2.
\]
The change from \(k,l\), followed by the change of frame, is
\[
 \begin{split}
 &(b_xq^{-1}+c_xq^{-5}+b_yq^5+c_yq)
                         -(q+q^{-1})N\\
 &\hspace{25mm}=-(b_x+c_x)q^{-3}-(b_y+c_y)q^3.
 \end{split}
\]
Multiplication by the leading frame coefficient
\(-v\gamma q/D_0\) gives \(+L_1\omega\).  Since
\(d(-L_1x)=L_1\omega\), the additional displacement is
\(-\epsilon_{b,q}L_1x\).  Thus the two complete jets are
\begin{equation}\label{three:fractional-full-jets}
\begin{split}
 h_{\rm map}&=\rho KZ-\epsilon_{b,q}L_1x
                      +\rho^2(L_1Zx+M_1x)+O_{>2},\\
 u_E\zeta&=\rho^{-2}s_0\omega+\rho^{-1}s_1x\,dx
            -\rho^{-2}\epsilon_{b,q} p_q s_0\omega
                       +s_\eta\eta+s_H\omega+O_{>0}.
\end{split}
\end{equation}
The constant formal translation is retained separately as \(C\).

These expansions remain complete after adjoining the good target
coordinates or any further finite extension.  Indeed
\[
 (u_E/\rho^3)^4=L^{-4}(A_4+2A_2s_E+s_E^2),
 \qquad v_\rho(s_E)=4,
\]
so \(u_E/\rho^3\) differs from a unit in an unramified extension
of \(L_0\) first in order four.  The good target equation differs
from \(E_0\) first in order six.  The two actual affine source
equations and the coefficients of their differentials through order
two belong to \(L_0\), apart from the displayed whole constant
\(\epsilon_{b,q}\).  An additional first nonconstant map coefficient
of order \(0<\nu\leq2\) would consequently have zero
differential.  It is a cube of a rational function on \(E_0\).
A nonconstant rational function with its only pole at \(O\) has
pole order at least two, so such a cube has pole order at least six.
The actual node bound is \(\lfloor3\nu\rfloor\).  It excludes
\(\nu<2\).  At \(\nu=2\), the only possible pole-six
principal part has nonzero order-zero central reduction, whereas
the actual central map reduces to \(O\); the listed terms have
pole at most five and cannot cancel it.  Thus it is absent as well.
This argument applies to every fractional value of \(\nu\) in
every finite extension.  Constant coefficients are absorbed in
\(C\).

For \(q=1,-1\), the compatible roots lie in \(L_0\) and
their relative corrections begin in order four.  The symmetric
chart at \(-1\) gives the same conclusion.  On the two inherited
components the affine coordinate changes displayed in
\eqref{three:inherited-attachment} are defined over \(L_0\)
through order two.  The same node argument excludes additional
fractional nonconstant coefficients on these four components.

The integer coefficients follow from the original coordinate
increments after \eqref{three:target-kernel} and the frame above.
The identities
\[
                    F''/2=0,\qquad \gamma^2G''/2+H=0
\]
in the critical algebra check respectively the absent
second Taylor term and the fact that the second-order
target differential is
\(L_1d(Zx)+M_1dx\), where \(d(Zx)=(Z-x^2)dx\).
They can be checked by differentiating each of the four
numerator monomials in \(G\), then reducing by
\((q^2-1)(q^4+1)\).

Use the good pole \(P_*=(0,0)\).  It avoids all constant
and node images, and
\[
        \eta_{P_*}=-\omega/U,\qquad
                    \eta-\eta_{P_*}=d(V/U).
\]
Put \(H_0=-1/U\), \(D_E=d/\omega\).
If \(\theta_E\psi=Az+Jz^3+\cdots\), the integer-order polar
contribution, including the constant translation, is
\begin{equation}\label{three:complete-polar-block}
\begin{split}
 {\mathcal B}^{(0)}_q={}&-s_0A^3/\rho^2
       +(s_1A^2+s_0KA)D_EH_0(C)/\rho
       +s_\eta J^3-s_HA^3\\
       &+(s_1KA-s_0L_1A-s_0K^2/2)J-s_0M_1A^2
                      \pmod{\text{positive valuation}}.
\end{split}
\end{equation}
Here is a residue derivation specifying the attachment
terms.  For the proper map \(\psi+C\), the Hodge source
has period \(-A^3\).  The source \(\eta\) has period
\(J^3\); its extra attachment term is positive since
\(\eta_{P_*}\) vanishes to order two at \(O\).
The exact source \(x\,dx=-dZ\) contributes
\(\Res_O[-Z(\psi+C)^*\eta_{P_*}]=A^2D_EH_0(C)\).
For displacement
\(h=\rho KZ+\rho^2(L_1Zx+M_1x)\), the change of the
whole moving-pole residue is minus the residue at \(O\)
of the source times
\[
                    hH_0(\psi+C)+(h^2/2)D_EH_0(\psi+C).
\]
Only division by two occurs.  The formal expansions
\[
 U=z^{-2}+z^2+\cdots,\ V=-z^{-3}-z+\cdots,\quad
 \omega=(1+z^4+\cdots)dz
\]
give
\[
\begin{array}{c|c}
\text{integrand}&\Res_O\\ \hline
 \omega ZxH_0(\psi)&AJ\\
 \omega xH_0(\psi)&A^2\\
 \omega Z^2D_EH_0(\psi)/2&J/2\\
 x\,dx\,ZH_0(\psi)&-AJ\\
 \omega Z^3H_0(\psi)&0\\
 \omega ZH_0(\psi+C)&-A D_EH_0(C)
\end{array}
\]
because \(H_0(\psi)=-A^2z^2+AJz^4+\cdots\) and
\(D_EH_0(\psi)=Az+Jz^3+\cdots\).
The unit residues may be evaluated at \(C=0\), because translating
by a formal \(C\) changes them by terms of positive valuation.
The displayed negative translation term retains its full \(C\)-dependence.
These identities prove \eqref{three:complete-polar-block} for the
integer-order contribution to the finite flat polar trace, also when
poles collide.

\paragraph{The proper fractional block.}
The pole \(P_*=(0,0)\) and the function \(H_0=-1/U\) are
as in the proper polar calculation.  One has
\[
 D_EH_0=2V/U^2,\qquad D_E^2H_0=1.
\]
For every formal constant \(C\),
\begin{equation}\label{three:fractional-translation-residue}
 \operatorname{Res}_{O}\bigl(\omega xH_0(\psi+C)\bigr)=A^2.
\end{equation}
Indeed \(x=-z^{-3}-z+\cdots\), and the coefficient of
\(z^2\) in \(H_0(\psi(z)+C)\) is
\(A^2D_E^2H_0(C)/2=-A^2\).
The Hodge proper period is translation invariant and equals
\(-A^3\).  Hence the new source term contributes
\(\rho^{-2}\epsilon_{b,q} p_q s_0A^3\), and moving the entire
finite flat polar divisor by \(-\epsilon_{b,q}L_1x\) contributes
\(\rho^{-2}\epsilon_{b,q} s_0L_1A^2\).  The additional whole
proper block is exactly
\begin{equation}\label{three:fractional-proper-block}
 \rho^{-2}\epsilon_{b,q} C_q,\qquad
 C_q=s_0A^2\bigl((q+q^{-1})A+L_1\bigr),
                    \pmod{v_\rho>0}.
\end{equation}
Its products with the order-one jet have valuation at least
\(1/3\), and its quadratic products have valuation at least
\(2/3\).  The source terms and map terms omitted in
\eqref{three:fractional-full-jets} have positive valuation in
the full polar trace: its pole is away from the attachment and
its finite flat trace is integral, also for colliding poles and
inseparable reduced maps.

Thus the complete central polar contribution is
\[
             {\mathcal B}^{(0)}_q+\rho^{-2}\epsilon_{b,q}C_q
                                  \pmod{v_\rho>0}.
\]

The selected diagonal supplies further equations that
cannot be imposed on an arbitrary local trace kernel.
Its actions on the central components are
\[
 \delta_{\mathsf S}q/\rho^2=-1/[q(q^2+1)],\quad
 \delta_{\mathsf T}q/\rho^2=q^5/(q^2+1),\quad
 \delta_{\mathsf S}Z=1/[q(q^2+1)],\quad
 \delta_{\mathsf T}Z=q^3/(q^2+1).
\]
The last two coefficients belong to \(\F_3^\times\)
on the critical scheme.  Thus same eliminates the
\(q=\pm1\) components, and opposite eliminates the
four \(q^4=-1\) components: a nonzero AS translation
has rational quotient, so an invariant map to \(E_0\)
is constant.  On the two inherited new components
both generators act as \((U_f,V_f)\mapsto(U_f-1,V_f)\).
Same eliminates them, whereas opposite allows them.
The own components were already eliminated by the
actual old columns.

Vanishing of the target Hodge coefficient on the
eliminated components first gives
\[
 c_y=-b_x,\ b_y=-c_x\quad(\text{same}),\qquad
 c_y=b_x,\ b_y=-c_x\quad(\text{opposite}).
\]
Write \(Q_{\mathsf S},Q_{\mathsf T}\) for the coefficients of
\(\delta_{\mathsf S}q/\rho^2,\delta_{\mathsf T}q/\rho^2\) displayed above.
Put \(Q=Q_{\mathsf S}+Q_{\mathsf T}\) or \(Q_{\mathsf S}-Q_{\mathsf T}\)
on an allowed central component.  Pointwise \(Q=-1/q\), but differentiate
its full rational expression before using that equality.
The actual source formal displacement is
\[
 \rho d+\rho^2e_1x+\cdots,\qquad
 d=-Q/\gamma,\quad e_1=-Q'+2eQ/\gamma^2.
\]
The fractional displacement changes under this diagonal first in
order \(4/3+1>2\).  The nonconstant order-two coefficient of
\(\varphi\mathsf K-\varphi=P_K\) is therefore \(Ae_1+Kd=0\).
After \eqref{three:jet-table} this is the
division-free equation \((GQ)'=0\).
Its numerator modulo \(q^4+1\) is
\(2c_x(1+q^2)\) in the same case and modulo \(q^2-1\)
is \(c_x\) in the opposite case.  The denominators
are units.  We obtain
\begin{equation}\label{three:second-jet}
 c_x=b_y=0,\qquad c_y=-\sigma b_x,\qquad
                  \overline{\theta_E(P_K)/\rho}=vb_x .
\end{equation}
The last coefficient is one global value, including
on the two allowed inherited components.  Write
\(b=b_x\).  In particular \(P_K=0\) implies \(b=0\).

After these relations
\(FG'-F'G=0\) and \(s_0H=s_\eta G\) in the relevant
critical algebra.  They follow by inserting
\(G=b(q^{-1}-\sigma q^3)/D_0\).
Thus the coefficient of \(D_EH_0(C)\) in
\eqref{three:complete-polar-block} is zero, for every
fractional constant translation.  Also
\(s_1A=-s_0K\), and \(1+1/2=0\) in characteristic
three cancels the \(K^2\) terms.  The unit block is
\begin{equation}\label{three:central-unit-block}
                 s_\eta(J^3+A^2J)-s_HA^3-s_0M_1A^2 .
\end{equation}

On an inherited new component, set \(a=r_0=\pm\iota\).
The actual affine coordinates through order two are
\[
 V=Y^3-\rho+\rho^2Y+O(\rho^3),\qquad
 S^3-S-Y^2=\rho Y^3+\rho^2(1-Y^4)+O(\rho^3).
\]
Thus \(X=S+\rho Y^3+\rho^2(1-Y^4)\) gives
\(Y^2=X^3-X\pmod{\rho^3}\).
The actual node parameter constructed above has expansion
\begin{equation}\label{three:inherited-attachment}
 z=-aY/X^2-\rho a/X^3
       +\rho^2aY(X^{-5}+X^{-3}-X)+O(\rho^3).
\end{equation}
For an explicit derivation, the first three Hasse Taylor
coefficients of \(g(-a+\Delta)\) are \(1,a,-1\);
insert
\[
 q=-r/(1-\rho V/U),\quad
 r=a+a\rho^3Y^3+O(\rho^4),\quad
 U=X^3-\rho Y^3-\rho^2(1-Y^4)
\]
in \(z=(Z_c-g(q))/\rho\).
All integer-three terms start in order twelve and
\(r_0-a\) starts in order four.  This gives the whole
rational coefficients in \eqref{three:inherited-attachment}.
Since \(D_E(-aY/X^2)=a\), its displacement terms are
\[
                    -X^{-3},\qquad
                    Y(X^{-5}+X^{-3}-X).
\]
The first is regular at \(O\); the second has precisely
the principal part of \(-XY\), of pole order five.
In particular there is no unaccounted simple attachment
pole.

After \eqref{three:second-jet}, on this component
\[
\begin{aligned}
 u_E\beta&=A\omega-\rho^2va(d_x-d_y)\omega+\text{positive},
                         &A&=-vb,\\
 u_E\zeta&=\rho^{-2}s_0\omega-s_0Y^2\omega
                   -v(h_k-h_l)\omega+\text{positive},
                         &s_0&=vah .
 \end{aligned}
\]
The node bound excludes a closed nonconstant term of
order one.  At order two its only possible cube is
\(X^3\), of pole six, which has nonzero central
order-zero reduction and cannot be cancelled by the
pole-five attachment above.  Thus, retaining the
constant translation \(C\), the actual map displacement
is \(\rho^2M_aY\), where \(M_a=va(d_x-d_y)\).
Since
\[
                    -Y^2\omega=\eta+d(XY),
\]
the whole inherited polar block is
\begin{equation}\label{three:inherited-block}
 -s_0A^3/\rho^2+s_0(J_a^3-A^2J_a)
                   +v(h_k-h_l)A^3-s_0M_aA^2 .
\end{equation}
Indeed the proper \(\eta\) term gives \(J_a^3\),
the exact \(XY\) term gives \(-A^2J_a\), and moving
the pole by \(\rho^2M_aY\) gives \(-s_0M_aA^2\).
There is no negative constant-translation term, because
the leading Hodge proper cup is translation invariant.
These observations justify every term of
\eqref{three:inherited-block} with the actual node
parameter.

The negative \(\rho^{-2}\) terms cancel on the whole
six-point algebra: each coefficient of \(s_0A^3\)
is an odd function of \(q\).  On the inherited pair
their coefficients are opposite and their \(A\)'s
are equal.

After \eqref{three:second-jet}, in the same case and on \(q^4=-1\),
\[
 F=q^2,\quad G=-bq,\quad H=b(1+q^2),\quad
 \gamma^4=1,\quad A=v\gamma bq,\quad
 s_0=-v\gamma hq^2,
\]
so that
\[
 C_q=-v^4hb^3(1+q^2),\qquad
                   c(q)C_q=-v^4hb^3q.
\]
In the opposite case these four reduced maps are constant, so
\(A=0\) and \(C_q=0\).  Adding the four components with
the compatible roots of
\eqref{three:compatible-central-constants} gives a single term
\begin{equation}\label{three:whole-fractional-block}
             \rho^{-1}\varpi_b\,\widetilde C+O_{>0},
 \qquad \widetilde C\in\mathcal O_{L_0},\qquad
 \overline{\widetilde C}
       =\sum_{q^4=-1}\frac{c(q)}{\iota}C_q=0.
\end{equation}
All coefficients may be lifted in \(L_0\); the target units,
critical lifts, and coefficients differing first in order four
give positive errors after multiplication by
\(\rho^{-1}\varpi_b\).  The last equality follows from
\(\sum_{q^4=-1}q=0\).  Since \(v_\rho(\widetilde C)\geq1\),
the valuation of the entire term is at least \(1/3\).

\paragraph{The global third coefficient.}
The third jet is controlled by the same global point
\(P_K\).  For the central coordinate, the original
normalizers have, through order four, the rational
M\"obius expression
\[
 q\longmapsto r\,\frac{N+\ell a}{D-\ell a},\quad
 N=\frac{qs}{r+q},\quad D=\frac{rs}{r+q},\quad
 \ell=\lambda/\Lambda,\quad a=1\ \hbox{or}\ 2r^2 .
\]
Here \(\ell=\rho^2+O(\rho^6)\), and changes of \(r\)
and of the remaining \(\Lambda\)-coefficients start in
order six.  Expanding the displayed fraction gives
the first vector field \(a(r+q)^2/(rs)\) and half
its product with its derivative as the second
coefficient.  The two fields commute.  The selected
diagonal therefore has the exact required expansion
\[
              \Delta q=\rho^2Q+\rho^4QQ'/2+O(\rho^6).
\]
At the affine two-torsion point \(x=Z=0\) this gives
its invariant formal displacement
\[
 \rho d+\rho^3d_3+O(\rho^4),\qquad
 d=-Q/\gamma,\quad
 d_3=-QQ'/(2\gamma)+eQ^2/\gamma^3 .
\]
The exact translation formula from the two-torsion
point is \(V(P+h)=V(h)/U(h)^2\), whose invariant
coordinate is \(-x+O(x^5)\); thus no order-three
term has been lost.
Use the selected diagonal on its allowed central components.
The exact normalizer formula involves only \(r,s,\Lambda,\lambda\), so its
displacement coefficients are unchanged by the choice of \(b_q\).
The additional map term
\(-\epsilon_{b,q}L_1x\) has difference
\(+\rho\epsilon_{b,q}L_1d+O_{>3}\), because the invariant
coordinate there is \(-x+O(x^5)\).  The complete target
identity through valuation three is therefore
\begin{equation}\label{three:fractional-third-jet}
 \theta_E(P_K)=\rho Ad+\rho\epsilon_{b,q}L_1d
       +\rho^3\bigl(Jd^3+Ad_3+Kd^2-M_1d\bigr)+O_{>3}.
\end{equation}
The cancellation of the other cubic terms follows directly from
\[
 Ad_3+Kd^2
  =vQ\bigl(GQ'/2-G'Q\bigr)-3veGQ^2/\gamma^2=0:
\]
use \((GQ)'=0\), then \(1+1/2=0\) in characteristic three.  Terms of differential
order \(\nu>2\) acquire a further order under the selected
diagonal, and thus do not enter this equation.  A closed
nonconstant term is a cube; its difference under the diagonal
acquires at least three orders.  This also controls terms from
any larger good-reduction field.

For the same diagonal on \(q^4=-1\), one has
\[
 d=1/(q\gamma),\qquad Ad=vb,\qquad
 L_1d=vb(q+q^{-1}),\qquad
 \epsilon_{b,q}L_1d=\epsilon_b\,vb/\iota+O_{>2}.
\]
Choose lifts of the residue constants in the unramified
coefficient field.  The common coefficient \(T_3\) is defined by
\begin{equation}\label{three:corrected-global-third-coefficient}
 T_3=
 \begin{cases}
 \displaystyle\overline{\rho^{-3}
   \left(\theta_E(P_K)-\rho\widetilde{vb}
                -\rho\epsilon_b\,\widetilde{vb}/\iota\right)},
                                      &\text{same},\\[2mm]
 \displaystyle\overline{\rho^{-3}
   \left(\theta_E(P_K)-\rho\widetilde{vb}\right)},
                                      &\text{opposite}.
 \end{cases}
\end{equation}
The compatible lifts just used have error first in order four:
the original coefficients differ from their unramified lifts by
a multiple of three, the critical lifts and Morse coefficients
first change in order four, and
\(u_E/\rho^3=\widetilde v+O(\rho^4)\).  Thus the quantities
inside the displayed residues have valuation at least zero.
The value is common to all allowed components because the left
side of \eqref{three:fractional-third-jet} is the single point
\(P_K\), and its whole term of valuation \(7/3\) has just
been subtracted.  In the opposite case both central allowed
components and both inherited components have the expansion
without that term.  Consequently
\begin{equation}\label{three:third-jet}
 T_3=Jd^3-M_1d,\qquad
       J=\gamma^3\{q^3T_3-v(d_x+d_yq^6)/D_0\}.
\end{equation}
These equations also hold when \(A=0\) or \(b=0\).

On either inherited allowed component, the opposite
diagonal fixes the original \(y\) and sends \(r\) to
\(\zeta_3r\).  Its exact action is
\[
 Z_c'=\frac{(1+\Lambda Z_c)K_0(r)/K_0(\zeta_3r)-1}{\Lambda},
                        \qquad K_0(r)=(r+1)/(r-1).
\]
Since \(Y=aZ_c/\rho\), expansion gives
\(Y'=Y+\rho+O(\rho^4)\).  The coefficients of
orders two and three vanish:
\(\lambda/\Lambda\) has its next term in order six and
\(r-r_0\) starts in order three on this chart.
The constant affine \(E_0\) identification can be
continued through order three with \(Y\) fixed,
because its \(X\)-derivative is a unit.  Its formal
displacement at \(X=Y=0\) is \(-\rho+O(\rho^4)\).
It follows that the very same \(T_3\) satisfies
\begin{equation}\label{three:inherited-third}
                         J_a=M_a-T_3 .
\end{equation}

Substitute
\eqref{three:third-jet} into
\eqref{three:central-unit-block}, and
\eqref{three:inherited-third} into
\eqref{three:inherited-block}.  The results, after
summing the indicated whole residue schemes, are
\[
\begin{array}{c|l}
 \text{components}& \text{sum of unit periods divided by }v^4\\ \hline
 q^4=-1\quad(\text{same})
       & b^3h_l+h d_y^3\\
 q^2=1\quad(\text{opposite})
       &-b^3h_k-b^3h_l+h d_x^3+h d_y^3\\
 a=\iota,-\iota\quad(\text{opposite})
       &-h(d_x^3-d_y^3)+hb^2(d_x-d_y)+b^3(h_k-h_l).
\end{array}
\]
The following reduction rules compute these sums for arbitrary coefficients.
In the first row reduce \(q^4=-1\),
\(D_0=-q^2\), and every even power of \(\gamma\)
by \(\gamma^2=-q^3(q^2+1)^3\).
The trace of \(q^n\) is zero unless \(4\mid n\),
when it is \((-1)^{n/4}\).
For the second row reduce \(q^2=1,D_0=1\);
the trace of an odd power is zero and that of an
even power is \(-1\).
Use \((a+b)^3=a^3+b^3\) before either reduction.
For the last row use \(a^2=-1\), \(A=-vb\),
\(s_0=vah\), \(M_a=va(d_x-d_y)\); all odd powers
of \(a\) sum to zero and the sum of \(a^2\) is one.
More explicitly, applying these rules to the four summands
\(s_\eta J^3,\ s_\eta A^2J,\ -s_HA^3,\ -s_0M_1A^2\),
in that order and dividing by \(v^4\), gives
\[
\begin{array}{c|rrrr}
 q^4=-1
   &hd_y^3&-hb^2d_x&b^3h_l&hb^2d_x\\
 q^2=1
   &h(d_x^3+d_y^3)&hb^2(d_x+d_y)&-b^3(h_k+h_l)&-hb^2(d_x+d_y).
\end{array}
\]
In each entry every coefficient of \(T_3^3,T_3\) is zero.
The sums of the four entries are the first two rows above.
Adding the last two rows, using \(2=-1\), gives
\begin{equation}\label{three:fine-period}
 \begin{array}{ll}
 \text{same:}&
       \bar A_4(b^3h_l+h d_y^3),\\[1mm]
 \text{opposite:}&
       \bar A_4\{b^3h_l-h d_y^3+hb^2(d_x-d_y)\}.
 \end{array}
\end{equation}
We used \(v^4=\bar A_4\), which follows from
\(u_E^4=-f'(s_E)\) and \(3/\rho^{12}=-1/L^4\).
The whole fractional contribution has positive valuation by
\eqref{three:whole-fractional-block}.  Thus
\eqref{three:fine-period} gives the complete reduced fine periods
before the external factor \(\bar c_E\) in \eqref{three:good-cup}.

\subsection{Global old traces, cusp gluing, and endpoint transport}

We next identify the source coefficients in
\eqref{three:fine-period} intrinsically.
The map \(\alpha_3\) traces \(z\), and \(\beta_3\) traces
\(w\), with the chain orientation fixed above.
On the old curve obtained by tracing \(z\), the relevant
ordinary component has \(y=0,\ x=w^3\).
Modulo three,
\[
 P_z=z(z-x)^2,\quad
 \frac{ka^2H_s}{P_z}
                =\frac{zH_s(z-x,w)}{z-x}.
\]
The complete monic finite-root residue is
\(xH_s(0,w)\), including the double root.
The old plane equation is
\[
         F_{\rm old}
          =yw^3+y^2w^2+(y^3-6y)w+3,
 \qquad \Omega_{\rm old}=dw/(F_{\rm old})_y .
\]
On \(y=0\) its frame is \(dw/w^3\).
Consequently the actual global canonical trace has
ordinary restriction
\begin{equation}\label{three:nu}
                         \nu=H_s(0,t_0)\,dt_0 .
\end{equation}
The weak correction divided by \(P_z\) is
\((z-x)wJ\), with no finite pole, so its trace is zero
there.  Three-multiple errors likewise reduce to zero.
Thus \(\nu_0=h,\nu_1=h_l\) for the original \(\zeta\).

The differential \(\nu\) is regular at every cusp:
on each normalized cusp chart it is the canonical
finite trace of the regular source differential, and
finite duality preserves regular dualizing forms.
Formula \eqref{three:nu} gives regularity at every fine
supersingular point.  At a wild coarse point the marking
quotient has ramification index three and different four.
A pole of order \(m\) downstairs would pull back to order
\(4-3m\); regularity upstairs therefore permits only
\(m\leq1\).  These wild points are the only possible poles.

The exact old trace compatibility is
\begin{equation}\label{three:cartier-source}
                         C(\nu)=\kappa_e,
\end{equation}
where \((\kappa_e,\kappa_c)\) is the actual lower
Rosenlicht reduction, and \(C\) is the relative
Cartier trace.
The generic square made by
\(\alpha_3,\beta_3,\alpha_2,\beta_2\) is Cartesian:
two length-two chains with their common length-one
chain concatenate to the cyclic length-three chain.
Trace and pullback thus give
\[
 \Tr_{\beta_2}\Tr_{\alpha_3}\zeta
                  =-\Tr_{\alpha_2}\beta_2^*\kappa
\]
by \eqref{three:old-trace-source}.
For \(x\) a unit and \(y=-3/x\),
\(P_z\bmod3=z(z-x)^2\) and \(P_{z,x}=z(z-x)\).
The trace of the lower \'etale form \(f(z)dz\)
is the finite residue of
\(-f(z)P_{z,x}dz/P_z=-f(z)dz/(z-x)\), hence
\(-f(x)dx\).  The connected coordinate is
\[
 e=-3/z=x(z^2+xz+x^2-6),\quad
 \bar e=x(z-x)^2,\quad
 \bar e_x=z(z-x),\quad \bar e_z=-x(z-x).
\]
For \(g(e)de\) its multiplication trace vanishes
at the two reduced roots, and its differential
trace is the residue of \(xg(e)dz\), also zero.
Thus the right-hand old restriction is \(\kappa_e\).
The sole component over the left-hand canonical
target has relative Frobenius degree three, exhausting
the generic degree; its canonical trace is Cartier,
locally \(t^{3n+2}dt\mapsto s^n ds\), \(s=t^3\).
This proves the identity with its relative
coefficient convention.

At a wild point the actual old trace satisfies
\[
\begin{split}
 \alpha_3^*\Tr_{\alpha_3}(r_c\mathfrak b)&=0,\\
 \alpha_3^*\Tr_{\alpha_3}(r_c\mathfrak e)
       &=r_c(t_c+r_c)\mathfrak b,\\
 \alpha_3^*\Tr_{\alpha_3}(q_c\mathfrak b)
       &=(t_c+r_c)^2\mathfrak b .
\end{split}
\]
These formulas follow by expanding \(k_c=t_c-s_c+r_c\)
and selecting the invariant monomials under \(\mathsf S\).
On the canonical branch \(r_c=0,t_c=s_c\),
\(\mathfrak b=-ds_c/s_c^3\).
Expanding each \(B'\)-coefficient as a constant plus pure
\(r_c\)- and \(s_c\)-series shows that every nonconstant
coefficient has zero residue there: positive \(r_c\)-powers
vanish or introduce a factor three through \(r_cs_c=-3\),
and positive \(s_c\)-powers leave a regular differential.
Consequently \eqref{three:coarse-residue-coefficient} gives
\begin{equation}\label{three:wild-residues}
 \Res_s\nu=-\overline{c_{\zeta}}(0)=B_s,\qquad
              \sum_{s\ {\rm wild}}\Tr B_s=0 .
\end{equation}
The last equality is the proper residue theorem.
For the fine parameter \(t_0\), the coarse parameter is
\(n=t_0^3/(1-t_0^2)\).  In characteristic three,
\[
               \frac{dn}{n}=-\frac{t_0}{1-t_0^2}\,dt_0.
\]
A regular coarse remainder pulls back with order at
least four.  Consequently the fine jets at a wild point
are \(h=0\) and \(h_l=-B_s\).

We also need whole-parameter transport at the two
ends.  The V\'elu formulas above preserve the same
cyclic-four subgroup.  The source parameter of the
chain on \(C_3\) reduces to \(l\), and its target
parameter on \(C_0\) reduces to \(k\):
\[
 \frac{(-3/w)^3-6(-3/w)+w}{4}\longmapsto l,\qquad
 \frac{(-3/z)^3-6(-3/z)+z}{4}\longmapsto k.
\]
These are identities of whole reduced rational
functions, so there is no second-jet change of
coordinate.  The two supersingular labels differ
by Frobenius cubed.  On \(E_0\), \(F^2=[-3]\);
every cyclic prime-to-three subgroup, and the
auxiliary four-marking since \(-3=1\bmod4\),
is fixed by \(F^2\).  Thus the labels and the
target coefficients are in \(\F_9\).
Only on this finite set does the paired end
have cubic coefficient conjugation.

The exact Kummer character coefficients of
\eqref{three:target-kernel}, after multiplication
by \(9(1-x^2)^2(1-y^2)^2/(dx/x)\), are
\[
\begin{split}
 C_{11}&=4a-2(x+y)(b+c)+(x+y)^2d,\\
 C_{21}&=2a+2xb-(x+y)c-x(x+y)d,\\
 C_{12}&=2a-(x+y)b+2yc-y(x+y)d,\\
 C_{22}&=a+xb+yc-3d .
\end{split}
\]
They follow from the exact inverse-different identities
\[
 \frac1{P_z'}=-\frac{u^2+2u}{3(1-x^2)(1-y^2)},\qquad
 \frac z{P_z'}=\frac{(x+y)u-xu^2}{3(1-x^2)(1-y^2)}
\]
and their \(w,v\) counterparts.
Same invariance sets \(C_{11}=C_{22}=0\);
opposite sets \(C_{21}=C_{12}=0\).
Reducing gives \(a=-yc,b=-yd\) on \(x=0\), and
\(a=-xb,c=-xd\) on \(y=0\).
Together with \eqref{three:second-jet} these yield
the actual nonclosed outer principal parts
\[
 W_{C_3}=\frac{b\,l^{-2}-d_xl^{-1}}{\bar c_E}
                  +\text{closed terms},\qquad
 W_{C_0}=\frac{\sigma b\,k^{-2}+d_yk^{-1}}{\bar c_E}
                  +\text{closed terms}.
\]
Using \eqref{three:translations} in the natural tame
moduli parameters and the finite \(\F_9\) conjugation
therefore gives
\begin{equation}\label{three:end-jets}
                \sigma b=\epsilon b^3,\qquad
               d_y=-\epsilon d_x^3,\quad d_y^3=-\epsilon d_x .
\end{equation}
Arbitrary source coefficients are not cubed in
this transport; their traces always use relative
Frobenius.

For the coarse endpoints let \(s\) denote their
common target tame label.  With
\(p=w_E(P)/\bar c_E\in\F_3\), the actual values are
\begin{equation}\label{three:end-values}
 W_{{\rm own},0}=W(s)^3,\qquad
 W_{{\rm own},\infty}=\epsilon W(s)+p .
\end{equation}
Their difference cubed is
\(W(s)-\epsilon W(s)^3-p\).
This uses Frobenius on the finite supersingular set,
not an inverse Frobenius on an ordinary function field.

\subsection[Wild values and the three possible coefficients A2]{Wild values and the three possible coefficients \(A_2\)}

The values in \eqref{three:end-values} are finite even when
\(\bar A_2=0\).  We give the required node argument.
For a normal node
\({\mathcal R}[[x,y]]/(xy-\varpi^e)\) at an
ordinary--own attachment, the good parameter
\(f=-X_g/Y_g\) is regular and both original generic
branch images lie in the smooth additive identity
domain.  There
\[
          f/u_E=-w_E+s_Ew_Ez_E .
\]
It is integral at the two vertical primes; at
horizontal primes \(u_E\) is a unit.
Normality therefore makes \(f/u_E\) integral at the
node.  Since \(1/Y_g=-f^3U(f)\), with \(U\) a unit,
\[
                    w_E=-f/u_E-s_E(f/u_E)^3U(f).
\]
Thus \(w_E\) is integral and has the same finite
value on both branches.  Rational connecting
chains contract to this normal node; functions
descend because the proper birational contraction
has pushforward \(\calO=\calO\).
The hypotheses on the ordinary branch follow from
the N\'eron mapping property; those on the own
branch were proved above.  This establishes the
actual endpoint values for all \(\bar A_2\).

At a full-wild point represent the supersingular
object by
\[
 E_0:y^2=x^3-x,\qquad u(x,y)=(x+1,y).
\]
The group subtraction formula gives
\(u-u^2=(x^3,-y^3)=-F_3\).
A cyclic prime-to-three subgroup stable under \(u\)
is consequently Frobenius stable.
The full two-torsion is also rational over \(\F_3\).
Every full-wild point of the oriented tame curve
is therefore \(\F_3\)-rational.
Since \(W\) descends from the original rational map,
\[
                        W(s)^3=W(s).
\]
The actual quotient parameter is \(n=t_0^3/(1-t_0^2)\),
and \(\theta=-dn/n\).
At a regular function's value \(n=0\), the derivation
\(D_\theta=-n\,d/dn\) and its square vanish.
Equation~\eqref{three:ordinary-ode} gives
\begin{equation}\label{three:wild-value}
                         (1+\bar A_2)W(s)=0 .
\end{equation}

The selected translation has the following exact
arithmetic constraint:
\begin{equation}\label{three:torsion-constraint}
 P_K\ne0\ \Longrightarrow\
       \bar A_2=\bar A_6=-1,\quad b^2=1,\quad
       \epsilon=\sigma,\quad\SS_{\rm wild}=\varnothing .
\end{equation}
Indeed nontrivial conjugation over \(\Q(\zeta_3)\)
sends \(\mathsf K\) to \(\mathsf K^{-1}\), so it sends \(P_K\)
to \(-P_K\).  Its \(X\)-coordinate is rational and
\(Y\in\sqrt{-3}\Q_3\).
The complete three-division polynomial, divided by
three, is
\[
 X^4+4A_2X^3+6A_4X^2+12A_6X
                              +12A_2A_6-3A_4^2 .
\]
A negative rational valuation of \(X\) would make
\(X^4\) uniquely smallest; a unit \(X\) would force
a unit \(Y\), impossible in \(\sqrt{-3}\Q_3\).
Thus \(X\in3\Z_3\).
Writing \(Y=\sqrt{-3}y_0\) in the curve equation
gives \(y_0\) a unit and \(\bar A_6=-1\).
The constant term of the division polynomial must
be in \(9\Z_3\), giving
\(\bar A_2\bar A_6=\bar A_4^2=1\).
The good formal coordinate of this point has order
one, by \(v_\rho(s_E)=4,\ v_\rho(u_E)=3,\
v_\rho(Y)=6\).  Equation~\eqref{three:second-jet}
therefore makes its coefficient \(b\) one nonzero
global constant.  Comparing the double-pole terms
in \eqref{three:ordinary-ode} gives
\(\bar A_2b^2=-1\), hence \(b=\pm1\).
The Fricke equality was proved after
\eqref{three:translations}.
Finally a double pole cannot descend through
a quotient of ramification index three, whereas
\(W\) does descend.  Thus no full-wild point occurs.

If \(\bar A_2=1\), then \(P_K=0\), \(b=0\), and
the complete principal part at each fine point is
\(-d_x/(\bar c_Et_0)\).
Equations~\eqref{three:fine-period} and
\eqref{three:end-jets} identify its fine contribution,
before the external \(c_E\), with
\[
               \sigma\epsilon\bar A_4\bar c_E
                          \sum_{\rm fine}\Tr\Res(\nu W).
\]
At a wild point \(W=0\) by
\eqref{three:wild-value}, and \(\nu\) has at most
a logarithmic pole.  There are no cusp residues.
The proper residue theorem makes this sum zero.
The complete coarse sum is, by
\eqref{three:coarse-period} and
\eqref{three:end-values},
\(-\bar A_4\bar c_E^4p^3\sum_{\rm wild}\Tr B_s=0\).
This proves the \(\bar A_2=1\) branch.

\subsection[The closed third poles when A2 is zero modulo three]{The closed third poles when \(\bar A_2=0\)}

Here \(P_K=0,\ b=0\), and
\(D_\theta^2W=W\).  The nonclosed principal part
is a simple pole.  Differentiating it twice can
produce at most a third pole, so the equation
excludes every closed pole of order greater than
three.  Write the complete local data as
\[
 W_{\rm pp}=A_st_0^{-3}+B_s^{\rm pp}t_0^{-1},\qquad
                 B_s^{\rm pp}=-d_x/\bar c_E .
\]
If \(u_s\) is the regular linear coefficient,
the equation gives \(u_s=-A_s-B_s^{\rm pp}\), and
\[
       (D_\theta W)_{\rm pp}
                     =-B_s^{\rm pp}t_0^{-3}-A_st_0^{-1}.
\]
In particular the closed third pole cannot be
omitted from \(\Res(\nu W)\).

Let \(S_w\) be the full-wild set on the actual
proper tame curve \(B\), and \(I=\calO_B(-S_w)\).
The simple principal parts \(A_s^{1/3}/t_0\) at
non-wild supersingular points, together with value
zero at \(S_w\), define
\[
                            \alpha\in H^1(B,I).
\]
There are no prescribed cusp poles.  This class
is intrinsic: changing a parameter changes the
closed cubic term by a regular cube and transforms
its root principal part by the same parameter
change.  The simple nonclosed term cannot
contribute to a cubic pole.
Equation~\eqref{three:wild-value} gives \(W=0\)
at \(S_w\).

We prove \(\alpha=0\), including its relative
boundary.  First the actual wild quotient has a
smooth lift over the original unramified ring.
In a coordinate reducing to \(t_0\) its action
and invariant are
\[
 h(t_0)=\frac{t_0+3}{1-t_0},\qquad
 n=\frac{t_0^3-9t_0}{1-t_0^2},\qquad
                  t_0^3+nt_0^2-9t_0-n=0.
\]
The last monic equation gives a free rank-three
algebra over \(R[[n]]\).  Its generic fixed field
has degree three, and normality of \(R[[n]]\)
then proves \(R[[t_0]]^{\langle h\rangle}=R[[n]]\).
The tame marking deforms \'etale; elsewhere the
effective stabilizers have order prime to three,
and the cusp marking action is free.  Hence \(B\)
has a smooth proper good model over \(R\).

In characteristic three its ramified trace table is
\begin{equation}\label{three:wild-trace-table}
 \Tr(1)=0,\quad \Tr(t_0)=-n,\quad
       \Tr(t_0^2)=n^2,\quad \Tr(t_0^{-1})=0.
\end{equation}
The first three are Newton identities for
\(t_0^3+nt_0^2-n=0\);
the last follows from \(t_0^{-1}=t_0+t_0^2/n\).
Thus
\[
       \Tr(\calO_{t_0})\subset(n),\qquad
                  \Tr(t_0^{-1}\calO_{t_0})\subset(n),
\]
including every regular remainder.

For \(\ell\nmid6M\), take actual pullback and
function trace on the \(\ell\)-isogeny correspondence.
At fine unramified charts they commute with
extracting the cubic-root principal part, since
\(\Tr(f^3)=\Tr(f)^3\).
At a ramified branch above \(S_w\), the preceding
trace inclusions put even its regular remainder
in \(I\).  At an unramified branch a stable kernel
takes a wild endpoint to another wild endpoint,
so its prescribed zero value is preserved.
This constructs the Hecke action on \(H^1(B,I)\)
with its full relative condition.

The original modular-map identity gives
\(T_\ell W=a_\ell W\).
On the actual correspondence the
sum of \(\varphi\) is \(a_\ell\varphi\); its possible
constant is zero at the marked infinity.
For the auxiliary two-marking choose representatives
\(\left(\begin{smallmatrix}1&2j\\0&\ell\end{smallmatrix}\right)\),
so all preserve that cusp marking.
Reducing in the original additive identity group
gives the stated function identity.
Its Fourier normalization is
\[
 T_\ell^{\rm fun}=V_\ell+\ell U_\ell,\qquad
 W(q)=-\sum_{3\nmid n}a_nq^n/n
\]
in this linear branch.  The equality
\(a_{\ell n}+\ell a_{n/\ell}=a_\ell a_n\)
checks every coefficient.  Extracting the root
does not change \(a_\ell\bmod3\in\F_3\), so
\begin{equation}\label{three:relative-eigen}
                         T_\ell\alpha=a_\ell\alpha .
\end{equation}

The original residual inertia excludes its image
in \(H^1(B,\calO_B)\).
Indeed for \(A_2\in3R\), the division polynomial
has Newton polygon joining \((0,1)\) to \((4,0)\).
Put \(\varpi^8=3,\ X=\varpi^2x,\ Y=\varpi^3y\).
The scaled equation reduces to \(y^2=x^3\);
the divided torsion polynomial reduces to
\(x^4-\bar A_4^2=x^4-1\).
Its eight nonzero points are distinct in the smooth
locus and lift by Hensel's lemma.
The additive coordinate
\(\overline{\varpi X/Y}\) identifies the original
\(E[3]\) with \((\F_9,+)\).
If inertia sends \(\varpi\) to \(\zeta_8\varpi\),
it acts on this coordinate by \(\zeta_8^{-1}\).
Thus its two characters are
\begin{equation}\label{three:inertia}
                         \omega_2^7,\ \omega_2^5 .
\end{equation}

A nonzero \(H^1(\calO_B)\) eigenclass with
\eqref{three:relative-eigen} lifts through the finite
torsion-free weight-two Hecke algebra to a
characteristic-zero tame-level eigensystem.
Serre duality gives the same eigenvalues, since
the transpose correspondence differs only by
scalar action on the cyclic subgroup and the
two-orientation, both trivial here.
The corresponding Jacobian has good reduction at
three, and its residual constituent is a subquotient
of a finite flat group scheme over the unramified
ring.  Raynaud's bound
\cite[Theorem 3.4.3 and Corollary 3.4.4]{Raynaud74}
makes its fundamental-character digits zero or
one.  With determinant cyclotomic, the possible
pairs are \(1,\chi_3\) or
\(\omega_2,\omega_2^3\);
the two-dimensional formulation and eigenvalue
lifting are also stated in
\cite[\S2.8, Proposition 4, and \S\S3.1.6--3.1.7]{Serre87}.
The digits of \(5=(12)_3\), \(7=(21)_3\) contradict
this bound.  Equality of away-Hecke traces identifies
the semisimple residual representations by
Chebotarev and Brauer--Nesbitt.
Hence the image of \(\alpha\) in \(H^1(\calO_B)\)
is zero.

The remaining boundary lies in
\(H^0(\calO_{S_w})/H^0(\calO_B)\).
For every \(\ell=2\bmod3,\ \ell\nmid6M\), the
polynomial \(X^2+X+1\) is irreducible on
\(E_0[\ell]\); no cyclic \(\ell\)-line is
\(u\)-stable.  Every branch above a wild point
is therefore a ramified orbit of three, whose
value trace is zero by
\eqref{three:wild-trace-table}.
Thus \(T_\ell=0\) on this boundary.
If \(\alpha\ne0\), \eqref{three:relative-eigen}
would give \(a_\ell=0\bmod3\) at every such
inert prime.  It follows that
\(E[3]^{\rm ss}\simeq E[3]^{\rm ss}\otimes\chi_3\),
by comparing traces also at the split primes.
But twisting \eqref{three:inertia} gives
\(\omega_2^3,\omega_2\), a different pair.
This contradiction proves \(\alpha=0\).

There is therefore a global rational function \(R_A\)
with the prescribed simple principal parts, no other
poles, and zero values at \(S_w\).
Apply the proper residue theorem to \(R_A\kappa_e\).
Its wild residues are zero by the prescribed values,
and it has no cusp residues.
Cartier residue adjunction and
\eqref{three:cartier-source} give
\[
                         \sum_{\rm fine}\Tr A_s\nu_2(s)=0 .
\]
After identifying the relative Frobenius
twist over a perfect residue field, Cartier is
\(C(\sum a_nt^ndt)=\sum a_{3n+2}^{1/3}t^ndt\).
Thus the preceding sum is the cube of the zero
sum of residues \(R_A C(\nu)\), with the residue
field traces transported by Frobenius.
The proper residue theorem for \(\nu W\), whose
wild residues are zero, separately gives
\[
                \sum_{\rm fine}\Tr(A_s\nu_2+B_s^{\rm pp}\nu_0)=0.
\]
Together these annihilate the complete fine
functional \eqref{three:fine-period}.
The coarse sum vanishes as in the preceding
branch because \(W=0\) at \(S_w\).
This proves the \(\bar A_2=0\) case, including
its closed third poles and its relative boundary.

\subsection[The oriented Igusa class when A2 is minus one modulo three]{The oriented Igusa class when \(\bar A_2=-1\)}

Put \(w=\bar c_EW\), keeping the original rational unit.
Then
\[
                  D_\theta^2w=w-w^3 .
\]
For \(P_K\ne0\), the common coefficient \(b=\pm1\)
and \eqref{three:torsion-constraint} exclude all
wild points.  In the same case \(\epsilon=\sigma=1\),
and \eqref{three:fine-period} is exactly
\(\bar A_4\bar c_E\sum\Res(\nu W)\) before the external
factor.  This is zero by the proper residue theorem.
In the opposite case \(\epsilon=\sigma=-1\);
subtracting that same global residue leaves exactly
\begin{equation}\label{three:minusone-obstruction}
          \bar c_E\bar A_4
                    \sum_{\rm fine}\Tr\{\nu_0(s)(d_s-d_s^3)\},
                            \qquad d_s=d_x(s).
\end{equation}
We construct a global primitive for these simple
principal parts, including every cusp condition.

The complete Laurent expansion forced by the
original differential equation is
\[
 w=b/t_0^2-d_s/t_0+u_s+e_st_0+\cdots,\qquad
 e_s=d_s-d_s^3,\quad e_s^3=-e_s,
\]
and
\[
 (D_\theta w)_{\rm pp}
                   =b/t_0^4+d_s/t_0^3-b/t_0^2-d_s^3/t_0 .
\]
The coefficients are at the actual \(\F_9\) marked
supersingular points.  Define the actual rational
function on \(B\)
\begin{equation}\label{three:AS-R}
             R_0=b/j-w^3-D_\theta w+w .
\end{equation}
Since \(D_\theta(1/j)=-1/j\), the equation gives
\(D_\theta R_0=-R_0\).
Using \(1/j=t_0^{-6}+t_0^{-4}+t_0^{-2}\) and \(b^3=b\)
gives its entire principal part
\[
                     (R_0)_{\rm pp}
                         =-e_s(t_0^{-3}+t_0^{-1}).
\]
It is the Artin--Schreier image of \(e_s/t_0\).
There are no other poles.  In particular it is regular
at every cusp; there \(\theta\) has logarithmic residue
prime to three, so \(D_\theta R_0=-R_0\) gives cusp
value zero.  Thus \(Y^3-Y=R_0\) is unramified on the
proper curve, with the specified local regularizations.

With the orientation determined by the isogeny calculation below,
the degree-three part of the characteristic-three level-nine
Igusa character is
\begin{equation}\label{three:igusa}
                         X^3-X=-1/j .
\end{equation}
Precisely, it is the ordinary rank-one \'etale
three-adic Tate character modulo nine, followed by
quotient by \(\{\pm1\}\).
This is the explicit equation of
\cite[\S5, pp.\ 261--265, and \S6, pp.\ 266--268]{Keating88}.
The equation can also be checked from its order-nine
torsion calculation: for
\(y^2=x^3+j^2x^2-j^5\), the coordinate \(z\) on the
twice-Frobenius twist satisfies
\[
 z^3-j^{17}z^2+(j^{33}-j^{32})z-j^{47}-j^{45}=0.
\]
Substitution \(z=j^{16}/X-j^{16}+j^{15}\) gives,
after multiplication by \(X^3/j^{47}\),
\(j(1-jX+jX^3)\), which is precisely
\eqref{three:igusa}.

A prime-to-three isogeny induces an isomorphism
of the rank-one Tate modules.  Conjugating a
scalar character by a scalar does nothing,
and a quadratic twist disappears in the quotient
by \(\{\pm1\}\).
Fixing one identification of that quotient with
the additive \(\F_3\), the same oriented character
therefore occurs at both ends of every cyclic
\(d\)-isogeny:
\begin{equation}\label{three:Igusa-isogeny}
       [1/j_d]=[1/j]\quad\hbox{in }k(B)/(F-1)k(B).
\end{equation}
There is no factor \(d\).
This holds over the actual coarse function field:
the generic automorphism group \(\{\pm1\}\) fixes
every cyclic subgroup, so the subgroup descends
on a chosen generic elliptic model; equivalently
the projected character is already twist independent.
It follows that a rational function \(A_d\) exists
on the actual coarse \(X_0(d)\) with
\begin{equation}\label{three:Ad}
                   A_d^3-A_d=1/j_d-1/j .
\end{equation}
As an orientation check on \(X_0(2)\), its parameters
\(j=(z+1)^3/z^2,\ j_2=(z+1)^3/z\) give exactly
\[
          1/j_2-1/j=(1/(z+1))^3-1/(z+1).
\]

Here is a self-contained derivation of the function
Hecke identity used below.  Trace \eqref{three:Ad}
for \(d=\ell\ne3\) on the level-one correspondence:
\[
 T_\ell(1/j)-(\ell+1)/j=H^3-H,\qquad
                              H=\Tr(A_\ell).
\]
The left side has at most a simple pole at \(j=0\)
and no other finite poles.  To check also the wild
branches, choose fine invariant differentials with
isogeny multiplier \(a\), a unit.
Verschiebung compatibility gives
\(\Ha_t=a^{-2}\Ha_s\); since \(j=\Ha^6/\Delta\)
and the discriminants are units in a good
supersingular deformation, \(j_s,j_t\) have the
same order.  Thus \(j_s/j_t\) is regular, and
\[
                jT_\ell(1/j)=\Tr(j_s/j_t)
\]
is integral at \(j=0\).
At a cusp every isogenous curve is a Tate curve,
so the trace vanishes at infinity.
A pole of \(H\) would give a pole of order divisible
by three in \(H^3-H\), contradicting the simple-pole
bound.  Hence \(H\) is constant on the \(j\)-line
and the left side is zero:
\begin{equation}\label{three:j-hecke}
                       T_\ell(1/j)=(1+\ell)/j .
\end{equation}

For \(P_K\ne0\) the global point of character
\(\chi_3\) gives \(E[3]^{\rm ss}=1+\chi_3\);
hence \(a_\ell=1+\ell\bmod3\) at good primes.
At \(\ell\parallel M\), multiplicative reduction
has semisimplification \(\eta_\ell+\eta_\ell\chi_3\),
with \(\eta_\ell(\operatorname{Frob}_\ell)=a_\ell=\pm1\).
Comparison gives \(a_\ell\in\{1,\ell\}\bmod3\).
At \(\ell^2\mid M\) the local newform Euler factor
is one.  At three it is also one.
Define, over \(\F_3\),
\begin{equation}\label{three:Euler-polynomial}
 P(V)=\prod_{\ell\parallel M}
             (1-(\ell/a_\ell)V_\ell)
       \prod_{\ell^2\mid M}(1-V_\ell)(1-\ell V_\ell)
                    =\sum_{d\mid M}v_dV_d .
\end{equation}
Every occurring \(d\) is an actual divisor of \(M\).

The identity of full Fourier series is
\begin{equation}\label{three:full-fourier}
               \bar f(q)=\sum_{d\mid M}v_d\Delta(q^d).
\end{equation}
We verify it at every Euler factor.
Since \(E_4=1\bmod3\), the full expansion of \(1/j\)
is \(\Delta\).
The geometric function operator is
\(V_\ell+\ell U_\ell=\ell T_\ell^{(12)}\bmod3\).
Equation~\eqref{three:j-hecke} therefore gives
\(\tau(\ell)=1+\ell\bmod3\), including \(\ell=2\)
on the level-one correspondence.
The one-dimensional space of weight-twelve level-one
cusp forms gives its Hecke recursion
\[
 \tau(\ell^{r+1})
       =\tau(\ell)\tau(\ell^r)-\ell^{11}\tau(\ell^{r-1});
\]
the relation follows equally by composing the
cyclic correspondences and separating their one
backtracking term.
Modulo three this is the Euler denominator
\((1-X)(1-\ell X)\).
Multiplicativity accounts for all primes, and
\(\Delta=q\prod(1-q^{3m})^8\bmod3\) accounts for
three-depletion.
For \(\ell\parallel M\),
\[
 (1-X)(1-\ell X)
        =(1-a_\ell X)(1-(\ell/a_\ell)X);
\]
for \(\ell^2\mid M\) both factors are removed.
These exact formal identities prove
\eqref{three:full-fourier} to every order.

At the original infinity cusp
\(\bar\beta=\bar c_E\bar f\,dq/q=-dw\) and
\(\theta=-dq/q\).  Therefore
\(D_\theta w=\bar c_E\bar f\).
On the auxiliary cusp \(q=q_{\rm aux}^2\), both
differentials acquire the same factor two.
Equality of the complete rational-function
expansions in \eqref{three:full-fourier} gives
\begin{equation}\label{three:Dw}
                  D_\theta w
                      =\bar c_E\sum_{d\mid M}v_d/j_d .
\end{equation}
This is an equality of functions.  If written as
modular forms it has the Hasse factors
\(\Ha^5f=\Delta\), or \(f/\Ha=\Delta/\Ha^6=1/j\);
no identification of weights two and twelve
without those factors is involved.

Equations~\eqref{three:Igusa-isogeny} and
\eqref{three:Dw} now give
\[
               [R_0]=(b-\bar c_EP(1))[1/j].
\]
At a fine supersingular point,
\[
 1/j-\{(t_0^{-2})^3-t_0^{-2}\}
                       =t_0^{-4}-t_0^{-2}.
\]
Its leading pole order four is prime to three;
no further AS coboundary can remove it, because
a pole of order \(m\) in a function produces
leading order \(3m\) in its AS image.
Thus every nonzero \(\F_3\)-multiple of \([1/j]\)
is ramified, while \([R_0]\) is unramified.
We conclude \(b=\bar c_EP(1)\).
Put
\[
             S_0=\sum v_dA_d,\qquad G_0=-w-\bar c_ES_0 .
\]
Then \(G_0^3-G_0=R_0\) exactly.
Near a fine point, the AS image of
\(G_0-e_s/t_0\) is regular; a pole would produce
a pole in that image.  Hence \(G_0\) has exactly
the prescribed simple principal part \(e_s/t_0\).
It is regular at every other point, including
every cusp, by the same argument.
There are no wild points in this branch, so
\(\nu\) is holomorphic.  The residue theorem for
\(G_0\nu\) annihilates
\eqref{three:minusone-obstruction}.
This completes both nonzero-\(P_K\) diagonals.

\subsection[The relative wild boundary when P sub K is zero]{The relative wild boundary when \(P_K=0\)}

It remains to treat \(\bar A_2=-1,\ P_K=0\).
Here \(b=0\), and the complete fine principal
parts of \(W\) are simple.
Using \eqref{three:fine-period},
\eqref{three:end-jets},
\eqref{three:wild-residues}, and
\eqref{three:end-values}, the full fine-plus-coarse
scalar, including its external \(c_E\), is
\begin{equation}\label{three:relative-wild-pairing}
       \bar A_4(1-\epsilon-\sigma\epsilon)
                       \sum_{s\in S_w}\Tr\{B_sW(s)\}.
\end{equation}
Indeed the fine part is
\(-\sigma\epsilon\bar A_4\bar c_E^2
\sum B_sW(s)\); the coarse part is
\(\bar A_4\bar c_E^4
\sum B_s(W(s)^3-\epsilon W(s)-p)^3\).
Use \(W(s)^3=W(s)\), \(\bar c_E^2=\bar c_E^4=1\),
and \(\sum B_s=0\).
The four possible coefficients of the sum are
\(-1,0,1,1\).  They do not cancel uniformly.
We prove the value pairing itself is zero.

The entire wild value module has the action
\begin{equation}\label{three:wild-hecke}
                         T_\ell=(1+\ell)\operatorname{id},
                               \qquad \ell\nmid6M .
\end{equation}
For \(\ell=2\bmod3\), every cyclic kernel is in
a free orbit of three under \(u\), and its value
trace vanishes by \eqref{three:wild-trace-table}.
This includes simple fine poles and all their
regular remainders.
For \(\ell=1\bmod3\), the Euclidean ring
\(\Z[u]\) has two primes \(\pi_\ell,\bar\pi_\ell\)
of norm \(\ell\).  Their kernels are the two
\(u\)-stable cyclic lines.
Their quotient maps identify with these actual
endomorphisms of \(E_0\).  Each is an invertible
polynomial in \(u\) on the cyclic \(M\)-subgroup,
so preserves it.
Modulo two it is a nonzero scalar of
\(\F_4=\Z[u]/2\), and preserves the \(A_3\)
orientation.
Both branches return to the same marked wild
point, each with coefficient one.
All other branches have zero trace as above.
This proves \eqref{three:wild-hecke}.

The original identity \(T_\ell W=a_\ell W\)
therefore shows that either all wild \(W\)-values
are zero, or
\(a_\ell=1+\ell\bmod3\) for every \(\ell\nmid6M\).
In the latter case Chebotarev, determinant
cyclotomic, and semisimple comparison give
\(E[3]^{\rm ss}=1+\chi_3\).
A subline is not needed in this zero-translation
case.  All Euler arguments proving
\eqref{three:Euler-polynomial}--\eqref{three:Dw}
are valid in this subcase.
The AS function \eqref{three:AS-R} with \(b=0\)
is regular and zero at the wild points:
\(w(s)^3=w(s)\), and \(D_\theta w(s)=0\).
Its AS class is unramified everywhere.
Thus \(P(1)=0\) by the same ramification test;
at a wild point one can use \(1/j=n^{-2}\)
directly, whose pole order two is prime to three.

Existence of a wild point forces every prime
dividing \(M\) to be \(1\bmod3\): a stable
cyclic \(\ell^e\)-subgroup contains a stable
order-\(\ell\) line, which is impossible for
an inert \(\ell\).
If \(M=1\), then \(P(1)=1\), a contradiction,
so all wild values are already zero.
Assume \(M>1\).  We determine the relative values as follows.

Normalize the functions in \eqref{three:Ad} on
the actual coarse \(X_0(d)\) by
\[
                         A_d(\infty)=0,\qquad A_1=0.
\]
The right side of the AS equation is regular and
zero at infinity, so \(A_d\) is regular there
and has a value in \(\F_3\); subtracting it gives
the unique normalization.
On the actual cyclic chain of degree \(de\),
write \(\phi_d(E,C_{de})=(E/C_d,C_{de}/C_d)\).
The AS image of \(A_{de}-A_d-A_e\phi_d\) is zero,
so it is an \(\F_3\)-constant.
Every map sends the distinguished chain
\(\operatorname{Tate}(q)\to\operatorname{Tate}(q^d)
 \to\operatorname{Tate}(q^{de})\)
to the distinguished infinity.  Its constant is
zero:
\begin{equation}\label{three:cyclic-composition}
                         A_{de}=A_d+A_e\phi_d .
\end{equation}
This also applies to repeated primes, provided
the total kernel is cyclic.

At a wild point both \(j,j_d\) have order two
on the coarse normalization: on the fine
deformation their orders are six and the common
order-three stabilizer has ramification three.
A pole of \(A_d\) would therefore create a pole
of order at least three in \(A_d^3-A_d\), whereas
the right side has order at most two.
Thus every \(A_d\) is regular there and
\eqref{three:cyclic-composition} can be evaluated.

An \(\Z[u]\)-stable cyclic \(\ell^e\)-subgroup
lies in exactly one of the two lifted
\(\ell\)-adic eigenlines.  Indeed the idempotents
split it into two parts, and a direct sum of
two nonzero \(\ell\)-primary groups cannot be
cyclic.  It is consequently
\(\ker(\pi_\ell^e)\) for one of the two primes.
Quotient by \(\pi_\ell\) leaves the same chosen
direction, preserves all other prime-power
subgroups, and preserves the two-orientation.
Each later elementary \(\ell\)-isogeny is the
same coarse \(X_0(\ell)\)-point.
Iterating \eqref{three:cyclic-composition} gives
\[
               A_d(s)=\sum_{\ell\mid M}
                           \operatorname{ord}_\ell(d)A_\ell(s).
\]
All these are values of actual cyclic isogenies,
not of a correspondence with backtracking.

Every local factor of \(P\) is now \(1-X\)
if \(\ell\parallel M\), or \((1-X)^2\) if
\(\ell^2\mid M\).
For \(S_0=\sum v_dA_d\), the product rule gives
\begin{equation}\label{three:Euler-first-moment}
 S_0(s)=\sum_{\ell\mid M}A_\ell(s)P_\ell'(1)
                          \prod_{q\mid M,\ q\ne\ell}P_q(1).
\end{equation}
Each \(P_q(1)\) is zero.
Thus \(S_0(s)=0\) at every wild point if \(M\)
has two distinct prime divisors, or if it is a
prime power of exponent at least two, since
then \(P_\ell'(1)=0\).

For these level shapes, compare with the original
function without changing its additive origin.
For the actual \(d\)-isogeny,
\(\theta_d=d\log j_d=d^{-1}\theta\);
the equality follows either from Hasse and
Kodaira--Spencer compatibility, or from their
full Tate expansions, where \(d^{-1}=d\) in
\(\F_3^\times\).
Here every \(d\mid M\) is \(1\bmod3\).
Differentiating \eqref{three:Dw} gives
\(D_\theta^2w=-D_\theta w\).
Its original equation therefore gives
\(w^3-w=D_\theta w\).
Since \(P(1)=0\), equations~\eqref{three:Ad}
and \eqref{three:Dw} also give
\[
                    (\bar c_ES_0)^3-\bar c_ES_0
                                           =D_\theta w.
\]
It follows on the connected curve that
\(w-\bar c_ES_0\) is one \(\F_3\)-constant.
By \eqref{three:Euler-first-moment}, \(W(s)\)
has the same value at every wild point.
Equation~\eqref{three:wild-residues} annihilates
their weighted sum.

There is one remaining level shape, \(M=\ell\)
prime and \(\ell=1\bmod3\).
The two stable lines
\(\ker\pi_\ell,\ker\bar\pi_\ell\) are exchanged
by the actual automorphism
\[
                   (x,y)\longmapsto(-x,\iota y),
\]
which conjugates \(u\) to \(u^{-1}\).
They represent one geometric point of the
original coarse \(X_0(\ell)\) after forgetting
the two-marking.
The particular \(W\) used here descends to
that original tame curve: it is the additive
coordinate of the original modular map on
its naturally normalized outer component.
Hence its finite values at all wild points
above that point are equal.  Again
\(\sum B_s=0\) gives zero.
This proves the vanishing of
\eqref{three:relative-wild-pairing} for every
sign pair and completes \(\bar A_2=-1\).

\begin{proof}[Completion of Theorem~\ref{three:main}]
For \(\delta=3\), the complete good-pole calculation
has only the fine functional
\eqref{three:fine-period} and the coarse functional
\eqref{three:coarse-period} at nonpositive order.
Every other component and every omitted higher
coefficient has strictly positive contribution,
or has constant good image.
The three cases \(\bar A_2=0,1,-1\) just proved
make the full residue-field sum zero.
Thus the coefficient of \(c_Ei^*\zeta\) lies
in the maximal ideal of the chosen good extension.
It belongs to the original unramified ring,
so it lies in \(3R\).
Equation~\eqref{three:delta-five} gives the same
conclusion for \(\delta=5\), and the case
\(3\mid c_E\) was proved before any unit reduction.
Using the actual old identity
\(i^*\zeta=9i^*g\) yields
\(3c_Ei^*g\in R\omega_E\) for every original
Fourier-integral \(g\).
The unit degrees of the auxiliary markings cancel
by their norm--pullback identity, and the
inclusion descends through the unramified extension.
The high-discriminant argument gave the stronger
inclusion for \(\delta=9,11\).
Finally \eqref{prelim:exact-ars} proves the asserted
ARS inequality, with the original \(m_E,r_E,c_E\).
\end{proof}

\section{The prime three at conductor depth four}\label{four:section}

Throughout this section, \(N=81M\), \(3\nmid M\), and \(E\) is the
original optimal quotient of \(J_0(N)\).  We retain the differential,
embedding, and Fourier-integral lattice of Section~\ref{prelim:section}.
Valuations on algebraic extensions of \(K\) are normalized by \(v(3)=1\).
If a differential is considered on a component of a semistable model,
its valuation means the valuation of its coefficient in the relative
dualizing lattice at the generic point of that component.

\begin{theorem}\label{four:main}
 If \(v_3(N)=4\), then
 \[
                         9i^*S\subseteq R\omega_E.
 \]
 Consequently \(v_3(c_Er_E/m_E)\leq2\), and in particular
 \(v_3(r_E/m_E)\leq2\).
\end{theorem}

The proof requires both the ordinary and the supersingular parts of
the stable reduction.  We first construct one actual old differential
which removes the relevant poles of every element of \(9S\).  We then
identify the components on which the original elliptic quotient can
be nonconstant, and compute the trace of the remaining differential
on those components.

\subsection{The cyclic model and the first pole reduction}

We use the regular cyclic models with auxiliary prime-to-three level.
Write \(X_d\) for the model at depth \(d\), and number its components so
that the original cusp \(\infty\) lies on \(C_d\).  Auxiliary level four
can be used to obtain a fine moduli scheme.  Passage from level four
to level two, retaining the determinant components and dividing by
the ineffective central sign, has degree eight and admits integral
averaging at three.
On the level-two presentation, the central automorphism \(-1\) acts
ineffectively on the moduli parameter.  Canonical differentials and all
the weight-two quantities below descend through this ineffective
action.

Let \(B\) denote the smooth tame base component, let \(g_B\) be its
genus, and let \(\kappa>0\) be its number of cusps, counted with their
geometric multiplicities.  Put
\[
                  w=\frac{2g_B-2+\kappa}{2}.
\]
On a fine cover this is the degree of the Hodge bundle.  On a
level-two quotient it is simply the displayed number; the formulas
below concern canonical divisors and remain valid.  The supersingular
divisor has degree \(2w\).

The regularity theorem \cite[Theorem 6.6.1]{KM85} applies to this
representable tame moduli problem.  In the unrestricted
characteristic-\(p\) crossing formula
\eqref{odd:km-crossing}, put \(p=3\) and \(n=4\).  The three
internal factors are
\[
 (u-v^9)^2(u^3-v^3)^2(u^9-v)^2
       =(u-v^9)^2(u-v)^6(u^9-v)^2.
\]
Together with the two external factors this gives
\begin{equation}\label{four:fibre}
             \operatorname{div}(3)=F=C_0+2C_1+6C_2+2C_3+C_4
\end{equation}
and the intersection matrix \(wI\), where
\begin{equation}\label{four:intersection}
 I=\begin{pmatrix}
 -54&18&2&2&2\\
 18&-18&2&2&2\\
 2&2&-2&2&2\\
 2&2&2&-18&18\\
 2&2&2&18&-54
 \end{pmatrix}.
\end{equation}
Here all reduced components are copies of the appropriate Frobenius
twist of \(B\).  The local inputs to this matrix are the
five branches
\[
 v-u^{81},\quad v-u^9,\quad v-u,\quad u-v^9,\quad u-v^{81}
\]
in the characteristic-three cyclic deformation, with multiplicities
\((1,2,6,2,1)\).  Their contacts are \(9\SS\) for the first and last
adjacent pairs, and \(\SS\) for every other pair.  These give the
off-diagonal entries in \eqref{four:intersection}; intersection with
the principal divisor \(F\) gives the diagonal entries.  These are
the cyclic deformation formula of
\cite[Theorem 13.4.7]{KM85}.  The different formulas used below
are those of \cite[\S\S5.9--5.12]{CNS24}.

Here is a uniform pole bound, including the integer rounding.  For
\(g\in S\), put \(x_j=-\ord_{C_j}(g)\), \(0\leq j\leq3\).  The
expansion at the original cusp gives \(\ord_{C_4}(g)\geq0\).
The horizontal part of the divisor of \(g\) is effective.  Adjunction
therefore gives
\[
 Mx\leq\operatorname{diag}(M)+(2-\kappa/w)\mathbf1,
 \qquad M=-I_{\{0,1,2,3\},\{0,1,2,3\}}.
\]
Since the left side is integral and \(\kappa>0\), we may replace the
right side by \((55,19,3,19)^t\).  The inverse of \(M\) is
entrywise nonnegative.  Indeed, for \(e=(1,2,6,2)^t\) one has
\(Me=(2,2,2,18)^t>0\), and the off-diagonal entries of \(M\)
are nonpositive.  If \(t=\min_j(y_j/e_j)<0\), attained at \(j\),
then \((My)_j\leq t(Me)_j<0\).  Thus \(My\geq0\) implies
\(y\geq0\); the same argument proves nonsingularity, so the
inverse is nonnegative.  Direct multiplication gives
\[
 M^{-1}(55,19,3,19)^t
       =(85/18,76/9,58/3,14/3)^t.
\]
Initially \(x\leq(4,8,19,4)\).  The second row then gives
\(18x_1\leq137\), hence \(x_1\leq7\); the third gives
\(2x_2\leq33\), hence \(x_2\leq16\).  We have proved
\begin{equation}\label{four:pole-bound}
 g\in H^0\bigl(X_4,\omega_{X_4/R}(4C_0+7C_1+16C_2+4C_3)\bigr).
\end{equation}

Let \(\beta_d:X_d\to X_{d-1}\) delete the first isogeny of the
cyclic chain.  Set \(U=\Tr_{\beta_4}\) and \(V=\beta_4^*/3\),
where trace and pullback are operations on differentials.  At the
original cusp,
\[
 U\left(\sum a_nq^n\frac{dq}{q}\right)
     =\sum a_{3n}q^n\frac{dq}{q},\qquad
 V\left(h(q)\frac{dq}{q}\right)=h(q^3)\frac{dq}{q},\qquad UV=1.
\]
Consequently
\begin{equation}\label{four:depletion}
               g_0=(1-VU)g\in S,\qquad Ug_0=0,
               \qquad i^*g_0=i^*g.
\end{equation}
The last equality uses an actual lower-level oldform, not a
projection on a space of reduced components.  This construction takes
place at the original coarse level.  Pullback to the auxiliary cover
preserves the trace-zero equality because the prime-to-three marking
is transported by the isogeny.

We record why the trace-zero condition improves the central pole.
For a finite generically separable extension of discrete valuation
rings \(A\subset B\), with ramification index \(e\), the dualizing
trace satisfies
\begin{equation}\label{four:dvr-trace}
 \Tr\bigl(\mathfrak m_B^n\omega_B\bigr)
          =\mathfrak m_A^{\lfloor n/e\rfloor}\omega_A
                  \quad(n\in\Z).
\end{equation}
Indeed, let \(\mathfrak C\) be the inverse different.  For the
\(B\)-ideal \(J=\mathfrak m_B^n\mathfrak C\), the inclusion
\(\Tr(J)\subseteq\mathfrak m_A^r\) is equivalent to
\(J\subseteq\mathfrak m_A^r\mathfrak C\): multiplication by every
element of \(B\) preserves \(J\), so the defining trace condition for
the inverse different applies to every element of \(J\).  The latter
inclusion is equivalent to \(n\geq er\).  This proves
\eqref{four:dvr-trace}.  If the residue degree is one and
\(n\equiv-1\pmod e\), the resulting map between the two one-dimensional
graded pieces is nonzero and hence is an isomorphism.

For \(\beta_4\), the complete table at the ordinary generic points is
\[
\begin{array}{c|ccccc}
 \text{component}&C_0&C_1&C_2&C_3&C_4\\ \hline
 \text{image}&c_0&c_0&c_1&c_2&c_3\\
 e&1&2&3&1&1\\
 f&1&1&1&3&3
\end{array}
\qquad
       R_{\beta_4,\mathrm{vert}}=(0,1,6,2,1).
\]
In particular, \(C_2\) is the unique component over \(c_1\), and its
residual map is an isomorphism.  The inseparable residual maps occur
on \(C_3,C_4\).  Put \(\eta=9g_0\).  Equation
\eqref{four:pole-bound} first gives poles bounded by
\((2,3,4,0,-2)\).  An exact pole of order four at \(C_2\) would,
by \eqref{four:dvr-trace} with \(e=3,n=-4\), have nonzero trace
in the pole-two graded piece at \(c_1\).  There is no other component
which can cancel this contribution.  Since \(U\eta=0\), its pole is
at most three.  The restriction of the resulting line bundle to
\(C_3\) has degree
\[
 (2g_B-2)+(2C_0+3C_1+3C_2-C_3-2C_4)\cdot C_3=-\kappa.
\]
Its section vanishes there.  Thus
\begin{equation}\label{four:depleted-line}
 \eta\in H^0(X_4,L),\qquad
 L=\omega_{X_4/R}(D),\qquad D=2C_0+3C_1+3C_2-C_3-2C_4.
\end{equation}

\subsection{An old differential on the entire nonreduced cycle}

Let
\[
 A=C_0+2C_1+3C_2,\qquad
 \gamma=\beta_2\beta_3\beta_4:X_4\longrightarrow X_1.
\]
Write \(D_0,D_1\) for the two components of \(X_1\), with
\(\infty\in D_1\).  The actual pullbacks and different are
\begin{equation}\label{four:gamma-data}
 \begin{split}
 \gamma^*D_0&=C_0+2C_1+6C_2+2C_3,\qquad \gamma^*D_1=C_4,\\
 R_{\gamma,\mathrm{vert}}&=(0,1,9,5,3).
 \end{split}
\end{equation}
These formulas also follow successively from
\(\beta_2^*D_0=c_0+2c_1\), then
\(\beta_3^*\beta_2^*D_0=c_0+2c_1+2c_2\).
Since \(A\leq\gamma^*D_0\), restriction of \(\gamma\) factors
scheme-theoretically as an actual morphism \(\phi:A\to B=D_0\).
Its restrictions to \(C_0,C_1,C_2\) are isomorphisms; the residual
degree nine on \(C_3\to D_0\) is irrelevant to this assertion.

For \(h\in H^0(B,\omega_B)\), lift the Rosenlicht differential
\((h,0)\) to a global canonical differential \(\eta_h\) on \(X_1\),
using Lemma~\ref{prelim:rosenlicht-lift}.  Define
\begin{equation}\label{four:fine-old}
                         \Theta_h=\gamma^*\eta_h/9.
\end{equation}
Its component orders are at least
\[
 (0,1,9,5,3)+(0,0,0,0,1)-2(1,2,6,2,1)
                 =(-2,-3,-3,1,2)=-D.
\]
Pullback has its actual effective horizontal different, so this
construction introduces no horizontal poles.  Replacing \(\eta_h\)
by \(\eta_h+3\zeta\) changes \(\Theta_h\) by
\(\gamma^*\zeta/3\), whose orders are at least
\[
                 (-1,-1,3,3,2)\geq-D+A=(-1,-1,0,1,2).
\]
The restriction of \(\Theta_h\) to \(A\) is therefore independent
of the lift.

This restriction defines a morphism of line bundles
\begin{equation}\label{four:top-morphism}
                         \phi^*\omega_B\longrightarrow L|_A.
\end{equation}
Here is the local linearity needed for this statement.  Extend a
local function \(f\) on \(B\) to the lower nodal fibre by taking on
the other branch its value at the node, and lift this pair to a
function \(\widetilde f\) on \(X_1\).  Two canonical lifts of
\((fh,0)\), one of which is \(\widetilde f\eta_h\), differ by
\(3\omega_{X_1/R}\).  Their divided pullbacks have zero restriction
to \(A\) by the preceding order estimate.  Moreover
\(\gamma^*\widetilde f|_A=\phi^*f\).  This proves
\(\calO_A\)-linearity, including at the supersingular intersections.

At the generic points of \(C_0,C_1,C_2\), the map
\eqref{four:top-morphism} is nonzero: the residual maps are
isomorphisms and the orders in \eqref{four:gamma-data} are exactly
the orders used in the divided pullback.  Adjunction and
\eqref{four:intersection} give
\[
            \deg(L|_{C_j})=2g_B-2\qquad(j=0,1,2).
\]
The source has the same degree.  A nonzero map of line bundles of
equal degree on a smooth proper curve is an isomorphism.  Hence
\eqref{four:top-morphism} is an isomorphism on every reduced
component; its local multiplier is a unit modulo the nilradical and
therefore a unit on \(A\).  Thus it is an isomorphism on the entire
nonreduced cycle.

We also need its global sections.  If \(A_{\mathrm{red}}=C_0+C_1+C_2\),
the kernel of restriction to \(A_{\mathrm{red}}\) is
\[
             L(-A_{\mathrm{red}})|_{C_1+2C_2}.
\]
The degree on each reduced component is \(-\kappa\).  A section
therefore vanishes on \(C_1+C_2\); the line left on \(C_2\) is
\(L(-C_0-2C_1-2C_2)|_{C_2}\), again of degree \(-\kappa\).
It has no section.  Restriction to the reduced cycle is injective.
Under \eqref{four:top-morphism}, a reduced section is a triple
\((h_0,h_1,h_2)\) of regular differentials on the same actual \(B\).
Agreement on the intersections forces \(h_i-h_j\) to vanish on
\(\SS\).  Since
\[
                    \deg\omega_B(-\SS)=-\kappa<0,
\]
the three differentials are equal.  Conversely a single \(h\) pulls
back to a section on all of \(A\).  We have proved
\begin{equation}\label{four:top-sections}
 H^0(A,L|_A)=H^0(B,\omega_B),
 \quad\text{through the actual divided pullback \eqref{four:fine-old}.}
\end{equation}
For \(\eta=9g_0\), choose the unique \(h\) corresponding to its
restriction.  Then
\begin{equation}\label{four:fine-remainder}
 \xi_f=9g_0-\Theta_h\in
 H^0\bigl(X_4,\omega_{X_4/R}(C_0+C_1-C_3-2C_4)\bigr).
\end{equation}

The differential used for the original elliptic quotient must itself
be an original coarse oldform.  The construction of \(h\) is
equivariant for the tame marking group, so \(h\) is invariant.  It
descends to a rational differential \(h_0\) on the original tame
component.  At a wild marking stabilizer the ramification and
different are \((3,4)\) or \((6,7)\).  Regularity upstairs therefore
allows at most simple poles downstairs.  They occur only at
supersingular points.  Their residues sum to zero.

The original depth-one model is nodal by
Lemma~\ref{odd:coarse-node-three}.  The residue exact sequence gives
a differential \(h_1\) on its other component with opposite residues
at every node.  Thus \((h_0,h_1)\) is a Rosenlicht
differential.  Lift it on the original model and pull it back by
\(\gamma\), divided by nine; denote the resulting original
oldform by \(\Theta\).  Its pullback to the fine model differs
from \(\Theta_h\) by a differential \(\Delta\) with
\begin{equation}\label{four:correction-orders}
 \ord_{C_j}(\Delta)\geq
 R_\gamma+\gamma^*D_0-2F=(-1,-1,3,3,1).
\end{equation}
Indeed the two lower lifts have the same restriction to \(D_0\),
so their difference vanishes on that component.  Set
\begin{equation}\label{four:original-remainder}
 \xi=9g_0-\Theta=\xi_f-\Delta.
\end{equation}
Then
\begin{equation}\label{four:weak-line}
 \xi\in H^0\bigl(X_4,\omega_{X_4/R}(C_0+C_1-C_3-C_4)\bigr),
 \qquad i^*\xi=9i^*g.
\end{equation}
Every oldform in these equalities is a characteristic-zero global
pullback from an actual lower-level curve.  In particular, no
division by the degree six of the full-two marking cover occurs.

\subsection{The actual middle projection and its integral normalization}

Let \(\lambda\) be the Legendre parameter of the middle elliptic
curve in the cyclic chain of length four.  If \(r_j\) is a local
Cartier equation for \(C_j\), the middle projection has vertical
different
\begin{equation}\label{four:middle-different}
                           (2,5,21,5,2).
\end{equation}
The target-projection different at cyclic type
\((a,b)\) is
\[
 d_{a,b}=\begin{cases}
 b,&a=0,\\
 3^{\min(a,b)-1}(2b-1),&a,b>0,\\
 0,&b=0.
 \end{cases}
\]
This is \cite[Proposition 5.12]{CNS24}, with the inseparable
residual degrees included.  Subtracting the pulled-back lower
different gives \(R_{\beta_3}=(0,1,2,1)\) and
\(R_{\beta_2}=(0,1,1)\), as well as the value of
\(R_{\beta_4}\) above.  The two first steps have combined different
\((0,1,9,4,2)\).  The source-projection different \((2,1,0)\) at
depth two pulls back first to \((2,4,1,0)\) and then to
\((2,4,12,1,0)\).  Adding proves \eqref{four:middle-different}.
Thus, up to a local unit,
\begin{equation}\label{four:canonical-frame}
             \Omega=\frac{d\lambda}{r_0^2r_1^5r_2^{21}r_3^5r_4^2}
\end{equation}
is the canonical frame on the actual regular cyclic surface at a
supersingular point.

We next determine the values of the \(r_j\) on the new affinoids.
This is a calculation of functions through a finite map; it does
not identify canonical lattices across a wild quotient.  Take a full
Drinfeld-nine basis \(P,Q\) on the middle elliptic curve \(E_2\).
The actual cyclic object is
\[
 E_2/\langle P\rangle\longrightarrow E_2
                         \longrightarrow E_2/\langle Q\rangle,
\]
where the first arrow is the dual of the quotient by \(P\).
Its generic kernel is cyclic of order \(81\).  The closed cyclic
level condition extends it over the flat Drinfeld deformation
ring, and the prime-to-three marking is transported by these actual
isogenies.  This gives a finite map to the cyclic deformation ring:
the middle map is proper, and its fibres are the finite sets of
incoming and outgoing subgroup configurations.

The full level ring has the twelve branches indexed by
\(\mathbf P^1(\Z/9\Z)\).  A branch parameter is
\(T([a]P+[b]Q)\), for a primitive vector \((a,b)\), with the
usual identification by a unit of \(\Z/9\Z\).  The regularity and
divisor statement for full level structures gives
\[
 \operatorname{div}(\zeta_9-1)=\sum_{L\in\mathbf P^1(\Z/9\Z)}L,
 \qquad \operatorname{div}(3)=6\sum_L L;
\]
see \cite[Proposition 6.7, Corollary 6.9, and Lemma 6.11]{Lurie18}.
The partitions above \(C_0,\ldots,C_4\) have respectively
\((1,2,6,2,1)\) members.  If \(e_j=(1,2,6,2,1)_j\), then
\begin{equation}\label{four:branch-divisors}
                 \operatorname{div}(r_j)=\frac6{e_j}\sum_{L\mapsto C_j}L.
\end{equation}
This can also be checked from the generic group: the full group has
order \(3888\), the cyclic middle cover has degree \(108\), and its
diagonal stabilizer has order \(36\).  After fixing the Weil pairing,
the groups are \(\mathrm{SL}_2(\Z/9\Z)\), of order \(648\), and
its diagonal subgroup of order six.  Quotient by the ineffective
central sign leaves a group of order three.  The resulting
cyclotomic normalization need not be the original regular cyclic
ring; formulas \eqref{four:canonical-frame} and
\eqref{four:branch-divisors} refer to the original ring and its
actual finite cover, respectively.

In the region \(v(\lambda+1)\geq1\), the height-two formal group has
\([3](T)\) with linear coefficient \(3\), unit coefficient at
\(T^9\), and intermediate coefficients in \((3,\Ha)\).
After an unramified extension of the constants, rescale the
formal coordinate so that the reduction of its \(T^9\)
coefficient is one; this requires only an eighth root of a unit.
Its Newton polygon gives \(v(T)=1/8\) for every nonzero
three-torsion point, and \(v(T)=1/72\) for every primitive
nine-torsion point.  Every branch parameter in
\eqref{four:branch-divisors} therefore has value \(1/72\).
Since the total exponent in that formula is six, we obtain
\begin{equation}\label{four:component-values}
                              v(r_j)=1/12\qquad(0\leq j\leq4).
\end{equation}
All local units have value zero at these points, since they reduce
to nonzero constants at the supersingular closed point.

\subsection{Four Hermitian affinoids and the canonical scale}

We give the finite-level normalization explicitly.  This will determine
both the canonical scale and the actual points to be used in the
support argument below.  On the coarse curve \(X_0(81)\), use
\cite[\S3 and Proposition 3.5]{McMurdy08} in the following form:
\begin{equation}\label{four:mcmurdy-equations}
 \begin{split}
 x^3&=z^6+9z^3+27,\qquad w_{81}(x,z)=(3x/z^2,3/z),\\
 f&=2+\frac{3(x-z)}{z^2-x+3},\\
 g&=\frac{x^2+10z-9-z(z-2)^3}{(2/3)(z^2-x+3)^2},
                       \qquad g^2=f^3+\tfrac14.
 \end{split}
\end{equation}
The double cover of the \((f,g)\)-curve is obtained by adjoining the
square root of
\[
 \mathcal D=(8f^2-80f+44)g+4f^4-28f^3-36f^2+40f-22.
\]
Choose \(\beta^4=3\), \(s=\beta^2\), \(\theta^3=2+s\), and
\(\gamma_0=\theta^2+2\theta+3\).  Then
\(v(\gamma_0+1)=1/3\).  Above the disk
\(v(f-\gamma_0)\geq2/3\), the coordinates
\[
 F_0=\frac{f-\gamma_0}{(\gamma_0+1)^2},\qquad
 Y=\frac{\sqrt{\mathcal D}}{\beta^3(\gamma_0+1)}
\]
have smooth reduction
\begin{equation}\label{four:new-ellipse}
                             Y^2=F_0^3+F_0.
\end{equation}
The conjugate disk supplies the other coarse new affinoid.

Put \(h=x/z\), \(S_0=z+3/z\).  The middle \(j\)-invariant is given
by the following exact identities, which follow by substitution in
\eqref{four:mcmurdy-equations}:
\begin{equation}\label{four:middle-j}
 \begin{split}
 h&=\frac{f^2-f+g-1/2}{f+g-1/2},\qquad h^3=S_0^3-9S_0+9,\\
 J&=h^3-6-27/h^3,\qquad j_c=J^3,\\
 j_c-1728&=\frac{(h^6-18h^3-27)(h^6+27)^2}{h^9},\\
 h^6-18h^3-27&=(S_0^2-12)(S_0^2-3)^2,
                    \qquad S_0^2-12=(z-3/z)^2.
 \end{split}
\end{equation}
For example, the intermediate depth-two parameter is
\(t=z^9/x^3\), and its usual \(j\)-expression
\((t+27)(t+3)^3/t\) becomes \(J^3\).  This also fixes the middle
projection, as opposed to an endpoint projection.

We need the reductions of both \(j_c\) and its derivative, one
half-grade apart.  We include a finite arithmetic certificate and
the bound on its omitted tail.  In \(\Q(\theta)\), put
\(b=\theta+1\); its polynomial is
\[
 b^6-6b^5+15b^4-24b^3+27b^2-18b+6.
\]
It is Eisenstein at three.  Accordingly the value of a reduced
polynomial \(\sum_{i=0}^5 a_i b^i\) is exactly
\(\min_i(v_3(a_i)+i/6)\); different fractional parts prevent
cancellation.  The chosen value of \(g\) at \(f=\gamma_0\) is
\[
 g_{\gamma_0}=
 \frac{2\gamma_0^4-14\gamma_0^3-18\gamma_0^2+20\gamma_0-11}
      {-2(2\gamma_0^2-20\gamma_0+11)}.
\]
Writing \(d=f-\gamma_0\), \(g=\sum_{n\geq0}g_nd^n\), and
\(g_0=g_{\gamma_0}\), all coefficients are fixed by
\begin{equation}\label{four:coefficient-recursion}
 2g_0g_n=[d^n](\gamma_0+d)^3
                   -\sum_{j=1}^{n-1}g_jg_{n-j}\qquad(n\geq1).
\end{equation}
Substitute \(d=(\gamma_0+1)^2F_0\), divide the two series in the
first line of \eqref{four:middle-j}, and then form \(J^3-1728\).
For \(c_n=[F_0^n](j_c-1728)\), reduction modulo the displayed
degree-six polynomial gives
\[
\begin{array}{c|rrrrrrrrrrr}
 n&0&1&2&3&4&5&6&7&8&9&10\\ \hline
 v(c_n)&\infty&7&13/2&6&13/2&41/6&13/2&7&22/3&6&15/2
 \end{array}
\]
and
\[
\begin{array}{c|rrrrrrrrrrr}
 n&11&12&13&14&15&16&17&18&19&20&21\\ \hline
 v(c_n)&47/6&15/2&8&25/3&8&17/2&53/6&15/2&9&28/3&9.
 \end{array}
\]
The nonzero residues needed here are
\[
 \overline{c_3/3^6}=\overline{c_9/3^6}=-1,
 \qquad
 \overline{2c_2/(3^6s)}=
 \overline{4c_4/(3^6s)}=-1.
\]
These identities are obtained by the rational operations in
\eqref{four:coefficient-recursion}; together with the Eisenstein
polynomial they specify the arithmetic completely, without a
floating-point approximation or a choice of a formal solution.

To control all higher coefficients, work on the larger open disk
\(v(F_0)>-1/6\), so \(v(d)>1/2\).  There
\[
 g=g_{\gamma_0}\sqrt{1+Q},\qquad
 Q=\frac{3\gamma_0^2d+3\gamma_0d^2+d^3}{g_{\gamma_0}^2},
                        \qquad v(Q)>1/6.
\]
The binomial series converges and gives
\(v(g-g_{\gamma_0})>5/6\).  The denominator defining \(h\) has
value \(1/3\), its numerator has value \(5/6\), and hence
\(v(h)=1/2\), \(v(J)=1\).  Thus \(v(j_c-1728)\geq3\) on
this larger disk.  The Gauss coefficient inequality, with the radii
tending to its boundary, gives
\(v(c_n)\geq3+n/6\).  For \(n\geq22\) this is greater than
\(13/2\).  Differentiation multiplies by an integer and cannot lower
that bound.  We have therefore proved the identities of reductions
\begin{equation}\label{four:j-reductions}
 \overline{\frac{j_c-1728}{3^6}}
              =-(F_0^9+F_0^3)=-Y^6,\qquad
 \overline{\frac{dj_c/dF_0}{3^6s}}
              =-(F_0^3+F_0)=-Y^2.
\end{equation}

Adjoining the actual full-two structure means adjoining a solution of
\[
 256(\lambda^2-\lambda+1)^3
                    -j_c\lambda^2(\lambda-1)^2=0.
\]
The useful exact factorization is
\[
 j(\lambda)-1728=
 \frac{64(\lambda+1)^2(\lambda-2)^2(2\lambda-1)^2}
      {\lambda^2(\lambda-1)^2}.
\]
The last two lines of \eqref{four:middle-j} split the quadratic
resolvent on the new disk after extending constants: the only
remaining square-root factor is \(h/h(\gamma_0)\), which is one
plus a function of positive norm.  For either choice of
\(r=\sqrt{j_c-1728}/216\), set \(\lambda=-1+3T\).
The actual cubic normalization is
\begin{equation}\label{four:actual-cubic}
          T(T-1)(2T-1)-r(3T-1)(3T-2)=0.
\end{equation}
Its leading coefficient is a unit and its reduced derivative is
\(-1\).  By \eqref{four:j-reductions} its reduction is
\[
                    T^3-T=\alpha Y^3,\qquad\alpha^2=-1.
\]
Choose \(a\) with \(a^3=\alpha\), \(a^2=-1\), and put
\[
                  W=T-aY,\qquad Z=-F_0-W^2.
\]
Substitution gives
\begin{equation}\label{four:hermitian}
                       W^3-W=aY,\qquad Z^3+Z=W^4.
\end{equation}
This is the smooth affine part of a genus-three Hermitian curve.
In particular the cubic cover is connected.  Each of the two coarse
disks has two such components, giving four actual affinoid points
on the full-two cyclic curve.

The cubic equation \eqref{four:actual-cubic} is finite \'etale on
these affine integral models, so its vertical different is zero.
Differentiating \eqref{four:hermitian} gives
\(dF_0/Y=-a\,dW\).  Differentiating the Legendre identity and
using both formulas in \eqref{four:j-reductions} now gives
\begin{equation}\label{four:lambda-scale}
                  \overline{d\lambda/(3s)}=-dW,
                  \qquad v(d\lambda)=3/2.
\end{equation}
The quotients of differential expressions used here extend over
\(Y=0\), as follows either from the smooth cubic equation or from
the nonzero reduced derivative in \eqref{four:actual-cubic}.
This is a finite-level canonical calculation on the actual
normalization.  It is not a consequence of a purely inseparable
comparison of abstract curves.

Prime-to-three markings deform uniquely in the strict henselian
supersingular deformation.  Their stabilizer is a subgroup
\(H\subseteq\operatorname{Aut}(E_{\rm ss})/\{\pm1\}=S_3\).
Up to conjugacy \(H=1,C_2,C_3,S_3\).  On the preceding cubic cover,
\(C_3\) translates \(T\), and a transposition exchanges its two
branches.  Thus over each coarse new disk the four cases give,
respectively, two Hermitian components, one Hermitian component,
two elliptic quotients, and one elliptic quotient.  The degree-three
quotient is finite \'etale at the vertical generic points, by
\eqref{four:actual-cubic}.

Combining \eqref{four:component-values},
\eqref{four:canonical-frame}, and \eqref{four:lambda-scale} gives
\[
                   v(\Omega)=\frac32-\frac{35}{12}=-\frac{17}{12}.
\]
The coefficient of \(\xi_f\) in
\eqref{four:fine-remainder} contains \(r_3r_4^2/(r_0r_1)\),
and the correction in \eqref{four:correction-orders} has total
exponent five.  Consequently
\begin{equation}\label{four:new-valuations}
                  v(\xi_f)\geq-4/3,\qquad
                  v(\Delta)\geq-1,\qquad v(\xi)\geq-4/3.
\end{equation}

There is also a useful description of the boundary coefficient.
Choose \(\rho^{72}=3\).  The formal-group equation for every
primitive nine-torsion parameter \(V_0\), at the present affinoids,
gives \(\overline{(V_0/\rho)^{72}}=-1\).  In a reduced
characteristic-three field this implies
\(\overline{(V_0/\rho)^8}=-1\).  The latter polynomial is
separable and has constant roots.  Hence all normalized leading
branch parameters are constants, as are the leading values of
units in the original complete local ring.  From
\eqref{four:lambda-scale}, the coefficient of \(\xi\) at value
\(-4/3\), when nonzero, is a constant multiple of \(dW\).

Wild arithmetic inertia on the coarse new disk is
\(F_0\mapsto F_0+c\), \(Y\mapsto Y\), where \(c\ne0\) and
\(c^3+c=0\); this is the explicit action in
\cite[\S4.1]{McMurdy08}.  The middle Legendre parameter is defined
over the original unramified field, so \(T\) is fixed.  Consequently
the same inertia element \(\tau\) acts on
\eqref{four:hermitian} by
\[
                         W\mapsto W,\qquad Z\mapsto Z-c.
\]
The pole orders of \(W,Z\) at the unique point at infinity are
three and four, and \(\operatorname{div}(dW)=4\infty\).
Thus \(Z\,dW\) is globally regular, and
\begin{equation}\label{four:hermitian-coboundary}
                    dW=-c^{-1}(\tau-1)(Z\,dW).
\end{equation}
For an actual component map to a good elliptic target, dualizing
trace commutes with inertia and sends global regular differentials
to global regular differentials.  An element of order three acts
trivially on the one-dimensional regular-differential space in
characteristic three.  Equation \eqref{four:hermitian-coboundary}
therefore kills the boundary trace.  Wild inertia also acts trivially
on the scalar associated graded of a valuation, so the assertion
applies at the negative grade \(-4/3\).  It survives a marking
quotient of order two by averaging, whose denominator is a unit.

\subsection{The coefficient at a wild marking stabilizer}

For \(H=C_3\) or \(S_3\), the regular primitive \(Z\,dW\) in
\eqref{four:hermitian-coboundary} need not descend.  We instead
use invariance of the original differential \(\xi\).

The following actual endpoint chart fixes the orientation of the
wild action.  On the marked three-isogeny curve put
\[
 E_a:v^2=t^3+at^2+t,\qquad
 a(x)=\frac{x^3-6x-3/x}{4},\qquad
                 h(x)=\frac{x+3}{1-x}.
\]
The three-division polynomial is
\(3t^4+4at^3+6t^2-1\), and its substitution at \(t=1/x\)
is zero.  The points with \(t=1\) give the cyclic-four marking;
quotient by \((0,0)\) gives the full-two Legendre structure, with
\(\lambda=(a-2)/(a+2)\).  The identities
\begin{equation}\label{four:endpoint-action}
 \begin{split}
 a(h(x))&=2(a(x)-6)/(a(x)+2),\\
 \lambda(h(x))&=(\lambda(x)-1)/\lambda(x),\qquad h^3(x)=x,\\
 h(x)h(-3/x)&=-3
 \end{split}
\end{equation}
show that \(h\) is the actual three-cycle of the full-two labels;
the marked isogeny presentation is also the one in
\cite[Proposition 2.1]{Zhu14}.

Retain the first and last three-isogenies of the length-four chain,
and pull back their outward parameters to \(x,y\).  Their divisors
are \(C_0,C_4\); these components meet transversely, so \(x,y\)
are regular parameters of the cyclic local ring \(R_4\).  A single
permutation of the full-two labels commutes with both endpoint
maps, because the labels are transported through the same isogeny
chain.  Thus the action on both \(x,y\) is the same \(h\), and not
opposite generators.  Since \eqref{four:fibre} gives
\(3\in\mathfrak m_{R_4}^{12}\),
\begin{equation}\label{four:wild-jet}
 h(x)=x+x^2\pmod{\mathfrak m^3},\qquad
 h(y)=y+y^2\pmod{\mathfrak m^3}.
\end{equation}

We explicitly include the constraint unit in the canonical action.
The regular ring has a presentation

\[
 R_4=W[[x,y]]/(3-F(x,y)),\qquad F\in(x,y)^{12},
\]
where \(W\) is the unramified coefficient ring.  To obtain it, lift
an expression of \(3\in\mathfrak m^{12}\) to \(W[[x,y]]\).
The resulting quotient is regular of dimension two and surjects
onto \(R_4\), so it is \(R_4\).  Lift \(h\) to the ambient power
series ring and write
\(h(3-F)=U(3-F)\).  For \(\mathfrak n=(3,x,y)\),
\[
       (U-1)(3-F)=F-h(F)\in\mathfrak n^{12}.
\]
The associated graded ring is a polynomial domain and \(3-F\)
has order one, whence \(U-1\in\mathfrak n^{11}\).
For a relative canonical frame \(\Omega\), its multiplier is the
Jacobian divided by \(U\).  Equation \eqref{four:wild-jet} gives
\[
                    h(\Omega)/\Omega=1+2(x+y)\pmod{\mathfrak m^2}.
\]
The branches \(C_1,C_3\) have tangent lines \(x=0,y=0\).
Choose their equations \(r_1,r_3\) with those initial terms.  Comparing
degree-two terms in \(h(r_j)=U_jr_j\) gives
\[
 h(r_1)/r_1=1+x\pmod{\mathfrak m^2},\qquad
 h(r_3)/r_3=1+y\pmod{\mathfrak m^2}.
\]
Thus a frame for the line in \eqref{four:weak-line} is
\[
                         \nu=\frac{r_3y}{xr_1}\Omega,
            \qquad h(\nu)/\nu=1+y\pmod{\mathfrak m^2}.
\]
Write \(\xi=K\nu\), with \(K\in R_4\).  Since \(\xi\) is an
original coarse differential, \(h(K)h(\nu)/\nu=K\).  Its
degree-one part first forces the constant term of \(K\) to be zero.
If \(K=ax+by\pmod{\mathfrak m^2}\), the degree-two part is
\[
                            ax^2+axy+2by^2=0.
\]
The associated graded ring is \(k[x,y]\), so \(a=b=0\).  Hence
\begin{equation}\label{four:double-zero}
                              K\in\mathfrak m^2.
\end{equation}
We will also use one further consequence.  If its quadratic part is
\(ax^2+bxy+dy^2\), the cubic part of the invariance equation is
\[
                     2ax^3+(a+b)x^2y+2bxy^2=0.
\]
Thus \(a=b=0\), and the quadratic part is a multiple of \(y^2\).

On a new affinoid \(v(x)=v(y)=1/12\), and the frame \(\nu\)
has value \(-17/12\).  Equation \eqref{four:double-zero} therefore
gives
\begin{equation}\label{four:wild-new-bound}
                              v(\xi)\geq-5/4.
\end{equation}
The normalized cubic quotient is finite \'etale at its vertical
generic point, so this is the same canonical bound on the actual
elliptic quotient component.

\subsection{The original quotient and the support of its specialization}

We next prove that the estimates just obtained concern precisely
the supersingular components which can map nontrivially to the
original \(E\).  Rational cohomology will only be used for this
constancy assertion; it supplies no scalar to an integral
differential comparison.

Fix \(\ell\ne3\), with coefficients in \(\overline\Q_\ell\),
and retain the prime-to-three auxiliary marking.  Let \(X_m\) be
the proper modular curve at full level \(3^m\) on the middle
elliptic curve, and let \(U_m\) be its supersingular tube.  The
actual open immersion defines
\begin{equation}\label{four:j-shriek}
           j_{m,!}:H_c^1(U_m,\overline\Q_\ell)
                             \longrightarrow H^1(X_m,\overline\Q_\ell).
\end{equation}
This is extension by zero, and it commutes with level change, with
the away-from-three Hecke operators, and with the
\(\mathrm{GL}_2(\Q_3)\)-action on the full tower.  Cusps belong
to the ordinary complement, so compactification does not change
this map.  The ordinary/supersingular decomposition and the
uniformization of the tubes are described geometrically in
\cite[\S\S2.1--2.3 and 6.1]{Chojecki13}; these geometric
constructions apply to \(\overline\Q_\ell\)-cohomology.

Let \(D_{\Q}\) be the quaternion algebra ramified at three and at
infinity, and let \(D_3=D_{\Q}\otimes\Q_3\).  The
uniformization, including the prime-to-three marking set, gives
\begin{equation}\label{four:global-lt}
 H_c^1(U_\infty)=
 \left(\mathcal A(K^{(3)})\otimes
                     H_c^1(\mathrm{LT}_\infty)\right)^{D_3^\times}.
\end{equation}
Here \(\mathcal A(K^{(3)})\) is the locally constant
automorphic function space on the definite quaternionic double
quotient at the given away-from-three level.  Equivalently one
can form the full contracted product of the Lubin--Tate tower
and the adelic marking set before taking cohomology.  Formula
\eqref{four:global-lt} retains the stabilizers and all global
marking multiplicities.

For odd residual characteristic, at a fixed central character
\(\chi_0\), \cite[Theorem 3.1.1]{Weinstein16} gives the
equivariant decomposition
\begin{equation}\label{four:lt-cohomology}
 H_c^1(\mathrm{LT}_\infty)[\chi_0]
   =\bigoplus_{\Pi\ {\rm discrete\ series}}
       \Pi\otimes\operatorname{JL}(\Pi^\vee)
                                      \otimes\mathcal H(\Pi)'.
\end{equation}
For a supercuspidal \(\Pi\), the last factor is its
two-dimensional Weil representation with the normalization of
that theorem.  Inserting this into \eqref{four:global-lt}
retains, for each \(\Pi\), the full factor
\[
 \left(\mathcal A(K^{(3)})\otimes
                    \operatorname{JL}(\Pi^\vee)\right)^{D_3^\times}.
\]
Taking invariants preserves the component inclusions used below.

On a semistable model, normalization and the vanishing-cycle
sequence identify the middle-weight term as
\begin{equation}\label{four:component-h1}
               \operatorname{Gr}_1^W H^1(X_m)
                         =\bigoplus_C H^1(C^\nu).
\end{equation}
For \(H_c^1(U_m)\), the corresponding sum runs over components
in that tube.  The map induced by \eqref{four:j-shriek} is the
inclusion of these summands.  This description follows by applying
normalization to a semistable affinoid covering: components give
the displayed terms, and nodes and ends give the terms in the
other weights.  The polarization pairing on
\eqref{four:component-h1} is the sum of the nondegenerate
pairings of the component curves.

If the local representation of \(E\) is principal series, its
dual is principal series also.  Equations
\eqref{four:global-lt}--\eqref{four:lt-cohomology} imply that
its global factor pairs to zero with the image of
\eqref{four:j-shriek}.  After a field extension where \(E\)
has good reduction, \(H^1(E)\) has weight one.  Functoriality
for the actual modular map therefore makes
\[
                         H^1(E_k)\longrightarrow H^1(C^\nu)
\]
zero for every supersingular component \(C\).  A nonconstant
map of smooth proper curves to \(E_k\) is finite and has nonzero
pullback on \(\overline\Q_\ell\)-cohomology: its purely
inseparable part is a universal homeomorphism, and for its
separable part trace composed with pullback is its positive
degree.  Thus every such component is contracted.  This applies
to every semistable refinement, without an assumed list of its
components.

We now treat the supercuspidal case and identify its original
newvector.  Write \(K_0=\mathrm{GL}_2(\Z_3)\) and
\(K_r=1+3^rM_2(\Z_3)\).  A conductor-four supercuspidal
representation with trivial central character is twist-minimal:
\cite[Lemma 2.1]{HNS19} applies because its central-character
conductor is less than half its conductor.  Proposition 2.9 of
that paper gives an unramified quadratic torus \(T\) and
\[
 \Pi=\operatorname{c\!-\!Ind}_{Z T(\Z_3)K_1}^{\mathrm{GL}_2(\Q_3)}\chi,
 \qquad
 \rho=\operatorname{Ind}_{T(\Z_3)K_1}^{K_0}\chi,
 \qquad \dim\rho=6.
\]
On \(K_1/K_2=M_2(\F_3)\), the characters of \(\rho\), each
with multiplicity one, are
\(1+3X\mapsto\psi(\operatorname{tr}(BX))\), with \(B\)
in the trace-zero, determinant-one elliptic orbit.  Triviality
of the central character forces trace zero, and \(T^2+1\) is
the only irreducible trace-zero quadratic over \(\F_3\).
Explicitly the six matrices are
\begin{equation}\label{four:six-weights}
 \begin{gathered}
 \begin{pmatrix}0&1\\2&0\end{pmatrix},\quad
 \begin{pmatrix}0&2\\1&0\end{pmatrix},\quad
 \begin{pmatrix}1&1\\1&2\end{pmatrix},\quad
 \begin{pmatrix}1&2\\2&2\end{pmatrix},\quad
 \begin{pmatrix}2&1\\1&1\end{pmatrix},\quad
 \begin{pmatrix}2&2\\2&1\end{pmatrix}.
 \end{gathered}
\end{equation}
Both off-diagonal entries of every matrix are nonzero.

We include the Mackey calculation at principal level two.
For the Cartan representatives \(g_r=\diag(3^r,1)\), \(r\geq0\),
the term \(r=0\) contributes \(\rho\).  If \(r\geq1\), the
group \(g_rK_2g_r^{-1}\cap K_0\) contains
\[
                  U_1^-=\{1+3tE_{21}:t\in\F_3\}.
\]
Indeed the preimage of this element has its lower-left entry
divisible by \(3^{r+1}\), hence by nine.  Every character in
\eqref{four:six-weights} is nontrivial on \(U_1^-\).
Thus the corresponding fixed space is zero in every other
Mackey term, and
\begin{equation}\label{four:principal-fixed}
                                   \Pi^{K_2}=\rho.
\end{equation}

Let \(D\) denote the full diagonal group of order \(36\) in
\(\mathrm{GL}_2(\Z/9\Z)\).  It is the group which forgets
the generators of the two actual cyclic-nine lines in the
middle construction.  With \(a=\diag(1,9)\),
\[
                        a^{-1}K_0(81)a=DK_2.
\]
The diagonal principal units kill all but the two weight lines
with zero diagonal in \eqref{four:six-weights}; the residual
diagonal ratio \(-1\) interchanges these two lines.  Its square
is central and acts trivially.  Hence
\begin{equation}\label{four:actual-newline}
                                  \dim\rho^D=1.
\end{equation}
Casselman's newvector theorem \cite[Theorem 1]{Casselman73}
also gives dimension one for the conductor-four \(K_0(81)\)
space.  Equations \eqref{four:principal-fixed} and
\eqref{four:actual-newline}, together with the actual middle
isogeny correspondence, identify its translate.  The target is
still the original \(E\).

At full-nine level an ordinary component is indexed by its
connected-kernel line in \(\mathbf P^1(\Z/9\Z)\) and by its
pairing label.  For the line \(\langle e_1\rangle\), the
upper unipotent group acts trivially on its reduced Igusa
component: the connected marked point is zero on a reduced
characteristic-three base, so replacing the other marked point
by its sum with any multiple of the connected one changes
nothing.  The identity on the ordinary open extends to its
compactification.  Ordinary component cohomology is therefore
induced from Borel modules on which \(U_1^+\) acts trivially.
By \eqref{four:six-weights}, \(\rho^{U_1^+}=0\).
Frobenius reciprocity for every conjugate Borel and every pairing
label shows that \(\rho\) occurs in none of these component
spaces.  The actual specialization of the original new line
therefore contracts every ordinary component in the
supercuspidal case.  Components over cusps are rational and
are contracted as well.

For principal series \(\Pi=\operatorname{Ind}(\chi,\chi^{-1})\)
with \(a(\chi)=2\), the analogous finite type is regular split.
Its \(K_1/K_2\)-weights form the twelve-element orbit of
\(\diag(b,-b)\), \(b\ne0\).  The \(U_1^+\)-fixed weights are
the six matrices
\[
 \begin{pmatrix}b&t\\0&-b\end{pmatrix},\quad
 \begin{pmatrix}-b&t\\0&b\end{pmatrix}
                                      \qquad(t\in\F_3).
\]
The upper unipotent quotient acts transitively on each set of
three.  Its full invariant, or Jacquet, space is therefore the
sum of the two diagonal characters \((\chi,\chi^{-1})\) and
their interchange.  The five \(D\)-orbits on
\(\mathbf P^1(\Z/9\Z)\) have sizes \(1,2,6,2,1\).
On an axis the stabilizer is \(D\), and on either near-axis
orbit it contains independent wild diagonal ratios.  The
conductor-two character is nontrivial on each of these
stabilizers.  On the mixed orbit the stabilizer is scalar and
the two characters cancel.  Thus the original \(D\)-invariant
new line has ordinary support only on the central ordinary
pair.  Together with the preceding extension-by-zero argument,
this proves that these are the only possible nonconstant
components for a principal-series target.

For later use we identify all supersingular support in the
supercuspidal case.  The mixed-characteristic affinoids of
\cite[\S\S3.1--3.5]{IMT15} apply to \(\Q_3\).  At height
zero, each of the six fixed-determinant components of full
Drinfeld-nine space contains twenty-four actual Hermitian
tails.  Their labels satisfy
\begin{equation}\label{four:tail-labels}
 x_0^8=y_0^8=-1,\qquad x_0^3y_0-x_0y_0^3=\zeta,
\end{equation}
and their reductions have the form
\(A^3+A=\zeta z^4-c_0\).  All lie strictly in the region
where the middle Hasse height exceeds \(3/4\).

Let \(\mathcal W\) be the direct sum of \(H^1\) of these
\(144\) proper residual curves, with its actual specialization
map.  \cite[Proposition 7.3 and Corollary 7.4]{IMT15} give
\[
 \mathcal W=\bigoplus_w
       \pi_w^\vee\otimes\tau_w\otimes(w\circ a_L),
                    \qquad\dim\pi_w=6,\quad\dim\tau_w=3,
\]
for strongly primitive characters \(w\) of the units in the
unramified quadratic ring modulo nine.  The acting groups are
\(\mathrm{GL}_2(\Z/9\Z)\), \(\calO_{D_3}^\times\), and
inertia.  A fixed conductor-four \(\Pi\) has the two
Galois-conjugate characters \(w,w^\sigma\), and their combined
contribution is \(6(3+3)=36\) at height zero.  Modulo central
scalar \(3^\Z\), the tower has two framing heights.  A
division-algebra uniformizer moves these actual components to
the other height.  The division-algebra representation in the
same propositions is the induction from
\(L^\times U_{D_3}^1\), and has dimension six.  Thus on both
heights the contribution is
\[
                                  6\cdot6\cdot2=72.
\]
By \eqref{four:principal-fixed} and
\eqref{four:lt-cohomology}, this is the entire contribution of
\(\Pi^{K_2}\).  Equality is inside the same equivariant
component specialization map.  It follows that its
supersingular component support is contained in these tails.
Tensoring with \(\mathcal A(K^{(3)})\) and taking the
invariants in \eqref{four:global-lt} preserves that inclusion.

\subsection{Identification of the same four points}

We now prove that the images of the tails just described are
the four points for which \eqref{four:new-valuations} was
computed.  A genus bound on an actual proper curve avoids any
assumption that abstractly isomorphic residual curves determine
the same points.

Fix the Weil pairing and the full-two marking.  The corresponding
proper full-nine curve is \(X(18)\).  Its projective index and
number of cusps are
\[
 \mu=\frac{18^3}{2}(1-2^{-2})(1-3^{-2})=1944,
 \qquad
 c=\frac{18^2}{2}(1-2^{-2})(1-3^{-2})=108.
\]
There are no elliptic fixed points.  Hence
\(g(X(18))=1+\mu/12-c/2=109\).
Its twelve ordinary normalizations are the full-two
Igusa-nine curves modulo the central sign.  We compute their
genus directly, and will use the same equation in the trace
argument.

In characteristic three, write the Legendre curve as
\(y^2=x^3+Ax^2+Bx\), where \(A=-(\lambda+1)\), \(B=\lambda\).
The division-polynomial identity is
\[
 x([3]Q)=
 \frac{x(Q)^3\{x(Q)^6+ABx(Q)^3+A^2B^2\}}
      {\{Ax(Q)^3-B^2\}^2}.
\]
Thus Verschiebung on \(x\)-coordinates is
\[
 V(t)=\frac{t^3+ABt^2+A^2B^2t}{A^2t^2+AB^2t+B^4},
\]
and the nonzero kernel-\(V\) coordinate is \(B^2/A\).
For a primitive kernel-\(V^2\) point, modulo sign, its coordinate
therefore satisfies
\begin{equation}\label{four:igusa-cubic}
 Ax^3+(A^4B^3-A^6B^2)x^2
             +(A^7B^6-A^3B^8)x-B^{14}=0.
\end{equation}
Divide by \(A\), denote the coefficients by \(a_0,b_0,c_0\),
and substitute \(x=y+b_0/a_0\), \(z=1/y\).  The result is
\[
 Cz^3+a_0z+1=0,\quad
 a_0=\lambda^2(\lambda-1)^2(\lambda+1)^3,\quad
 C=-\frac{\lambda^{10}(\lambda-1)^{10}}{(\lambda+1)^3}.
\]
Putting \(z=(\lambda+1)^3Y/[\lambda^4(\lambda-1)^4]\)
then gives
\[
                Y^3-Y=\frac{\lambda^2(\lambda-1)^2}{(\lambda+1)^6}.
\]
Finally, with \(u=1/(\lambda+1)\) and \(Z=Y-u^2\),
\begin{equation}\label{four:igusa-as}
                              Z^3-Z=u^4-u^2.
\end{equation}
The right side has one reduced pole, of order four.  Its different
is \(2(4+1)=10\), so Riemann--Hurwitz gives genus three.  The
ordinary components consequently account for genus \(36\).

Let \(\mathcal Z\) be the supersingular tube with this fixed
determinant and framing height, after quotient by the central
sign.  The full-two Legendre line has a single supersingular
point.  In any semistable refinement of \(X(18)\) containing the
twelve ordinary components and any prescribed finite set of
positive-genus points in \(\mathcal Z\), the genus formula is
the sum of the component genera and the first Betti number of
the dual graph.  All terms are nonnegative.  Therefore
\begin{equation}\label{four:genus-upper}
                 \sum_{z\in\mathcal Z} g(z)\leq109-36=73,
\end{equation}
where the assertion applies to every finite subset and hence to
all positive-genus points, including points in further refinements.

Here is a set of actual points reaching this bound.  The central
\(m=0\) affinoid has the Deligne--Lusztig reduction
\(XY^3-X^3Y=1\), of genus three.  Its central-sign quotient,
with \(t=X/Y\), \(v=1/Y^2\), has equation \(v^2=t-t^3\) and
genus one.  Its middle Hasse height is \(3/4\).

There are four neighboring \(m=0\) points.  To construct them
over \(\Q_3\), take the four actual lattice-neighbor translates
of Weinstein's \(m=0\) affinoid at infinite level.  The matrices
\[
 g_a=\begin{pmatrix}3&a\\0&1\end{pmatrix}
       \quad(a=0,1,2),\qquad
 g_\infty=\begin{pmatrix}1&0\\0&3\end{pmatrix}
\]
have determinant three; their columns generate the four
index-three sublattices of \(\Z_3^2\).
Pair each matrix with a division-algebra uniformizer of
reduced norm three.  This
restores framing height zero and preserves the fixed determinant.
The division-algebra action changes the framing, not the
underlying formal elliptic curve or its Hasse height.  For each
neighbor matrix \(g\),
\[
                              g^{-1}K_2g\subset K_1.
\]
Its residual action on the \(m=0\) Deligne--Lusztig curve is
therefore trivial.  The finite-level quotient statement
\cite[Theorem 5.1.2 and Lemma 6.4.2]{Weinstein16} gives a
nonconstant residual map from each actual finite-level component
to that curve.  After the central-sign quotient there is still
a nonconstant map to its genus-one quotient, so each point has
genus at least one.  Positive residual genus prevents its
removal in semistable pruning.

Their Hasse height and distinctness can also be checked on the
actual isogeny.  At the central point, every nonzero three-torsion
parameter has value \(1/8\); the determinant relation makes
the leading residues of distinct lines distinct.  If \(C\) is
one of the four lines and \(P\notin C\), the quotient isogeny
satisfies
\[
                  v(f_C(P))=\sum_{c\in C}v(P-_{\!F}c)=3/8.
\]
This is a nonzero point of the dual kernel.  The target Newton
polygon has canonical three-torsion value \((1-h')/2=3/8\),
so \(h'=1/4\).  At that height the canonical line is unique;
its full-level marking records the chosen neighbor.  Thus the
four points are distinct.  Equivalently their adjacent maximal
orders are distinct and are individually fixed, not identified,
by \(K_2\).

The remaining points come from the mixed-characteristic
calculations \cite[\S\S3.1--3.5]{IMT15}.  The \(Z_{1,1}\)
affinoids have four directions and sixteen genus-one tails in
each; the central sign acts freely on their sixteen labels, by
\(y_0\mapsto-y_0\).  They give thirty-two genus-one points in
\(\mathcal Z\), all of Hasse height \(1/2\).  The twenty-four
Hermitian tails in \eqref{four:tail-labels} are also freely
paired by the central sign and give twelve genus-three points,
all of Hasse height greater than \(3/4\).  The different heights
distinguish the four families, and the residue labels or the
neighboring kernel lines distinguish their members.  Their
genus sum is
\begin{equation}\label{four:genus-exhaustion}
                         1+4\cdot1+32\cdot1+12\cdot3=73.
\end{equation}
Together with \eqref{four:genus-upper}, this proves that each
neighbor has genus exactly one and that there are no additional
positive-genus points.  In particular every such point of Hasse
height greater than \(3/4\) is one of the twelve Hermitian
points.  The construction of the four neighbors used the
unramified local field itself; no assertion requiring the
underlying local field to have absolute ramification at least
two or three has been applied here.

It remains to take the actual diagonal quotient.  On the fixed
determinant, central-sign quotient, its remaining group is
\(C_3\), represented by \(\diag(1+3s,1-3s)\).
\cite[Lemma 5.1 and Proposition 5.3]{IMT15} give its action
on the Hermitian tail as
\begin{equation}\label{four:diagonal-tail-action}
 (A,z)\longmapsto
        \bigl(A-s(x_0y_0^3+x_0^3y_0)^3,z\bigr).
\end{equation}
In absolute ramification one the correction term \(G_0\)
in that proposition is zero: its two coefficients
\(f_{1,0}\), \(f_{0,1}\) are zero.  Thus
\eqref{four:diagonal-tail-action} is the actual action here.
Writing \(r=x_0/y_0\), the six possible ratios belong to
\(\F_9\setminus\F_3\); the translation is zero precisely
when \(r^3+r=0\).  There are two such ratios.  Among the twelve
central-sign orbits of labels, exactly four therefore have
trivial residual action.  Their quotients have genus three;
the other eight have rational fixed field \(k(z)\).

Wild residue-field inseparability does not
alter this genus count.  For a finite invariant ring \(A^G\subset A\),
the reduction of \(A^G\) injects into the invariants of the
reduction.  If an element \(v\) of a residual field is fixed by
a group of order three, lift it to \(a\in A\).  The orbit
polynomial \(\prod_{g\in G}(T-ga)\) reduces to
\((T-v)^3=T^3-v^3\).  Hence \(v^3\) lies in the residual
field of the quotient.  If a prime-to-three stabilizer is
also present, the same argument with order \(3n\) has coefficient
\(-nv^3\), and \(n\) is a unit.  The remaining extension between
the quotient residue field and the residual invariant field
is thus purely inseparable.  A purely inseparable extension
between function fields of smooth curves over the perfect
residue field preserves the genus.  This proves the asserted
genus three or zero for the actual quotient points.

Let \(b_1,\ldots,b_4\) be the four distinct points constructed
from \eqref{four:actual-cubic}.  Their middle parameter is
\(\lambda=-1+3T\), with \(v(T)\geq0\), so their middle
Hasse height is at least one.  Under the same finite modular
map, any point above \(b_j\) has a finite extension of its
residual function field.  Since \(b_j\) has genus three, that
point has positive genus: remove the purely inseparable part
and apply Riemann--Hurwitz to the remaining finite separable
map.  Its Hasse height is still at least one, since the middle
Hasse function is pulled back from the same elliptic curve.
By \eqref{four:genus-exhaustion} it is one of the twelve tails.
We have just proved that the tails have exactly four
positive-genus images under the diagonal quotient.  The four
\(b_j\) are therefore precisely these images.

Combining this identification with the equivariant support
calculation proves the following assertion about the original
modular map.  In the supercuspidal case every nonconstant
specialization component lies on the four affinoids already
bounded in \eqref{four:new-valuations}, or on their actual
marking quotients.  If a quotient component had a nonconstant
map, any component above it dominating it would also have a
nonconstant map, so the assertion descends through every
\(H=1,C_2,C_3,S_3\).  In the principal-series case the only
possible nonconstant components are the central ordinary pair.

\subsection{The discriminant and the central Fricke sign}

Put \(\delta=v_3(\Delta_{\min}(E))\).  The local classification
\cite[Proposition 5.2.2]{DFV22} gives, at conductor exponent four,
potentially good reduction with semistability defect three or six.
The local representation has either the principal-series form
\(\operatorname{Ind}(\chi,\chi^{-1})\), with \(a(\chi)=2\), or
the supercuspidal form used above.  We recall how the possible
minimal discriminants follow, so the conductor and discriminant
exponents remain distinct.  Potentially multiplicative types
are excluded.  Type \(I_0^*\) acquires good reduction over a tame
quadratic extension, and types III and \(\mathrm{III}^*\) over
a tame quartic extension; these assertions follow from
\cite[Theorem 3]{DD13}.  None has the nontrivial wild inertia
present here.  The remaining types are
\(\mathrm{II},\mathrm{IV},\mathrm{IV}^*,\mathrm{II}^*\), with
respectively \(1,3,7,9\) geometric components.  Ogg's conductor
formula \(4=\delta+1-\#\{\text{components}\}\) gives
\begin{equation}\label{four:delta-values}
                            \delta\in\{4,6,10,12\}.
\end{equation}

In the principal-series case with \(\delta=4\), the inertia
character has order three.  Here is a
differential check of the tame part.  If the semistability
defect were six, pass to the minimal good-reduction extension
over the maximal unramified field.  A tame involution acts by
negation on a uniformizer.  In the change to a good minimal
equation, write
\[
                  \omega_E=a^{-1}\omega_{\rm good},
                       \qquad v(a)=\delta/12.
\]
Its differential character under that involution is
\((-1)^{\delta/2}\), because the ramification index is six.
For \(\delta=4\) this is \(+1\).  But the faithful inertia
action on the good elliptic curve would give a nontrivial
origin-preserving involution; in characteristic three its only
such involution is \([-1]\), whose differential is \(-1\).
This contradiction proves that the tame involution is absent.
Thus \(\chi(-1)=1\).  The local newform formula
\cite[Proposition 3.1.1 and \S3.2]{Schmidt02} gives for the
actual partial Fricke involution the eigenvalue
\[
                  \varepsilon(\chi\oplus\chi^{-1})
                                      =\chi(-1)=1.
\]
In particular \(w_{81}i=i\) for this original quotient.

We describe the same involution on the central model.  The
marked three-isogeny chart of
\eqref{four:endpoint-action} has consecutive cyclic-isogeny
relation
\begin{equation}\label{four:cyclic-relation}
 \mathcal F(A,B)=A^3-A^2B^3+6A^2B+3AB^2-9B=0.
\end{equation}
It follows by substituting the marked quotient parameter
\(-3/x\) into the equation \(a(x)\) above; the factor
corresponding to the immediately dual isogeny is removed.
To fix the endpoint orientation, a four-isogeny chain and its
reversed dual chain have parameters
\[
 (-3/z,x_{\rm int},w_{\rm int},B),\qquad
 (-3/B,-3/w_{\rm int},y_{\rm int},z).
\]
The two outward parameters are therefore interchanged:
\(w_{81}(x,y)=(y,x)\).  The middle elliptic object is fixed.
Transport of a cyclic prime-to-three subgroup around the
half-chain differs by \([9]\), which preserves that subgroup.
Thus this is the actual partial Fricke on the original
\(\Gamma_0(81M)\)-curve, including its tame marking quotient.

On the ordinary branch let \(Y(t)\) be the solution of
\(\mathcal F(Y(t),t)=0\) with \(Y(t)\equiv t^3\pmod3\).
Eliminating the two internal parameters of the chain gives
\begin{equation}\label{four:symmetric-central}
                 3=-\frac{Y(x)Y(y)(Y(x)-Y(y))^2}
                              {(1-Y(x)Y(y))^2}.
\end{equation}
This identity can also be obtained by substituting the two
relations \(\mathcal F(Y(x),x)=\mathcal F(Y(y),y)=0\)
and the two dual parameters into \eqref{four:cyclic-relation};
the remaining factor is its displayed symmetric numerator.
Set \(T_0=(x+y)/2\), \(r=x-y\).  Its defining equation is even
in \(r\), and a dualizing generator \(dT_0/F_r\) is odd under
Fricke.  The central DVR has uniformizer \(r\), and
\(\ord_{C_2}(3)=6\).  A differential with nonnegative central
order consequently has plus average of central order at least
one: modulo \(r\), Fricke fixes its coefficient and negates
the canonical frame.

For \(\delta=4\) in the principal-series case we may therefore
replace \(\xi\) by the actual global differential
\begin{equation}\label{four:plus}
                \xi^+=\frac{\xi+w_{81}^*\xi}{2},\qquad
                i^*\xi^+=i^*\xi=9i^*g .
\end{equation}
The division by two is integral.  The canonical cost at the
central ordinary normalization is \(9/6\).  Indeed over the
ordinary base the ramified constant extension is generated by
\(\zeta_9\); its different has valuation
\(v(\Phi_9'(\zeta_9))=3/2=9/6\), and the residual Igusa cover
is separable and finite \'etale on the ordinary open, where
its vertical different is zero.  The extra central
zero just proved lowers the cost for \(\xi^+\) to \(8/6\).

\subsection{The surviving central coefficient and its poles}

Put
\[
 \eta=\zeta_9-\zeta_9^{-1},\qquad
 \eta^6+6\eta^4+9\eta^2+3=0,\qquad v(\eta)=1/6 .
\]
For \(\sigma:\zeta_9\mapsto\zeta_9^4\), the cubic expression
for \(\sigma(\eta)\), or direct use of the displayed equation,
gives \(\sigma(\eta)/\eta\equiv1\pmod{\eta^2}\).
For \(\delta=4\), let
\begin{equation}\label{four:central-beta}
                     \beta=\overline{\eta^8\xi^+}
\end{equation}
on a proper central ordinary normalization.  This is a
global meromorphic differential arising from an actual global
differential.  It is fixed by arithmetic \(\sigma\), and by
the stabilizer of the prime-to-three marking.  On the ordinary
open, the separable Igusa \(C_3\)-cover therefore expresses
\(\beta\) as the pullback of a rational differential on the
tame base.  We identify this base and its supersingular parameter
explicitly.  On the mixed ordinary orbit the reduced chain is
\[
 E_0\xrightarrow{F}E_0^{(3)}\xrightarrow{F}E_0^{(9)}
     \xrightarrow{V}E_0^{(3)}\xrightarrow{V}E_0.
\]
The map \(\gamma\) retains the last Verschiebung arrow.  Its
component \(D_0\), identified with \(C_2\), is parametrized by
the target \(E_0\).  Transport around \(FV=[3]\) preserves the
cyclic tame subgroup and the full-two labels.  By
\cite[Proposition 6.7(3)]{Lurie18}, the corresponding ordinary
full-nine branch parametrizes a primitive generator of
\(\ker(V^2:E_0^{(9)}\to E_0)\).  Thus \(\lambda\) in
\eqref{four:igusa-cubic}--\eqref{four:igusa-as} is the Legendre
parameter of \(E_0\); the middle curve has parameter
\(\lambda^9\) on the reduced fibre.

We prove the required pole bounds at its missing supersingular
points.  On the original regular model choose \(t=r_4\) to be
the last outward isogeny parameter.  The target parameter of
that arrow is \(-3/t\).  In the endpoint chart
\eqref{four:endpoint-action} its elliptic parameter is
\[
 a(-3/t)=\frac{-27/t^3+18/t+t}{4}.
\]
At the generic point of the ordinary \(D_0\) branch, where
\(t\) is invertible, reduction gives \(a(-3/t)=t\).
As rational functions on its smooth compactification,
\begin{equation}\label{four:actual-igusa-base}
 \lambda=\frac{t+1}{t-1},\qquad
 \lambda+1=\frac{t}{1-t},\qquad u=\frac1t-1.
\end{equation}
Hence \(\lambda+1\) has a simple zero at the supersingular
point.  The identity \(h(t)h(-3/t)=-3\) in
\eqref{four:endpoint-action} transports the same label
three-cycle to the target parameter and gives \(h(u)=u-1\).

Let \(r=r_2\), and choose equations for the other components in
the form
\[
              r_j=t a_j(t,r)+r b_j(t,r),\qquad
                         a_j(t,0)\in k[[t]]^\times
                                    \quad(j=0,1,3).
\]
These expressions use the transverse intersection of \(C_2\)
with each of the other branches.  They do not replace
Cartier equations by characteristic-three initial forms.
The different of \(dt\) is \((0,1,9,5,4)\); the last entry is
one greater than that of the divided lower canonical
pullback, because \(t\) is the endpoint parameter.  Thus the
fine remainder has, up to a regular unit absorbed into \(k\),
the expression
\begin{equation}\label{four:central-local}
       \xi_f=\frac{k\,dt}{r_0r_1^2r^9r_3^4t^2},
                      \qquad k\in R_4.
\end{equation}
On the ordinary normalization
\(\epsilon=\eta/(rt)\) is a unit.  Multiplying
\eqref{four:central-local} by \(\eta^9\) gives
\[
       \eta^9\xi_f
         =k\epsilon^9
           \bigl((r_0/t)(r_1/t)^2(r_3/t)^4\bigr)^{-1}dt .
\]
Substitute \(r=\eta/(t\epsilon)\).  The first coefficient in
\(\eta\) of \(r_j/t\) has at most a double pole in \(t\),
whereas that of a regular function \(k\) has at most a
simple pole.  The zeroth coefficients of the \(r_j/t\) are
units.  In characteristic three the ninth power
\(\epsilon^9\) has no first-order variation.  Its zeroth
coefficient is on the base: its sixth power is a base unit,
and an element of a separable cubic extension whose sixth
power is in the base has separable degree dividing two,
hence belongs to the base.  It follows that the zeroth base
differential is regular and the first base coefficient has
pole order at most two.

Taking the plus average removes the zeroth coefficient.
Fricke changes the endpoint base parameter by a first-order
term with at most a simple Hasse pole, since \(x-y=r\) and
\(r/\eta=1/(t\epsilon)\).  If that change is the vector field
\(V(t)\partial_t\), the first change of a regular differential
\(\beta_0\) is \(d(V(t)\beta_0/dt)\), which has at most a
double pole.  We have proved that the base differential
whose pullback is \(\beta\) has pole order at most two at
every fine supersingular point.

At a wild marking stabilizer the bound improves to regularity
on that fine base.  Use the original weak frame and coefficient
from \eqref{four:double-zero}:
\[
              \xi=K\nu,\qquad
              \nu=\frac{r_3y}{xr_1}\Omega,\qquad
              K\in(x,y)^2 .
\]
The cubic invariance computation already proved shows that the
quadratic part of \(K\) is \(dy^2\).  Since \(r_1,r_3\) have
initial terms \(x,y\), and Fricke negates \(\Omega\), its
contribution to the plus average is
\[
 \frac d2\left(\frac{y^4}{x^2}-\frac{x^4}{y^2}\right)\Omega
        =\frac{d(y^2-x^2)^3}{2x^2y^2}\Omega
                          \quad\text{in characteristic three}.
\]
It has a third-order zero in the central normal direction
\(x-y\), and contributes nothing to the first \(\eta\)-grade.
Changing a frame by a unit leaves this quadratic calculation
unchanged, because \(K\) has no terms of degree zero or one.
All errors in replacing the branch ratios by their initial
terms have total coefficient degree at least three.

Such higher terms give a regular first base
coefficient.  Relative to \eqref{four:central-local}, the weak
frame has one extra factor \(1/t\).  For \(K\in(x,y)^3\),
its restriction \(K_0\) is divisible by \(t^3\), and its
normal derivative is divisible by \(t^2\).  Substitution
\(r=\eta/(t\epsilon)\) therefore gives a first coefficient
of \(K/t\) divisible by \(t^0\).  A unit variation has a
pole of order at most two, but it is multiplied by
\(K_0/t\), which is divisible by \(t^2\).  It is regular as
well.  The zeroth base differential vanishes to order at
least two; the Fricke vector field has pole order at most
one, so its first Lie derivative is again regular.
The correction \(\Delta\) in
\eqref{four:correction-orders} has central order at least
three, and so does its Fricke transform.  Neither changes
the zeroth or first coefficient.  This proves the bounds
\begin{equation}\label{four:beta-base-poles}
 \begin{array}{c|c}
 \text{marking stabilizer}&
     \text{pole order of the fine base differential for }\beta\\ \hline
 1\text{ or }C_2&\leq2\\
 C_3\text{ or }S_3&\leq0 .
 \end{array}
\end{equation}

For \(\delta=6\), use the boundary differential of \(\xi\), namely
\(\beta_0=\overline{\eta^9\xi}\).  The same zeroth-coefficient
calculation shows that its fine base differential is regular.
At a wild marking point it vanishes at least once, since
\(K\in(x,y)^2\) and the weak frame has just the extra factor
\(1/t\).  This separate zeroth-grade assertion will be used
below; it does not follow by applying a first-grade argument
to an arbitrarily chosen lift.

\subsection{A global primitive on the original Igusa quotient}

We construct a single global rational primitive for the
arithmetic difference operator and then control its poles.
In \eqref{four:igusa-as}, arithmetic inertia is
\(\sigma Z=Z+1\), \(\sigma u=u\).  Here \(\lambda\) is the
Legendre parameter of the target \(E_0\) identified in
\eqref{four:actual-igusa-base}.  In particular, the pole orders
in \eqref{four:beta-base-poles} are measured on this same
tame base.

For the three-cycle of the full-two labels,
\eqref{four:endpoint-action} gives \(h(u)=u-1\).  Substituting
in \eqref{four:igusa-as} gives
\[
                      h(Z)=Z-u+c,\qquad c\in\F_3 .
\]
The constant \(c\) is global on each connected curve:
\(h(Z)-Z+u\) has zero Artin--Schreier image, so it is one
of the three constants, not an independently chosen local
function.  Summing its three transforms gives
\[
 \Tr_h Z=1,\qquad
 2\Tr_h Z^2=Z+u^2+(1+c)u+(2+2c+c^2).
\]
Consequently the global rational function
\begin{equation}\label{four:global-primitive}
                 T=Z+u^2+(1+c)u
\end{equation}
is \(h\)-invariant and satisfies
\((\sigma-1)T=1\).  On the Igusa curve the pole orders of
\(u,Z\) at a supersingular point are three and four; hence
\(T\) has pole order at most six and no other poles.

For the coefficient \(\beta\) in
\eqref{four:central-beta}, put \(P=T\beta\).  It is a
global rational differential, is invariant under the actual
wild marking stabilizer, and satisfies
\begin{equation}\label{four:primitive-equation}
                              (\sigma-1)P=\beta .
\end{equation}
It descends through the separable marking function-field
quotient.  If the other central branch has the opposite
arithmetic orientation, take the negative primitive there.
Equivalently, for the equation
\(Z^3-Z=\varepsilon(u^4-u^2)\) and \(\sigma Z=Z+1\), use
\[
                T=Z+\varepsilon u^2+(\varepsilon+c)u.
\]
A marking involution commutes with arithmetic \(\sigma\);
averaging over it therefore preserves
\eqref{four:primitive-equation}.  This operation uses only
\(1/2\), and works whether the involution preserves a central
branch or exchanges the pair.

We verify the poles after the actual marking quotient.
The Igusa cover over the fine tame base has ramification
three and different ten at a supersingular point.  A base
pole of order two pulls back to order at least \(10-6=4\);
after multiplication by \(T\) the order is at least \(-2\).
Thus at \(H=1\), \(P\) has pole order at most two.  At a
point fixed by \(C_2\), the tame quotient has ramification
two and different one.  If \(P_{\rm down}\) is its descended
differential, then
\(\ord(P)=2\ord(P_{\rm down})+1\); the bound \(-2\)
therefore gives \(\ord(P_{\rm down})\geq-1\).  If the
involution exchanges points, the original bound of two
applies at each image.

At \(H=C_3\), \eqref{four:beta-base-poles} gives regularity
on the fine base, so upstairs
\(\ord(P)\geq10-6=4\).  The marking action has lower jump
one: \(q=u/Z\) is a uniformizer and the displayed formula
for \(h\) gives \(h(q)=q+q^2+\cdots\).  Its ramification
index is three and its different is \(2(1+1)=4\).
Thus the invariant \(P\) descends regularly.  For \(H=S_3\)
first take this wild quotient and then the tame
order-two quotient; a regular invariant differential
descends regularly in that tame step.  We have proved,
on the original central components,
\begin{equation}\label{four:primitive-poles}
 \begin{array}{c|c}
 H&\text{maximum pole order of }P\\ \hline
 1&2\\
 C_2\text{ at a ramified point}&1\\
 C_3,\ S_3&0 .
 \end{array}
\end{equation}
In the unramified \(C_2\) case the first row applies.
There are no other poles: \(u,Z,T\) are regular away from
the supersingular set, and the coefficient comes from the
original global cuspidal differential.

For \(\delta=6\), apply the same global construction to
\(\beta_0=\overline{\eta^9\xi}\).  Its fine base differential
is regular everywhere, so \(T\beta_0\) has order at least
four at every fine supersingular point.  At a wild marking
point its additional base zero gives an even larger order.
The different computations just made show that this
primitive is regular after every original marking quotient.
Equation \eqref{four:primitive-equation} holds with
\(\beta_0\) in place of \(\beta\).

\subsection{The actual central trace and integral rounding}

Let \(f:C\to E_k\) be one of the nonconstant specialization
maps from an original central component to the good elliptic
curve.  Its local representation is principal series, as proved
above.  Each inducing character has conductor two and is
nontrivial on \((1+3\Z_3)/(1+9\Z_3)\).
Under local reciprocity, the cyclotomic generator
\(\zeta_9\mapsto\zeta_9^4\) generates this quotient, up to
inversion.  Thus the chosen arithmetic \(\sigma\) acts
nontrivially on the good elliptic target.
Every supersingular point of \(C\) is fixed by
arithmetic \(\sigma\).  Its image is therefore the unique
fixed point \(O\) of the nontrivial order-three automorphism
\(\gamma\) of \(E_k\).  Over the algebraically closed
residue field we can write
\[
       E_k:y^2=x^3-x,\qquad \gamma(x,y)=(x+1,y).
\]
At \(O\), a uniformizer \(-x/y\) is sent to itself plus
its cube to leading order; the lower jump is two.
On the Igusa curve, \(q=u/Z\) satisfies
\(\sigma(q)-q=-u/Z^2+\cdots\), of order five, so the
arithmetic lower jump at its supersingular point is four.

At a point of the first row of \eqref{four:primitive-poles},
the local degree \(e_s=\ord_s f^*t_O\) is at least two.
Indeed if \(e_s=1\), formal inversion would identify the
two completed local DVRs equivariantly, forcing their
lower jumps to agree.  They are four and two.  If the map
has an inseparable factor, \(e_s\) is already divisible
by three.  At a ramified \(C_2\) marking point the possible
pole is only simple, so no lower bound beyond \(e_s\geq1\)
is needed; the wild marking cases have no pole.

By the finite duality estimate
\eqref{prelim:trace-poles}, a pole of order \(n_s\)
can give a pole of order at most
\(\lceil n_s/e_s\rceil\) in \(\Tr_f P\).
This estimate follows directly from
\(n_ss\leq f^*(\lceil n_s/e_s\rceil O)\), the integral
duality trace and its projection formula; it is valid for
inseparable maps also.  Equation
\eqref{four:primitive-poles} and the preceding local-degree
argument show that \(\Tr_f P\) has at most one simple pole,
at \(O\).  The residue theorem on the proper target forces
its residue to vanish, so it is regular.
Since \(\gamma\) acts trivially on \(H^0(E_k,\omega_{E_k})\),
equivariance and \eqref{four:primitive-equation} give
\begin{equation}\label{four:central-trace-zero}
              \Tr_f\beta=(\gamma-1)\Tr_fP=0 .
\end{equation}
For \(\delta=6\) the primitive of \(\beta_0\) is already
regular, and the same argument gives
\(\Tr_f\beta_0=0\).

We finish by relating these component computations to the
original characteristic-zero scalar.

\begin{proof}[Proof of Theorem~\ref{four:main}]
Given \(g\in S\), construct \(\xi\) by
\eqref{four:original-remainder}; its pullback by the original
embedding is \(9i^*g\).  Pass to a finite extension where
the source is semistable and \(E\) has good reduction, and
extend the actual modular map on a regular semistable
refinement.  Remove from the target the finitely many
special points which are images of contracted components.
Near the generic point of its special fibre the resulting
proper map is quasi-finite and hence finite.  The dualizing
trace there is the same trace as on the generic fibre and
commutes with special-fibre base change.  Thus the sum of
the actual component traces computed above is exactly
the leading coefficient of \(i^*\xi\).  This remains
true when the residual component maps are inseparable.

In the supercuspidal case the support theorem places every
nonconstant component on the four bounded new affinoids
or their actual marking quotients.  For \(H=1,C_2\),
\eqref{four:new-valuations} gives value at least \(-4/3\)
and \eqref{four:hermitian-coboundary} kills its boundary
trace.  At \(\delta=4\) its trace value is therefore
strictly greater than \(-4/3\).  For \(H=C_3,S_3\),
\eqref{four:wild-new-bound} gives the already strict
bound \(-5/4\).  With the original good-reduction scale
\(v(a)=\delta/12\), the corresponding scalar bounds for
\(\delta=4\) are
\[
              >-\frac43+\frac4{12}=-1,\qquad
              \geq-\frac54+\frac4{12}=-\frac{11}{12}.
\]
For \(\delta=6,10,12\), even the unrefined value
\(-4/3\) gives respectively
\(-5/6,-1/2,-1/3\), all greater than \(-1\).

In the principal-series case only the central ordinary
pair can contribute.  For \(\delta=4\) use the plus
average in \eqref{four:plus}, which preserves the original
functional.  Its central value is at least \(-8/6\);
\eqref{four:central-trace-zero} kills the boundary
coefficient, so its actual trace value is strictly
greater than \(-8/6\).  For \(\delta=6\) the unaveraged
value is at least \(-9/6\), and the separate
zeroth-grade trace vanishing makes it strictly greater.
For \(\delta=10,12\) the unaveraged value suffices.
After adding \(\delta/12\), these four original scalar
bounds are, respectively,
\[
                         >-1,\qquad >-1,\qquad
                              \geq-2/3,\qquad\geq-1/2 .
 \]

Write \(9i^*g=\mu\omega_E\), where \(\mu\in K\) is
the original scalar.  The scale
\(\omega_E=a^{-1}\omega_{\rm good}\) gives
\(v(\mu)=v(i^*\xi/\omega_{\rm good})+\delta/12\);
in the \(\delta=4\) principal-series case one uses
\(\xi^+\) with the same scalar.  All the inequalities
just proved say \(v(\mu)>-1\).  Because \(K\) is the
original unramified field, \(v(\mu)\) is an integer.
Hence \(\mu\in R\).  Faithful flat descent gives the
assertion over the original \(R\), and
Lemma~\ref{prelim:lattice} gives the two claimed
inequalities.  The Manin constant throughout is the
original \(c_E\).
\end{proof}

\section{The prime two at depth two}\label{two:section}

Throughout this section \(R\) is an unramified discrete valuation ring
over \(\Z_2\), enlarged when necessary to split the supersingular
points and tame markings.  Its residue field is denoted by \(k\).
Write \(N=4M\), with \(M\) odd.  We retain the original optimal
elliptic curve \(E\), the embedding \(i:E\hookrightarrow J_0(N)\),
and the lattice \(S\) of Section~\ref{prelim:section}.

\begin{theorem}\label{two:depth-two}
 If \(v_2(N)=2\), then \(2i^*S\subseteq R\omega_E\).
 In particular \(v_2(c_Er_E/m_E)\leq1\).
\end{theorem}

\subsection{The full level-two model and its highest residue}

The integral conjugation isomorphism
\cite[Example 6.3, equation (6.3.1)]{CNS24} identifies the normal
model of \(X_0(4M)\) with the normal model for
\(\Gamma_0(M)\cap\Gamma(2)\).  Thus a full Drinfeld level-two
structure is available without a ramified extension:
\(\zeta_2=-1\) already belongs to \(R\).
Add a fine auxiliary odd marking and denote the resulting regular
model by \(\mathcal X_f\).  We work separately on every connected
tame component and remove the auxiliary marking only by descent
of the specified sections.

Let \(B\) be the smooth compactified fine tame curve, let
\(\mathcal L\) be its Hodge line bundle, and let \(D_{\rm cusp}\)
be its reduced cusp divisor.  Put
\[
 \deg\mathcal L=\deg\SS,\qquad
 \kappa=\deg D_{\rm cusp}>0.
\]
The Hasse invariant \(\Ha\) has weight one and simple zero divisor
\(\SS\), and Kodaira--Spencer gives
\begin{equation}\label{two:KS}
 \Omega^1_B=\mathcal L^{\otimes2}(-D_{\rm cusp}),\qquad
                   2g(B)-2=2\deg\SS-\kappa .
\end{equation}
The fine special fibre has three reduced components \(I_K\),
indexed by \(K\in\mathbf P^1(\F_2)\), whose normalizations are
copies of \(B\).  At each supersingular point its regular
completed local ring has an equation
\begin{equation}\label{two:full2-ring}
 u^2v-uv^2+G(u,v)+2F_1(u,v)=0,\qquad
 G\in(u,v)^4,\quad F_1\in R[[u,v]]^\times .
\end{equation}
These are the full-level local model and equation of
Katz--Mazur, in the form stated for an arbitrary prime in
\cite[\S2.1, Theorem 2.3]{EP21}.  The three reduced branches have
distinct tangents \(u=0,v=0,v=u\), so their pairwise intersection
numbers are \(\deg\SS\).  Since the total fibre is principal,
each self-intersection is \(-2\deg\SS\).

Let \(I_L\) be an infinity component.  The pullback of an element
\(g\in S\) is integral along every such component.  If its orders
on the other two components are \(-a,-b\), effectiveness of
its horizontal divisor, adjunction, and
\eqref{two:KS} give
\[
                  2a-b<4,\qquad 2b-a<4 .
\]
For example, the first left side is the vertical intersection
with the first component, divided by \(\deg\SS\); its upper
bound is \((2g-2+2\deg\SS)/\deg\SS=4-\kappa/\deg\SS\),
after dropping the nonnegative
infinity contribution.  Integrality of the orders gives
\(2a-b\leq3\) and \(2b-a\leq3\), whence \(a,b\leq3\).
Consequently \(8g\) is canonical on the fine model and vanishes
at least three times along \(I_L\).

The restrictions of \(8g\) on the other two normalizations
are divisible by \(\Ha\).  We identify these restrictions
through the modular maps.  Let
\(\rho\) be the actual map sending the marked elliptic curve
to its quotient by \(L\).  On both components different from
\(I_L\), its restriction identifies the normalization
separably with the same tame curve \(B\).
In \eqref{two:full2-ring}, choose \(u\) to cut out \(I_L\).
For a canonical frame \(\Omega_f\) one may write
\[
                    8g=u^3H\Omega_f .
\]
On each other branch, \(\Omega_f\) has ordinary normalization
pole order two.  Thus its restriction is \(\Ha w_K\), where
\(w_K\in H^0(B,\mathcal L(-D_{\rm cusp}))\).

The transvection fixing \(L\) interchanges the other two
components, fixes \(\rho\), and has first jets
\[
       u\longmapsto u,\qquad v\longmapsto v+u .
\]
Its multiplier on \(\Omega_f\) has constant term one: the
tangent determinant is one, and the unit coefficient of \(2\)
in \eqref{two:full2-ring} is preserved.  It follows that the
difference of \(u^3H\Omega_f\) and its transform belongs to
\((u,v)^4\omega_{\mathcal X_f/R}\).  Comparison through the same
map \(\rho\) shows that \(w_K-w_{K'}\) vanishes at every
supersingular point.  But
\[
 H^0\bigl(B,\mathcal L(-D_{\rm cusp}-\SS)\bigr)
       =H^0\bigl(B,\calO_B(-D_{\rm cusp})\bigr)=0 .
\]
Hence both restrictions are the same differential \(\Ha w\).
The construction is equivariant for changes of the auxiliary
marking, so \(w\) is a Katz weight-one cusp form for
\(\Gamma_0(M)\).  The argument has used a common leading jet;
it has imposed no invariance condition on \(g\) under the
transvection.

\subsection{Two particular lifts at odd level}

\begin{lemma}\label{two:special-lifts}
 Let \(M\) be odd and let \(w\) be a Katz weight-one cusp form
 of level \(\Gamma_0(M)\) over \(k\).  The two weight-two
 forms \(\Ha w\) and the Frobenius-linearized square of \(w\)
 are reductions of characteristic-zero weight-two cusp
 forms at the same level.
\end{lemma}

\begin{proof}
For \(M=1\) the weight-one cusp space is zero: on the fine
curve \(X(3)_k\simeq\mathbf P^1_k\), the bundle
\(\mathcal L(-D_{\rm cusp})\) has negative degree.
Assume \(M>1\).  The effective automorphism group of a
supersingular elliptic curve in characteristic two is
\(A_4\).  An effective stabilizer containing \(V_4\) would
lift to a subgroup containing \(Q_8\) in the elliptic
automorphism group.  Choose an odd prime dividing \(M\).
On a preserved cyclic subgroup of that prime order all
commutators act trivially, whereas the commutator \(-1\)
of \(Q_8\) acts nontrivially.  This is impossible.
Thus an effective wild stabilizer is \(C_2\); the other
possibilities are trivial or the tame group \(C_3\).

The good genus-zero curve \(X(3)_k\) has a faithful \(A_4\)
deck action.  An element of order two has, at its fixed
point, a parameter in which it acts as
\[
                  t\longmapsto \frac{t}{1+ct},
                    \qquad c\in k^\times .
\]
Its lower jump is one and its different exponent is two.
Odd-order cyclic markings are \'etale deformation data,
so this is the completed action for every wild point
at the level under consideration.

The quotient \(w/\Ha\) is an invariant rational function
at such a point.  Its order upstairs is at least \(-1\)
and, because it is invariant, is divisible by the
ramification index two.  Its order is therefore
nonnegative, and \(w\) has order at least one.  The
Kodaira--Spencer differentials belonging to \(\Ha w\)
and \(w^2\) have order at least two upstairs.  For a
coarse differential \(\theta\) the exact order formula is
\begin{equation}\label{two:wild-different}
        \ord_{\rm up}(h^*\theta)
              =2\ord_{\rm down}(\theta)+2 .
\end{equation}
Both differentials consequently descend holomorphically.
At tame stabilizers, holomorphic invariant differentials
descend holomorphically by the tame different formula.
At cusps the odd widths and cusp vanishing give the
same extension.

The coarse curve \(X_0(M)_R\) is smooth and proper.
Its special-fibre holomorphic differentials lift by
cohomology and relative duality.  Their pullbacks to
the modular stack give the required weight-two lifts.
If \(k\ne\F_2\), use the square after the inverse
coefficient-Frobenius twist to obtain the \(k\)-linear
operation whose expansion is \(w(q^2)\).  The same
valuation argument applies to that twist.
\end{proof}

Here and below, this lemma concerns these two specified
forms; it is not a surjectivity assertion for all Katz
weight-two forms at arbitrary odd level.

\subsection{The actual old differential}

Put \(\mathcal Y=X_0(M)_R\) and
\(\mathcal Z=X_0(2M)_R\); these are the coarse modular curves.
Write \(\mathcal Y^{\rm st}\) and \(\mathcal Z^{\rm st}\)
for their modular stacks, and let
\(c:\mathcal Z^{\rm st}\to\mathcal Z\) be the coarse map.
The special components of \(\mathcal Z\) are
\(C_\mu,C_{\rm et}\); their stack counterparts are denoted by
\(\mathcal C_\mu,\mathcal C_{\rm et}\).
Identify the multiplicative component with the odd-level curve
by the forgetful map \(\alpha\), and the \'etale component by
the quotient map \(\gamma\).
The same letters denote the corresponding maps of stacks.
The line bundle \(\mathcal L_{\rm st}\) below is the Hodge
bundle on \(\mathcal Z^{\rm st}\).

We first record precisely the comparison with the coarse curve.
The source \cite[Theorem A.4(b) and Remark A.6]{Ces16v2} gives
\begin{equation}\label{two:stack-coarse-canonical}
 \omega_{\mathcal Z/R}
       \simeq c_*\omega_{\mathcal Z^{\rm st}/R},
\end{equation}
compatibly with pullback of differentials on the generic fibre.
Here is the codimension-one argument, including the assertion
about orders that we will need.  Each vertical generic point is
ordinary.  On the elliptic curve locus with \(j\ne0,1728\),
the automorphism group is the constant group \(\{1,-1\}\),
and the coarse map is its rigidification; it is \'etale
\cite[proof of Theorem 6.7]{Ces17}.
In characteristic two this constant group is still \'etale.
Equivalently, add any full auxiliary level \(\ell\geq3\),
with \(\ell\) odd and prime to \(M\).  Its scheme of markings
is \'etale over the elliptic curve stack.  After removing the
ineffective central action, the resulting fine cover is
\'etale over the coarse curve at each vertical generic point.
Relative canonical modules are compatible with these \'etale
maps.  Thus, for an actual rational differential \(\eta\),
\begin{equation}\label{two:stack-coarse-orders}
 \ord_{C_j}(\eta)
       =\ord_{\mathcal C_j}(c_K^*\eta),
                  \qquad j\in\{\mu,{\rm et}\}.
\end{equation}

The horizontal part of the comparison uses characteristic
zero.  After removing ineffective inertia, a
completed local quotient there has the form \(t=s^e\).
A holomorphic invariant differential upstairs has the form
\(s^{e-1}a(s^e)\,ds=e^{-1}a(t)\,dt\), so it descends
holomorphically, including at elliptic points and cusps.
Finally, a normal noetherian surface is Cohen--Macaulay, and its
canonical module is torsion-free, of rank one, and satisfies
\((S_2)\); it is therefore reflexive.  A rational canonical
section is consequently regular if and only if it is regular
at every codimension-one point.  This extends the comparison
across all closed points of the special fibre, including the
supersingular points with wild effective automorphisms.
It also shows directly that a holomorphic differential on
\(\mathcal Z_K\) with nonnegative orders in
\eqref{two:stack-coarse-orders} belongs to
\(H^0(\mathcal Z,\omega_{\mathcal Z/R})\).

We now construct the specified section on the stack.  Let
\(Vw\) denote the Frobenius-linearized square of \(w\), so
that \((Vw)(q)=w(q^2)\).  Lemma~\ref{two:special-lifts}
supplies odd-level weight-two cusp forms \(G,H\) whose
reductions are \(\Ha w,Vw\), respectively.  In particular,
their corresponding differentials on \(\mathcal Y_K\) are
holomorphic.  Distinguish pullback of a weight-two form,
using the homomorphism of Hodge bundles induced by the
universal isogeny, from pullback of a differential by writing
the former as \(\alpha^{\rm wt}\) and \(\gamma^{\rm wt}\).
Set
\[
 \Phi=\alpha^{\rm wt}G-\gamma^{\rm wt}H
   \in H^0\bigl(\mathcal Z^{\rm st},
           \mathcal L_{\rm st}^{\otimes2}(-D_{\rm cusp})\bigr).
\]

The restrictions of the Hodge pullbacks are those of
\cite[Lemma 3.10]{Ces16v2}.  On \(\mathcal C_\mu\),
\(\alpha\) and its Hodge pullback are isomorphisms, whereas
\(\gamma^{\rm wt}\) is zero because the quotient isogeny
is relative Frobenius.  On \(\mathcal C_{\rm et}\),
\(\gamma\) is an isomorphism of modular curves and its
Hodge homomorphism vanishes simply at the supersingular
divisor: under this identification it is the Verschiebung
homomorphism, whose multiplier is \(\Ha\).
Its weight-two multiplier is therefore \(\Ha^2\).
The restriction of \(\alpha^{\rm wt}G\) to
\(\mathcal C_{\rm et}\) is the Frobenius pullback of
\(\Ha w\), namely \(\Ha^2 Vw\) under the same Hodge
identification.  Consequently
\begin{equation}\label{two:old-weight-restrictions}
       \Phi|_{\mathcal C_\mu}=\Ha w,
       \qquad \Phi|_{\mathcal C_{\rm et}}=0.
\end{equation}
These statements include the cusps: the odd-level reduced
cusp divisor is \'etale over \(R\), and the component
isomorphisms identify the respective cusp divisors, as in
the proof of the cited lemma.  The construction in
\cite[proof of Proposition 3.11]{Ces16v2} uses exactly
the two particular lifts supplied above.

The Kodaira--Spencer comparison is on the modular stack:
\begin{equation}\label{two:old-KS}
 \omega_{\mathcal Z^{\rm st}/R}
       \simeq \mathcal L_{\rm st}^{\otimes2}
                 (-D_{\rm cusp}+\mathcal C_{\rm et}).
\end{equation}
This is \cite[Lemma 3.12(b)]{Ces16v2}, applied with
\(n=2M\) and \(\Gamma=\Gamma_0(n)\).  Its hypothesis
\(v_2(n)=1\) permits every odd \(M\), including
\(M=1,3\), with arbitrary supersingular stabilizers.
To recall the vertical factor explicitly, the forgetful
map is \'etale at the multiplicative generic point.
At the \'etale generic point, strict henselization gives
a finite degree-two extension \(A\subset B\) of DVRs
with uniformizer \(2\) in both rings and purely
inseparable residue extension of degree two.
Its different has exponent \(d\geq1\).
If \(d\geq2\), then \(1/4\) would belong to the
inverse different, although
\(\Tr_{\Frac(B)/\Frac(A)}(1/4)=1/2\notin A\).
Thus \(d=1\), giving the single
\(\mathcal C_{\rm et}\) in \eqref{two:old-KS}.

Normalize \eqref{two:old-KS} by the Tate differential
\(dq/q\) at the multiplicative cusp.  This is an integral
normalization: the forgetful map is an isomorphism on its
formal Tate parameter there, and the comparison is the
usual odd-level Kodaira--Spencer comparison at that cusp.
Let \(\gamma_G=G(q)\,dq/q\) and
\(\gamma_H=H(q)\,dq/q\) on \(\mathcal Y_K\), and define
the actual characteristic-zero differential
\begin{equation}\label{two:actual-old-f0}
             f_0=\alpha_K^*\gamma_G
                         -2\gamma_K^*\gamma_H
             \quad\hbox{on }\mathcal Z_K.
\end{equation}
Indeed, at this cusp the quotient isogeny is
\(\Gm\to\Gm\), \(z\mapsto z^2\), so its pullback
on invariant elliptic differentials is multiplication by
\(2\).  Hence \(\gamma^{\rm wt}H\) has expansion
\(4H(q^2)\), whereas
\(\gamma_K^*\gamma_H=2H(q^2)\,dq/q\).
Thus \(c_K^*f_0\) is exactly the section associated
to \(\Phi\) by the normalized comparison, and \(f_0\)
is an actual old differential.  Formula
\eqref{two:actual-old-f0} also proves its holomorphicity
everywhere on the characteristic-zero coarse curve.

By \eqref{two:old-weight-restrictions}, \(\Phi\) vanishes
on the Cartier divisor \(\mathcal C_{\rm et}\).
There is one further zero when it is viewed as a canonical
section in \eqref{two:old-KS}.  More explicitly, if \(t\)
is a local equation of \(\mathcal C_{\rm et}\),
\(\lambda\) is a frame of
\(\mathcal L_{\rm st}^{\otimes2}(-D_{\rm cusp})\),
and \(\Omega_{\rm st}\) is the canonical frame corresponding to
\(\lambda/t\), then
\[
                  \Phi=t a\lambda
             \quad\Longleftrightarrow\quad
                  c_K^*f_0=t^2a\Omega_{\rm st}.
\]
Thus \(c_K^*f_0\) is canonical and has order at least
two on \(\mathcal C_{\rm et}\).  The comparison and
order equality above give the precise coarse assertion
\begin{equation}\label{two:old-f0-orders}
 f_0\in H^0(\mathcal Z,\omega_{\mathcal Z/R}),
 \qquad \ord_{C_{\rm et}}(f_0)\geq2,
 \qquad f_0|_{C_\mu}=\Ha w.
\end{equation}
The last equality is read as a differential after pullback
to the specified fine tame normalization.  It follows from
\eqref{two:old-weight-restrictions} and the usual
Kodaira--Spencer comparison on the multiplicative component.

Let \(w_2\) be the integral Atkin--Lehner involution of
\(\mathcal Z\), and put
\[
                         h=\frac{w_2^*f_0}{4}.
\]
It exchanges \(C_\mu\) and \(C_{\rm et}\).
The identities \(\alpha w_2=\gamma\) and
\(\gamma w_2=\alpha\) show that its map on the tame
normalizations is the identity under the stated
forgetful and quotient identifications.  Consequently
\(h\) is integral on \(C_\mu\), has pole at most two
on \(C_{\rm et}\), and
\((4h)|_{C_{\rm et}}=\Ha w\), again on the fine
normalization.  The same identities give the useful
normalization check
\[
                  h=\frac{G(q^2)-H(q)}2\,\frac{dq}{q}
                     \quad\hbox{at infinity}.
\]
Its expansion is integral since
\(\overline G(q^2)=w(q^2)=\overline H(q)\).

The actual degeneracy map
\(\beta:X_0(4M)\to X_0(2M)\) sends
\((A,C_4)\) to \((A/C_2,C_4/C_2)\).
On the full level-two description it retains \(L\).
It is Frobenius of degree two from \(I_L\) to
\(C_\mu\), and is the same separable isomorphism
from each other normalization to \(C_{\rm et}\),
when followed by the quotient identification.
At the original infinity cusp \(q_{\mathcal Z}=q^2\).
Thus, for differentials,
\begin{equation}\label{two:old-normalization}
        V_2h=\frac{\beta^*h}{2},\qquad
                        8V_2h=\beta^*(4h).
\end{equation}
The right side has precisely the two highest
restrictions of \(8g\).  It vanishes on \(I_L\),
as also follows from its integral expansion there.
Hence the fine calculation gives
\begin{equation}\label{two:depth2-remainder}
            \xi=g-V_2h,\qquad
             4\xi\in H^0(X_0(4M)_R,\omega).
\end{equation}
Here the stated coarse membership is justified as follows.
At each ordinary vertical generic point, removal of the
ineffective central action makes the auxiliary odd marking
cover \'etale, so the nonnegative fine canonical order
is the coarse canonical order.  The rational differential
\(4\xi\) is holomorphic at every horizontal point
because both its summands are characteristic-zero cusp
differentials on the coarse curve.  Reflexivity of the
canonical module on the normal coarse surface then extends
it across all remaining closed points.  This is the same
argument as \eqref{two:stack-coarse-orders}, with descent
given by equality of orders in the \'etale local rings.
The correction is an actual old differential, so
\(i^*\xi=i^*g\).

\subsection{The last factor of two}

The restriction of \(4\xi\) to every fine normalization
branch is holomorphic.  Locally this follows because
its factor \(u^2\) cancels the normalization pole
of order two of the dualizing generator.
Equation~\eqref{two:wild-different} allows at worst
a simple pole on each coarse normalization branch.
All other points, including the cusps, are tame.
The coarse special fibre is reduced: locally
\[
 A^H/(2)\hookrightarrow A/(2),
\]
since \(2b\) invariant in a torsion-free ring
implies that \(b\) is invariant.  The differential
is already canonical, so its residues satisfy the
Rosenlicht conditions.

For a reduced proper curve \(C\), the canonical
differentials with only simple poles on its
normalization are exactly the image of
\(H^0(C^{\rm sn},\omega)\), where \(C^{\rm sn}\)
is the seminormalization.  Indeed the residue
test against a local function then depends only
on its constant value on the branches; it is
precisely the condition that the sum of the
branch residues is zero.  The normalization
sequence shows that \(\Pic^0(C^{\rm sn})\) is
semiabelian.

By \cite[Theorem 6.12(c) and Proposition 6.2]{CNS24},
the actual \(X_0(4M)_R\) has rational singularities
and its Picard identity model is the N\'eron
identity model.  The special identity component
of \(E\) is \(\Ga\), because \(v_2(N)=2\).
Every homomorphism from \(\Ga\) to a semiabelian
variety is zero.  For the affine torus part this
follows from the absence of nonconstant invertible
polynomials on \(\mathbf A^1\); for the abelian
quotient it follows because a map
\(\mathbf A^1\to A\) extends to \(\mathbf P^1\),
and an abelian variety contains no rational
curve.  The reduction of \(4\xi\), being a
cotangent vector from that semiabelian quotient,
therefore annihilates the image of \(\Ga\).
Consequently
\[
                     i^*(4\xi)\in2R\omega_E .
\]
Since \(i^*\xi=i^*g\), this proves
Theorem~\ref{two:depth-two}.  The case \(M=1\)
is vacuous, since \(X_0(4)\) has genus zero.

\section{The prime two at depth three}\label{two:depth-three-section}

We now put \(N=8M\), with \(M\) odd.
\begin{theorem}\label{two:depth-three}
 If \(v_2(N)=3\), then \(2i^*S\subseteq R\omega_E\).
 In particular \(v_2(c_Er_E/m_E)\leq1\).
\end{theorem}
The assertion to be proved is
\begin{equation}\label{two:depth3-goal}
                         2i^*S\subseteq R\omega_E .
\end{equation}
Here the fine special fibre has four components,
and its positive-jet Picard group is larger.
We first remove a Cartier-zero highest term,
then construct an old differential by a residue
lift on \(X_0(2M)\).  The wild comparison will
use an explicit model at level \(40\).

\subsection{The actual middle cover}

Set
\[
 \mathsf{s}=\begin{pmatrix}1&1/2\\0&1\end{pmatrix},\qquad
 \mathsf{t}=\begin{pmatrix}1&0\\-4M&1\end{pmatrix},\qquad
                         \sigma=\mathsf{s}\mathsf{t} .
\]
Conjugation by \(\diag(2,1)\) identifies
\(\Gamma_0(8M)\) with the subgroup of
\(\Gamma_0(2M)\) consisting of matrices
\(\left(\begin{smallmatrix}a&b\\2Mc&d\end{smallmatrix}\right)\)
for which \(b,c\) are even.  The map
\[
 \Gamma_0(2M)\longrightarrow\F_2^2,\qquad
       \begin{pmatrix}a&b\\2Mc&d\end{pmatrix}
                          \longmapsto(b,c)
\]
is a surjective homomorphism: \(a,d\) are odd,
and direct multiplication gives additivity
of the two indicated entries modulo two.
Thus
\begin{equation}\label{two:middle-cover}
 X_0(8M)\longrightarrow X_0(2M),\qquad
                       \tau\longmapsto2\tau
\end{equation}
is a \(V_4=\langle\mathsf{s},\mathsf{t}\rangle\) cover.
Let \(Y_{8M}\) be its intermediate quotient by
\(\sigma\), and write \(\rho:X_0(8M)\to Y_{8M}\).
These maps extend to the normal integral
modular models by normalization in the
corresponding generic function fields.

Choose the auxiliary odd fine marking on the middle elliptic
curve of \(X_0(2M)\), pull it back along
\eqref{two:middle-cover}, and normalize.  Denote this fine
model by \(\mathcal X_f\), and the original coarse model
\(X_0(8M)_R\) by \(\mathcal X\).  The two deck transformations
fix the middle marking.  Their involution and commutation
relations therefore hold on this same fine model.

For the newform of \(E\), every even Fourier
coefficient is zero.  Hence \(\mathsf{s}i=-i\).
The full Fricke involution conjugates \(\mathsf{s}\)
to \(\mathsf{t}\) and preserves the new line, so
\(\mathsf{t}i=-i\), and \(\sigma i=i\).
The operator
\[
                         g\longmapsto\frac{g-\mathsf{s}^*g}{2}
\]
simply deletes even powers of \(q\).  It
preserves \(S\) and \(i^*g\).  We may therefore
assume henceforth that \(g\) is odd in \(q\).

\subsection{Integral coordinates and the four branches}

On a fine supersingular deformation, the family
\[
                    E_a:\quad y^2+axy+y=x^3
\]
has an order-two subgroup parameter \(u\)
satisfying \(u^3-au-2=0\).
The quotient parameter is \(a'=a^2+3u-au^2\);
these explicit isogeny formulas are given in
\cite[\S3]{Rezk08}.  Setting \(v=a-u^2\)
gives the identities
\[
                  uv=-2,\qquad a=u^2+v,\qquad a'=u+v^2.
\]
For the next isogeny the subgroup polynomial
factors as
\[
 (u_{\rm next}-v)(u_{\rm next}^2+vu_{\rm next}-u).
\]
The first factor is the dual, backtracking
isogeny.  The quadratic factor gives exactly
the two nonbacktracking choices.

Applying this on the two ends of the middle
isogeny in \eqref{two:middle-cover} gives
\begin{equation}\label{two:local-rings}
 \begin{split}
 B_0&=R[[x,y]]/(xy+2),\\
 A&=B_0[z,w]/(z^2+xz-y,\ w^2+yw-x),\\
 D=A^{\mathsf{s}}&=R[[y,w]]/(2+yw(w+y)).
 \end{split}
\end{equation}
The algebra \(A\) is free over \(B_0\) with
basis \(1,z,w,zw\).  Its two equations
eliminate \(x,y\) as integral formal series
in \(z,w\), by the invertible Jacobian at
the origin.  The remaining equation is
\(2+\text{a series in }(z,w)^2=0\).
Thus \(A\) is regular.  These monic
nonbacktracking equations parametrize the
cyclic eight-isogenies in characteristic
zero, and normality identifies them with
the integral normalization of the actual
modular cover.

The actions and a canonical frame are
\begin{equation}\label{two:actions-frame}
 \begin{aligned}
 \mathsf{s}(z)&=-x-z,& \mathsf{s}(w)&=w,\\
 \mathsf{t}(z)&=z,& \mathsf{t}(w)&=-y-w,\\
 \Omega_A&=\frac{dx}{x(2z+x)(2w+y)} .
 \end{aligned}
\end{equation}
Put \(q_0=1-zw\).  Elimination gives the
exact identities
\begin{equation}\label{two:elimination}
 x=\frac{w(w+z^2)}{q_0},\quad
 y=\frac{z(z+w^2)}{q_0},\quad
 2=-\frac{zw(w+z^2)(z+w^2)}{q_0^2}.
\end{equation}
The special fibre is therefore reduced.
Its normalized branches, with the last
containing infinity, are
\begin{equation}\label{two:branches}
 \begin{array}{c|cccc}
        & A_1&A_2&A_3&A_4\\ \hline
 (z,w)&(0,s)&(s^2,s)&(t,t^2)&(t,0).
 \end{array}
\end{equation}
The pairs \(A_1,A_2\) and \(A_3,A_4\)
have contact order two, and every cross
pair has contact order one.  In consistent
normalization frames, \(\Omega_A\) restricts
to \(ds/s^4,ds/s^4,dt/t^4,dt/t^4\).
For example, with
\[
 P_0=2(1-zw)^2+zw(w+z^2)(z+w^2),
\]
one has \(\Omega_A=-q_0\,dz/(\partial P_0/\partial w)\).
On \(A_3\), its numerator \(1+t^3\)
cancels the same factor in the derivative,
leaving \(dt/t^4\).  The other three
substitutions give the displayed frames.

The Hodge line and supersingular divisor
on every fine tame normalization again
satisfy \eqref{two:KS}.  The self-intersection
of each of the four components is \(-4\deg\SS\).
Anti-invariance under \(\mathsf{s}\) makes the two
pole orders on \(A_1,A_2\) equal; denote
them by \(a\), and denote the pole order
on \(A_3\) by \(c\).  As in the preceding
section, effectiveness of the horizontal
divisor gives
\begin{equation}\label{two:depth3-poles}
                      2a-c<6,\qquad 2c-a<3 .
\end{equation}
The first inequality uses the intersection
with \(A_1\), whose canonical degree is
\(6\deg\SS-\kappa\); the second uses \(A_3\)
and divides its inequality by \(2\deg\SS\).
The nonnegative infinity order has been
dropped.  The integral inequalities imply
\(a\leq4,c\leq3\).

Since \(\Omega_A\) changes sign under \(\mathsf{s}\),
its coefficient in \(g\) is \(\mathsf{s}\)-invariant.
The divisors of \(y\) and \(w+y\) in
\eqref{two:elimination}, together with
normality of \(D\), give
\begin{equation}\label{two:raw-form}
               g=\frac{F}{y^4(w+y)^3}\Omega_A,
                              \qquad F\in D .
\end{equation}
This describes the allowed fractional
ideal of an actual global input.

\subsection{The highest Cartier term vanishes}

The two actual endpoint maps give leading
restrictions
\begin{equation}\label{two:leading-maps}
 \begin{split}
 \beta(g)&=(16g)|_{A_1}=(16g)|_{A_2}
                     =sF(0,s)\,ds=\Ha\,w(g),\\
 r(g)&=(8g)|_{A_3}=F(t^2,t^2)\,dt .
 \end{split}
\end{equation}
In the first line the expression means
the coefficient in the highest vertical
grade; the restrictions become ordinary
canonical restrictions after that grade
is cleared.  The maps identify the
branches with the tame normalization
using the endpoint elliptic curves.
They are therefore independent of a
choice of local formal parameter.
The frame calculation following
\eqref{two:branches} proves both formulas.
It also shows that
\[
 w(g)\in S_1(\Gamma_0(M);k)_{\rm Katz},
 \qquad r(g)\in H^0(B,\Omega^1_B)\cap\ker{\rm Cartier}.
\]
For the first assertion the leading
differential has a simple zero at
\(\SS\), and division by \(\Ha\)
gives the weight-one bundle in
\eqref{two:KS}.  For the second, the
series \(F(t^2,t^2)\) has only even
powers, so its Cartier operator is zero;
the cancellations in
\eqref{two:elimination} show it is
holomorphic at the supersingular points.

If \(w(g)=0\), then \(F\in(y)\), since
\(D/(y)=k[[w]]\).  Therefore \(r(g)\)
vanishes twice at each supersingular
point.  But
\[
 H^0\bigl(B,\Omega^1_B(-2\SS)\bigr)
       =H^0\bigl(B,\calO_B(-D_{\rm cusp})\bigr)=0 .
\]
Consequently \(\ker w\subseteq\ker r\):
the image \(V=\im r\) is a quotient of
the image \(W=\im w\).

To apply this statement with its precise
Hecke and descent properties, pull the
original \(g\) first to the \emph{coarse}
level \(X_0(8L)\), where \(L=15M\), by
the identity-coordinate degeneracy.
Perform \eqref{two:leading-maps} on
that original coarse input space.
Full odd level is used only for the
local coordinates.  The endpoint maps,
Hasse invariant and Kodaira--Spencer
identifications commute with change
of that marking, so the specified
sections descend to the
\(\Gamma_0(L)\) stack.  Define \(W,V\)
as the images of these maps on the
coarse input space.  Then
\(W\twoheadrightarrow V\) follows
directly from the kernel inclusion;
no exactness of an invariant functor
in characteristic two is needed.

For primes \(\ell\nmid2L\), the actual
Hecke correspondences commute with
both endpoints and with the two
leading restrictions.  On the
elliptic locus this follows from
the uniqueness of prime-to-two
subgroup deformation; at the cusps
the widths are odd.  Multiplication
by \(\Ha\) also commutes with these
Hecke operators, since the two
weight normalizations differ by an
odd scalar.  Thus \(V\) is a
quotient of \(W\) as an
away-from-\(2L\) Hecke module.

The weight-one doubling map
\cite[\S2, equations (2.3)--(2.4)]{Wiese14}
is injective and satisfies
\begin{equation}\label{two:doubling}
 \begin{split}
 \Psi:S_1\oplus S_1&\longrightarrow S_2,\qquad
                   (f,h)\longmapsto\Ha f+F_{\rm lin}(h),\\
 T_2\Psi&=\Psi
       \begin{pmatrix}T_2^{(1)}&1\\-\langle2\rangle&0\end{pmatrix}.
 \end{split}
\end{equation}
Here \(F_{\rm lin}(h)(q)=h(q^2)\).
Restrict the identity to trivial
diamond character; then
\(\langle2\rangle=1\), and the
displayed operator is invertible.
Since \(3\mid L\), no effective
wild stabilizer occurs on
\(X_0(L)_k\): an order-four
elliptic automorphism has no
invariant line on its three-torsion,
as \(X^2+1\) is irreducible over
\(\F_3\).  The doubled forms
therefore descend holomorphically
to the good coarse curve and lift
to its characteristic-zero
differential lattice.  The same
holds for \(V\), on which \(T_2\)
is zero, since on weight-two
differentials it is coefficient
Frobenius composed with Cartier.

For weight-two forms of arbitrary
odd level and trivial character,
the ordinary residual local
representation at two is reducible,
whereas the nonordinary one is
irreducible
\cite[\S3.4, Theorem 11]{KM19}.
Every simple Hecke constituent of
the doubled space lifts to an
ordinary characteristic-zero
eigenform, and every simple
constituent of \(V\) would lift
to a nonordinary one.  Here
lifting eigenvalues is applied
to the finite Hecke order on the
free characteristic-zero
weight-two lattice.  A common
away-from-\(2L\) system would
give isomorphic semisimple global
residual representations by
Chebotarev and their equal
determinants.  The nonordinary
representation is globally
irreducible because its local
restriction is irreducible; the
identified ordinary representation
would then have the same local
restriction, a contradiction.
Thus their simple supports are
disjoint.  Since \(V\) is a
quotient of \(W\), and \(W\)
embeds in the doubled space,
\(V=0\).

The pullback from tame level
\(M\) to \(L\) is generically
separable on the relevant
normalization component.
Vanishing there reflects
vanishing before pullback.
We have proved \(r(g)=0\) at
the original level, without
dividing by the covering degree.
In \eqref{two:raw-form} this
forces \(F\in(w+y)\), because
substitution \(y=w=t^2\) is
injective on \(k[[w]]\).
The improved bound \(c\leq2\)
in \eqref{two:depth3-poles}
then forces \(a\leq3\), hence
a further factor \(y\).
We conclude that
\begin{equation}\label{two:raw-top-vanishing}
 \begin{split}
 F&=y(w+y)F_2,\quad F_2\in D,\\
 \gamma=8g&=-xw^2F_2\Omega_A
                    \in H^0(\mathcal X_f,\omega_{\mathcal X_f/R}),\\
 \gamma|_{(\mathcal X_f)_k^\nu}&=(\beta,\beta,0,0),\qquad
                         \beta=-F_2(0,s)\,ds .
 \end{split}
\end{equation}
The ordinary generic points of
the auxiliary marking cover are
\'etale, so \(\gamma\) is also
canonical on the original normal
coarse model by reflexivity.

\subsection{An integral comparison at level forty}\label{two:forty}

We shall need the Picard--Néron comparison for both the original
curve and its diagonal quotient.  We establish it by explicit
models, retaining the distinction between a convenient model and
the normal coarse modular model.

Put
\[
 F=\eta(2\tau)^2\eta(10\tau)^2,\qquad V=F(2\tau),\qquad
 G=f_{40}.
\]
Here \(F\) is the normalized newform of level \(20\), and \(G\)
is the normalized newform of level \(40\) attached to
\begin{equation}\label{two:E40}
                   E_{40}:\quad Y_E^2=X^3-7X-6 .
\end{equation}
Their coefficient fields are \(\Q\), and their Fricke eigenvalues
at their respective new levels are \(-1\); the level-\(40\)
identification and signs are recorded in
\cite[Tables 1 and 3, entries \(40{\rm A}1\) and \(40{\rm A}\)]{Cremona97}.
The eta product for \(F\) can also be checked directly:
its two eta congruence sums are \(24\), its character is
trivial since \(2^2 10^2\) is a square, and its cusp
orders are positive.  Since \(X_0(20)\) has genus one,
it is the normalized generator; eta inversion gives
its Fricke eigenvalue \(-1\).  The genus formula gives
\(\dim S_2(\Gamma_0(40))=3\), with basis \(F,V,G\).
The identities used below can be verified entirely by integer
arithmetic.  The finite certificate is given in
Subsection~\ref{two:certificate}; the bounds are \(24\) and \(96\).
They are
\begin{align}
 G^2&=F^2+4V^2,\label{two:square-identity}\\
 16A_f^2\bigl((D_qA_f)V-A_f(D_qV)\bigr)^2
 &=A_f^8+8A_f^6(2V)^2-2A_f^4(2V)^4
       +8A_f^2(2V)^6+(2V)^8,\label{two:weight16}
\end{align}
where \(A_f=G-F\) and \(D_q=q\,d/dq\).
The second identity is an identity of holomorphic weight-sixteen
forms: the derivative bracket is half the first Rankin--Cohen
bracket of two weight-two forms, hence is holomorphic of weight six.
The index of \(\Gamma_0(40)\) is \(72\), so the stated bounds follow
from the valence bound, equivalently the characteristic-zero
form of Sturm's criterion \cite{Sturm87}.

Define
\[
 x=\frac{G-F}{2V},\qquad
 \eta_0=\frac{F+G}{2}\frac{dq}{q},\qquad Y=\frac{dx}{\eta_0}.
\]
Equation~\eqref{two:square-identity} gives
\begin{equation}\label{two:modular-basis}
 F\frac{dq}{q}=(1-x^2)\eta_0,\quad
 V\frac{dq}{q}=x\eta_0,\quad
 G\frac{dq}{q}=(1+x^2)\eta_0 .
\end{equation}
Since
\[
             Y=\frac{A_f((D_qA_f)V-A_f(D_qV))}{4V^4},
\]
equation~\eqref{two:weight16} is precisely
\begin{equation}\label{two:hyperelliptic}
           Y^2=f(x):=x^8+8x^6-2x^4+8x^2+1 .
\end{equation}
The polynomial \(f\) is square-free: its Euclidean gcd with
\(f'\) is \(1\).  Its smooth projective double cover of
\(\mathbf P^1\) therefore has genus three.  The nonconstant map
from \(X_0(40)_\Q\), supplied by \(x,Y\), has degree one by
Riemann--Hurwitz, since both curves have genus three.  Thus
\eqref{two:hyperelliptic} is an equation of \(X_0(40)_\Q\) and
\(\eta_0=dx/Y\).  The integral equation
\begin{equation}\label{two:endpoint-model}
 y_h^2-(x^4+1)y_h=2x^6-x^4+2x^2,\qquad
                         Y=2y_h-x^4-1
\end{equation}
will supply its two endpoint charts.

Let \(S_{40}\) be the full lattice integral at infinity.  Reducing
\eqref{two:square-identity} modulo two shows \(G-F\in2R[[q]]\),
because \(k[[q]]\) has no nilpotents.  The initial coefficients
\[
 F=q-2q^3-q^5+2q^7+q^9+\cdots,\qquad
 G=q+q^5-4q^7-3q^9+\cdots
\]
show that \(\eta_0,x\eta_0,x^2\eta_0\) have initial \(q\)-orders
\(1,2,3\), each with coefficient one.  These first three
coefficients recover their coordinates by a triangular matrix
in \(\mathrm{GL}_3(R)\).  Consequently
\begin{equation}\label{two:S40}
 S_{40}=R\eta_0\oplus Rx\eta_0\oplus Rx^2\eta_0 .
\end{equation}
For differentials the actual Fricke operator satisfies
\[
 W_{40}F=-2V,\qquad W_{40}V=-F/2,\qquad W_{40}G=-G.
\]
Using~\eqref{two:modular-basis}, this gives
\[
 W_{40}x=\frac{1-x}{1+x},\quad
 W_{40}Y=\frac{4Y}{(1+x)^4},\quad
 W_{40}\eta_0=-\frac{(1+x)^2}{2}\eta_0 .
\]
For \(P(x)=a+bx+cx^2\), its transformed coefficient is
\[
 -\frac{(a+b+c)+(2a-2c)x+(a-b+c)x^2}{2}.
\]
Thus the two-endpoint lattice is
\begin{equation}\label{two:L40}
 \begin{split}
 L_{40}:=S_{40}\cap W_{40}S_{40}
   &=\{(a+bx+cx^2)\eta_0:a,b,c\in R,\ a-b+c\in2R\}\\
   &=R(2\eta_0)\oplus R((x+1)\eta_0)
                         \oplus R((x^2-1)\eta_0).
 \end{split}
\end{equation}
The canonical lattice of the actual coarse modular model is
contained in \(L_{40}\): its two endpoint cusps are smooth, and
Fricke extends to that model.

We next compute a Néron lattice without making an identification
of integral models.  Blow up \(\mathbf P^1_R\) at \((2,x+1)\).
At the crossing set
\[
 u=x+1,\qquad v=2/u,\qquad uv=2,\qquad
 T=\frac{Y/u^2-u^2-v^2}{2}.
\]
The finite normalization of this chart has equation
\begin{equation}\label{two:forty-node}
 T^2+(u^2+v^2)T
       =45-26(u+v)+9(u^2+v^2)-2(u^3+v^3)=:Q(u,v).
\end{equation}
Indeed, modulo \(uv-2\), the exact polynomial identity is
\[
 u^4(2T+u^2+v^2)^2-f(u-1)
       =4u^4\{T^2+(u^2+v^2)T-Q(u,v)\},
\]
and the integral coordinate in~\eqref{two:endpoint-model} is
\begin{equation}\label{two:integral-y}
                  y_h=u^2T+u^4-2u^3+3u^2-2u+3 .
\end{equation}
On the chart where \(u\) is a unit this is
\eqref{two:endpoint-model}.  On the chart where \(v\) is a unit
the same formula applies to the Fricke coordinate \(x'=v-1\),
because \(Y'=v^2(Y/u^2)\).  Modulo two,
\eqref{two:forty-node} becomes
\[
               (T+1)(T+1+u^2+v^2)=0,\qquad uv=0.
\]
Its derivative in \(T\) is a unit off \(u=v=0\).  The endpoint
charts, including the usual chart at infinity of the double
cover, are smooth away from \(x=1\).  The only possible
singularity is \(u=v=0,T=1\).

Here is the complete resolution at that point.  Write \(w=T-1\).
In the regular three-dimensional ambient local ring
\(R[[u,v,w]]/(uv-2)\), with regular parameters \(u,v,w\), the
surface equation is
\begin{equation}\label{two:G0}
 G_0=w^2+(u^2+v^2+2)w-44+26(u+v)
             -8(u^2+v^2)+2(u^3+v^3)=0.
\end{equation}
Its initial form is \(w^2\).  Blow up the closed point in the
ambient threefold and take the strict transform.  The \(w\)-chart
has no exceptional point on the surface, since its exceptional
equation would be \(1=0\).  On the \(u\)-chart put
\(v=uV_1,w=uW_1\), so \(2=u^2V_1\).  Dividing \(G_0\) by
\(u^2\) gives exactly
\begin{equation}\label{two:G1}
 \begin{split}
 G_1={}&W_1^2+u(1+V_1+V_1^2)W_1+13uV_1(1+V_1)\\
       &-11u^2V_1^2+u^3V_1(1+V_1^3)
                         -u^6V_1^3(1+V_1^2).
 \end{split}
\end{equation}
The quotient by this monic polynomial is free over the ambient
two-dimensional chart; \(u\) is a non-zero-divisor there.
Thus division by \(u^2\) has already saturated the equation and
has not retained an embedded component.  The \(v\)-chart is
symmetric.  The reduced exceptional curve is a projective line,
given on this chart by \(u=W_1=0\).

At its point \(V_1=a\), the coefficient of \(u\) modulo two is
\(a(1+a)\).  Therefore only \(a=0,1,\infty\) can be singular.
The tangent quadrics at these three points, in the indicated
regular ambient parameters, are
\[
 \begin{array}{c|c}
  V_1=0&W_1^2+uW_1+uV_1\\
  V_1=1,\ Z_1=V_1-1&W_1^2+uW_1+uZ_1+u^2\\
  V_1=\infty&\text{the first quadratic on the symmetric chart}.
 \end{array}
\]
Each projective conic is smooth even in characteristic two.
The derivative with respect to \(V_1\), or \(Z_1\), forces
\(u=0\); the other derivative identifies the remaining
coordinates; the quadratic then forces both to be zero.
There is no projective singular point.  Blowing up each of these
three points therefore resolves the strict transform: on every
chart the exceptional equation is a smooth affine piece of this
projective tangent cone, and the surface was already regular
off the centers.  These are all four blowups.

The original surface is a complete intersection, regular in
codimension one, hence normal by Serre's criterion.  This proves
that~\eqref{two:forty-node} is the asserted normalization.
Together with its endpoint charts it gives a proper normal flat
model \(\mathcal C_{40}\) of \(X_0(40)\).
All four blowups are crepant.  At each center the ambient
threefold is regular and the surface has multiplicity two;
the ambient contribution \(2E\) is canceled by the
multiplicity \(2E\) in adjunction.  This computation also works
directly for relative dualizing sheaves in mixed characteristic.
On the first \(u\)-chart the old ambient generator
\(du\wedge dw/u\) pulls back to \(du\wedge dW_1\), whereas the
new ambient generator is \(du\wedge dW_1/u^2\).
Its factor \(u^2\) cancels the factor in \(G_0=u^2G_1\).
The same regular-center adjunction applies to the subsequent
three blowups.  If
\(\pi:\widetilde{\mathcal C}_{40}\to\mathcal C_{40}\)
is the resulting regular resolution, then
\begin{equation}\label{two:crepant40}
 \omega_{\widetilde{\mathcal C}_{40}/R}
       =\pi^*\omega_{\mathcal C_{40}/R},\qquad
 H^0(\widetilde{\mathcal C}_{40},\omega)
       =H^0(\mathcal C_{40},\omega).
\end{equation}
The second equality follows from normality,
\(\pi_*\calO=\calO\), and the projection formula.

The dualizing generator on~\eqref{two:forty-node} is
\[
                  \Omega=\frac{du}{u(2T+u^2+v^2)}.
\]
Here \(\eta_0=\Omega/u\).  Consequently
\begin{equation}\label{two:node-coefficient}
 (a+bx+cx^2)\eta_0
 =\left(\frac{a-b+c}{u}+(b-2c)+cu\right)\Omega .
\end{equation}
If \(a-b+c\in2R\), the first term is integral, since \(2/u=v\).
The other terms are integral as well.  On the two smooth
endpoint charts, the polynomial canonical bases in
\eqref{two:endpoint-model}, and their Fricke transforms, show
that every element of \(L_{40}\) is canonical.  Conversely,
the two smooth cusp disks impose membership in both lattices
in~\eqref{two:L40}.  Therefore
\[
                      H^0(\mathcal C_{40},\omega)=L_{40}.
\]
The regular model \(\widetilde{\mathcal C}_{40}\) has a smooth
special point, for instance the cusp with \(x=0\).
By~\eqref{two:crepant40} and \cite[Proposition 6.2]{CNS24},
its canonical lattice, hence the Néron differential lattice of
\(J_0(40)\), is \(L_{40}\).  The same proposition supplies the
first inclusion in
\[
 L_{40}=H^0(\mathcal J_0(40),\Omega^1)
       \ \subseteq\ H^0(X_0(40)_R,\omega)
       \ \subseteq\ L_{40}.
\]
The last inclusion was obtained from the two actual modular
cusps.  Equality and that proposition prove that the actual
coarse \(X_0(40)_R\) has rational singularities.
Its Proposition 6.10(v), including the local stabilizer argument,
now gives rational singularities of the actual \(X_0(8M)_R\)
for every odd \(M>1\).  For \(M=1\) the curve has genus zero.
In particular the connected Picard scheme of the actual
model is the identity component of the Néron model.

\subsection{The diagonal quotient and its completed pairs}
\label{two:diagonal-comparison}

Let \(\mathcal Y_{8M}\) be the normal integral quotient of the
actual middle cover by \(\sigma=\mathsf{s}\mathsf{t}\).  It has a smooth cusp
with parameter \(q\).  Indeed,
\[
                        \sigma(\infty)=\frac{2M-1}{4M}.
\]
The denominator has 2-adic valuation \(2\), whereas infinity
has valuation \(3\).  By the ordinary component description
\cite[Lemma 5.11]{CNS24}, their reductions lie on different
components, and both are away from the supersingular locus.
The two cusp disks are disjoint copies of \(R[[q]]\), exchanged
by \(\sigma\).  The invariant subring of their product is one
copy of \(R[[q]]\).  This argument uses a free orbit, so it
requires no division by two.  The same freeness holds at every
cusp.  At a reduced cusp \(a/c\) of \(\Gamma_0(2M)\), put
\(w_c=2M/\gcd(c^2,2M)\).  A parabolic inertia generator is
\[
 \begin{pmatrix}
 1-acw_c&a^2w_c\\-c^2w_c&1+acw_c
 \end{pmatrix}.
\]
Its image under the middle deck map is \((1,0)\) if \(c\)
is even: then \(a,w_c\) are odd and
\(-c^2w_c/(2M)\) is even.  If \(c\) is odd, then
\(v_2(w_c)=1\), and its image is \((0,1)\).
Thus cusp inertia never contains \(\sigma=(1,1)\).
An odd auxiliary marking multiplies these widths by odd
numbers and preserves the conclusion.  After unramified
splitting of the cusp fields, the involution exchanges
disjoint smooth cusp disks, and their quotient is smooth.

We first describe the fine quotient.  In the completed ring
\(A\) of~\eqref{two:local-rings}, put
\[
 U=(1-yz)(1-xw)=1-yz-xw+xyzw.
\]
Then
\begin{equation}\label{two:C-ring}
 C=A^\sigma
    =B_0[U]/\bigl(U^2-(1+x^3)(1+y^3)\bigr),\qquad
                      B_0=R[[x,y]]/(xy+2).
\end{equation}
Here is an integral check of the invariants, which is useful
because the group order is not invertible.  Write an element of
\(A\) in the free \(B_0\)-basis \(1,z,w,zw\) as
\(a+bz+cw+ezw\).  Invariance under \(\sigma\) gives
\(2b=ey,\ 2c=ex\).  Since \(2=-xy\), these say
\(e=-xb=-yc\).  The ideals \((x)\) and \((y)\) in the regular
ring \(B_0\) are prime and have intersection \((xy)\).
Thus \(e=xyh,\ b=-yh,\ c=-xh\), proving
\(A^\sigma=B_0\oplus B_0(U-1)\).
The quadratic relation in~\eqref{two:C-ring} follows by
substitution in the two equations of \(A\).
As an invariant subring of the normal ring \(A\), \(C\) is
normal; the displayed equation also makes it Gorenstein.

We give its fine resolution as well.  With \(Z=U-1\), its
equation in the regular threefold
\(R[[x,y,Z]]/(xy+2)\) is
\begin{equation}\label{two:fine-diagonal}
             Z^2-xyZ-x^3-y^3-x^3y^3=0.
\end{equation}
The initial form is \(Z^2\).  After the blowup of the closed
point, the \(Z\)-chart contains no exceptional point.  On the
\(x\)-chart put \(y=xv,Z=xw\).  The exact strict equation is
\begin{equation}\label{two:fine-diagonal-blowup}
          w^2-x(1+v^3+vw)-x^4v^3=0,\qquad 2+x^2v=0.
\end{equation}
It is monic in \(w\), and \(x\) is a non-zero-divisor in the
quotient; this is the saturated strict transform.
On the exceptional line, only the points \(v=a\), \(a^3=1\),
are singular.  At such a point put \(v=a+h\); the tangent
quadratic is
\[
                         w^2+axw+a^2xh .
\]
Its projective conic is smooth: the \(h\)-derivative gives
\(x=0\), the equation gives \(w=0\), and the \(x\)-derivative
then gives \(h=0\).  The symmetric \(y\)-chart has no additional
singularity.  Blowing up these three points resolves the
surface.  As before, every center is a multiplicity-two
hypersurface point in a regular threefold, so all four blowups
have zero discrepancy.  This is a mixed-characteristic
calculation, not an appeal to the classification of quotient
singularities in characteristic zero.

The fine global quotient is regular off these points:
on the ordinary locus the involution exchanges distinct
normalized branches, and at the cusps it exchanges the
disjoint disks just described.  Glue the local resolutions to
obtain a proper regular resolution of the fine quotient.
Crepancy and normality give equality of its two global
canonical lattices, exactly as in~\eqref{two:crepant40}.
The smooth cusp permits the application of
\cite[Proposition 6.2]{CNS24}; hence the fine quotient has
rational singularities.

We next treat the wild coarse quotient at the universal tame
level \(M=5\).  In the modular coordinates above, the
characters of the two actual deck involutions give
\[
 \sigma^*F=-F,\qquad \sigma^*V=-V,\qquad \sigma^*G=G.
\]
Thus \(\sigma(x)=-1/x\) and \(\sigma(Y)=Y/x^4\).
The invariant functions
\[
                  t=x-1/x,\qquad V_0=Y/x^2
\]
satisfy \(V_0^2=t^4+12t^2+16\).
Set
\[
 u_0=(V_0+t^2)/2,\qquad X=u_0+1,\qquad Y_E=t(u_0+3).
\]
Direct substitution and differentiation give
\begin{equation}\label{two:elliptic-quotient}
 \begin{split}
 Y_E^2&=X^3-7X-6,\\
 \frac{dX}{2Y_E}&=\frac{dt}{V_0}
               =(1+x^2)\frac{dx}{Y}=G\frac{dq}{q}.
 \end{split}
\end{equation}
Conversely \(t=Y_E/(X+2)\) recovers the quotient function
field.  The discriminant of~\eqref{two:E40} is \(6400\),
of 2-adic valuation \(8<12\).  This integral Weierstrass
equation is therefore minimal at two, and
\(\omega_{40}=dX/(2Y_E)\) is its Néron differential.
The identity~\eqref{two:elliptic-quotient} establishes the
differential normalization on this specific curve.

The smooth cusp on the actual \(\mathcal Y_{40}\) has the
same \(q\)-parameter as its source cusp.  Since \(G\) is
integral with first coefficient one, its cusp-integral
lattice is \(R\omega_{40}\).  Proposition 6.2 of
\cite{CNS24} now gives
\[
 R\omega_{40}\subseteq H^0(\mathcal Y_{40},\omega)
                         \subseteq R\omega_{40}.
\]
It follows that the actual \(\mathcal Y_{40}\) has rational
singularities.  The comparison uses its quotient cusp and the
minimal elliptic equation \eqref{two:E40}.

For later use we record why the comparison propagates as a
statement about completed pairs, including their maps.
Put the odd cyclic marking on the middle elliptic curve.
An automorphism of this marked deformation acts on the two
two-element sets of non-backtracking choices.  Exchanging
the elements of a two-element set is its unique nonidentity
permutation; hence the automorphism commutes with both
exchanges \(\mathsf{s},\mathsf{t}\).  If \(H\) is the effective stabilizer of
the odd marking, the completed source--quotient pair is
therefore
\begin{equation}\label{two:completed-pair}
                             (A^H,C^H),
\end{equation}
with its inclusion \(C^H\subset A^H\).
The odd marking deforms uniquely over the 2-primary
deformation, by the étaleness of prime-to-two torsion.
Thus the pair is independent of the odd level once its
stabilizer action is specified.

For \(M>1\) the effective stabilizer is cyclic; this is the
faithful action on an odd cyclic marking used in
\cite[Lemma 6.9 and Proposition 6.10]{CNS24}.  Inside
\(\operatorname{Aut}(E_{\rm ss})/\{\pm1\}\simeq A_4\),
it is \(1,C_2\), or \(C_3\).  All subgroups \(C_2\) are
conjugate.  Their inverse images are cyclic of order four,
and they are diagonalizable on \(E_{\rm ss}[5]\), since
\(\F_5\) contains fourth roots of unity.  An eigenline
provides a cyclic 5-marking realizing each of them.
At the supersingular point the connected order-two middle
subgroup is unique, and both end choices specialize to
their unique connected subgroups.  This realization
therefore applies to the entire pair~\eqref{two:completed-pair},
including the quotient map.

The level-\(40\) comparison proves rational singularities
for all the rings \(C^{C_2}\) that occur.  The fine resolution
proves the assertion for \(H=1\); the tame case \(H=C_3\)
follows from \cite[Lemma 6.8]{CNS24}.  Away from supersingular
points the ordinary and cusp descriptions above apply.
Hence every actual \(\mathcal Y_{8M}\), \(M>1\) odd, has
rational singularities.  For \(M=1\) the generic quotient
has genus zero and the same smooth cusp, so both differential
lattices vanish and Proposition 6.2 gives the assertion.
We have proved, uniformly in \(M\), the identifications
\begin{equation}\label{two:Picard-comparisons}
 \operatorname{Pic}^0_{X_0(8M)_R/R}\simeq\mathcal J_0(8M)^0,
 \qquad
 \operatorname{Pic}^0_{\mathcal Y_{8M}/R}\simeq
                                      \mathcal J(\mathcal Y_{8M})^0.
\end{equation}

\subsection{A global residue lift at the actual old level}
\label{two:residue-lift}

Return to \(\gamma=8g\) in~\eqref{two:raw-top-vanishing}.
The fine restriction \(\beta\) is holomorphic.  At a tame
stabilizer of order \(e\), the differential order formula
\(\operatorname{ord}_{\rm up}=e\operatorname{ord}_{\rm down}+e-1\)
implies that its descended restriction is holomorphic.
At a wild \(C_2\) stabilizer, the different exponent is two,
by~\eqref{two:wild-different}.  Thus
\[
          \operatorname{ord}_{\rm up}(\beta)
                    =2\operatorname{ord}_{\rm down}(\beta)+2.
\]
The descended \(\beta\) has at most a simple pole at such a
point.  It is holomorphic everywhere else, including at cusps.
Conversely, a simple pole at one of these coarse wild points
pulls back to a holomorphic fine differential.

Put \(\mathcal Z=X_0(2M)_R\).  Its special fibre is reduced
and nodal, with two smooth normalized tame components and the
supersingular points paired between them.  This assertion at
depth one includes the prime two; see \cite[\S9.7, p.~288]{BLR90}.
We include the local wild check.  The fine node is
\(R[[u,v]]/(uv+2)\).  Its completed quotient by the effective
\(C_2\) is independent of the odd marking, and each such
subgroup is realized by a cyclic 5-marking, as in
\eqref{two:completed-pair}.  The curve \(X_0(10)\) has genus
zero, two normalized \(\mathbf P^1\) components, and one
supersingular gluing point.  To see the last assertion, the
six cyclic 5-subgroups form a transitive \(A_4\)-orbit:
an order-four elliptic automorphism has two eigenlines on
\(E_{\rm ss}[5]\), giving effective stabilizer \(C_2\) and
orbit size \(12/2=6\).  The normalization genus formula
then shows that the local normalization quotient has length one.
A reduced two-branch curve singularity with this value is a node: its subring in the
two normalization power-series rings already lies in the
codimension-one ring of pairs with equal constant term,
and equality of codimensions makes the two rings equal.
Thus the wild quotient is nodal for every \(M\).  A tame
branch-preserving quotient of a node is again nodal, as
one sees by taking separate invariant branch parameters.
The other points are smooth.

Keep \(\beta\) on the normalized component reached separably
by \(A_1,A_2\).  Its residues sum to zero by the residue
theorem.  On the other normalized component choose a
meromorphic differential \(\beta'\), with at most simple
poles at the paired supersingular points, whose residues
are the negatives of the corresponding residues of
\(\beta\).  Such a differential exists: the residue
sequence for a smooth proper curve maps
\(H^0(\Omega^1(D))\) onto the vectors of residues with sum
zero.  Its only obstruction is precisely the sum just
computed.  At a nonwild point the required residue is
zero, so \(\beta'\) is holomorphic there.
The pair \((\beta,\beta')\) satisfies the opposite-residue
condition at every node, hence is a Rosenlicht
differential on \(\mathcal Z_k\).

By Lemma~\ref{prelim:rosenlicht-lift}, it lifts to
\begin{equation}\label{two:kappa}
                   \kappa\in H^0(\mathcal Z,\omega_{\mathcal Z/R}).
\end{equation}
The lifting mechanism uses
cohomological flatness and relative duality.  The special
curve is reduced, proper, and connected, with a smooth
cusp; its only global functions are constants.
Consequently \(H^1(\mathcal Z,\calO)\) is torsion-free and
relative duality gives \(H^1(\mathcal Z,\omega)=R\).
The reduction sequence for \(\omega\) then makes
\(H^0(\mathcal Z,\omega)\to H^0(\mathcal Z_k,\omega)\)
surjective.

Use the actual degeneracy map
\[
 b_4:X_0(8M)\longrightarrow X_0(2M),\qquad \tau\longmapsto4\tau.
\]
In the fine coordinates its old parameters are
\begin{equation}\label{two:old-parameters}
                         u=w,\qquad v=y(w+y),\qquad uv=-2.
\end{equation}
On \(A_1,A_2\) it maps separably with degree one to the
first old component.  On \(A_3\), the surviving coordinate
is \(u=t^2\), and on \(A_4\) it is \(v=t^4\); these are
relative Frobenius and its square.  Thus, as rational
differentials on the normalized special fibre,
\begin{equation}\label{two:kappa-restrictions}
                  b_4^*\kappa=(\beta,\beta,0,0).
\end{equation}
The zero restrictions do not depend on the holomorphic
part chosen in \(\beta'\).  The equalities hold also on
the coarse normalizations, since they hold at their
generic ordinary points with the actual modular maps.

Both \(8g\) and \(b_4^*\kappa\) are canonical on the
original normal coarse model \(\mathcal X\).
The special fibre is reduced: its fine completed equation
is the product of the four distinct factors in
\eqref{two:elimination}, and its generic component
multiplicities are all one.  Normality makes the total
surface Cohen--Macaulay, so the special fibre has no
embedded associated points.  Alternatively, for a
stabilizer quotient, \(A^H/(2)\) injects into \(A/(2)\),
because invariance of \(2a\) implies invariance of \(a\)
in a torsion-free ring.  This also proves reducedness
for the diagonal quotient.

Equations~\eqref{two:raw-top-vanishing} and
\eqref{two:kappa-restrictions} now show that
\begin{equation}\label{two:eta}
        \eta=\frac{8g-b_4^*\kappa}{2}
                   \in H^0(\mathcal X,\omega_{\mathcal X/R}).
\end{equation}
Indeed, their difference has order at least one along
each multiplicity-one special component; after division
by two it is regular at every height-one point.
Reflexivity of the canonical sheaf gives global
regularity.
Write \(\kappa=h(q)dq/q\) at the old infinity cusp.
The differential pullback, including its scalar, is
\[
                    b_4^*\kappa=4h(q^4)\frac{dq}{q}.
\]
Hence
\begin{equation}\label{two:eta-q}
                  \eta=4g-2V_4\kappa,\qquad
                  i^*\eta=4i^*g .
\end{equation}
The second identity follows from newness, since
\(i^*b_4^*\kappa=0\).  All coefficients of the \(q\)-expansion
of \(\eta\) belong to \(2R\).  Its reduction therefore vanishes identically
on the normalized infinity component \(A_4\).

We will also need its precise fine poles at the other
branches.  Pull \(\kappa\) back to the fine old node and
write
\[
                 \kappa=K(u,v)\Omega_0,\qquad \Omega_0=du/u.
\]
Both normalized special restrictions are holomorphic
there: at a wild point this follows from the different
exponent two and the simple-pole bound above.  Consequently
\(K\in(u,v)\).  Choose \(L_0,M_0\) in the old node ring
with \(K=uL_0+vM_0\), and evaluate them below using
\eqref{two:old-parameters}.  Matching the first
restriction to \(-F_2(0,s)ds\) gives the exact relation
\[
                          F_2+L_0=yH_0,\qquad H_0\in D,
\]
because \(D/(y)=k[[w]]\).
Differentiating the two actual nonbacktracking equations
gives
\[
 b_4^*\Omega_0=(w+2y)(2z+x)\Omega_A,\qquad
                       y(2z+x)=2(yz-1).
\]
Substitution in~\eqref{two:eta}, without dropping the
second old component, yields the integral identity
\begin{equation}\label{two:eta-exact}
 \frac{\eta}{\Omega_A}
  =w^2H_0-zw^2L_0-wyL_0(2z+x)
               -(w+y)M_0(w+2y)(yz-1).
\end{equation}
One may verify it without division in the local ring:
use \(F_2=yH_0-L_0\), \(x=w(w+y)\), and
\(y=z(z+x)\), multiply by two, and subtract the numerator
in~\eqref{two:eta}.  The resulting polynomial is
\[
        (2+xy)(H_0w^2+M_0w^2+3M_0wy+2M_0y^2),
\]
which vanishes.  Modulo two,~\eqref{two:eta-exact}
simplifies to
\begin{equation}\label{two:eta-mod2}
                  \eta/\Omega_A=w^2(H_0-zL_0)+xM_0(1-yz).
\end{equation}
On \(A_1,A_2\) both \(w^2\) and \(x\) have order at
least two.  On \(A_3\) we have \(w^2=t^4,x=0\);
on \(A_4\) we have \(w=x=0\).  Since the normalization
pole of \(\Omega_A\) has order four, this proves
\begin{equation}\label{two:eta-poles}
 \begin{array}{c|c}
  A_1,A_2&\text{poles of order at most two}\\
  A_3&\text{holomorphic}\\
  A_4&\text{identically zero}.
 \end{array}
\end{equation}
In particular the term involving \(M_0\), coming from
the second old branch through a divided Frobenius
pullback, has been retained explicitly.

\subsection{The cotangent annihilator at nonwild points}
\label{two:nonwild-annihilator}

For a proper reduced curve, the normalization units
sequence is
\[
 H^0(\calO_{\mathcal X_k^\nu}^{\times})
 \longrightarrow
 \prod_P \bigl(\widetilde{\calO}_P^\times/\calO_P^\times\bigr)
 \longrightarrow \operatorname{Pic}^0(\mathcal X_k)
 \longrightarrow
 \prod_j\operatorname{Pic}^0(\mathcal X_{k,j}^\nu)
 \longrightarrow0 .
\]
The units on each normalized proper component are
constants.  They affect only the constant-unit torus.
They impose no relation on the positive-jet unipotent
groups.  Thus the unipotent radical is the product
\begin{equation}\label{two:global-U}
                           U_{\mathcal X}=\prod_P U_{\mathcal X,P}.
\end{equation}
The same is true for \(\mathcal Y\).  A homomorphism
\(\Ga\to\operatorname{Pic}^0\) has zero image in the
abelian quotient and in the torus quotient, and hence
lands in this product.  We will apply this to the
actual special homomorphism from
\(\mathcal E_k^0=\Ga\), since \(E\) has additive
reduction at conductor depth three.

At a point with trivial effective stabilizer, the
completed special ring is
\[
 \overline A=k[[z,w]]/
                   \bigl(zw(w+z^2)(z+w^2)\bigr).
\]
Its conductor in the four normalization rings has
order four on every branch: for instance the product
of the other three branch equations restricts to
order \(1+2+1=4\) on \(A_1\), and similarly on the
others.  Modulo this conductor the normalization has
dimension \(16\).  The image of \(\overline A\) has
the following basis:
\begin{equation}\label{two:jet-basis}
                         1,z,w,z^2,zw,w^2,z^3,w^3.
\end{equation}
To check the assertion, substitute the four
parametrizations~\eqref{two:branches} and reduce
modulo the fourth powers of the branch parameters.
These eight vectors are independent.  Every monomial
not displayed either has order at least four on
each branch, or has the same four truncated
restrictions as a combination of the displayed
ones.  In particular \(z^2w\) and \(zw^2\) have
zero truncated restrictions, and mixed monomials
of higher degree do also.
Thus the normalization quotient has dimension \(16-8=8\).
After removal of the three-dimensional constant torus, the local
unipotent group has dimension five.

Multiplying by units from \(\overline A\) gives a
unique representative for its class of the form
\begin{equation}\label{two:fine-units}
 \bigl(1,\ 1+as+ps^2+cs^3,\ 1+bt+qt^2,\ 1\bigr).
\end{equation}
Here is an explicit elimination procedure, also
explaining uniqueness.  First remove the series on
\(A_1\) and \(A_4\) by units in \(w\) and \(z\);
their truncated restrictions at those two branches
form triangular bases.  The remaining degree-three
coefficient on \(A_3\) is removed with the unit in
\(zw\).  The five coefficients left in
\eqref{two:fine-units} are complementary to the
eight-dimensional space in~\eqref{two:jet-basis},
after constants are removed, so no further
identification is possible.

Multiplying the four branch series and performing
the same elimination gives
\[
 \begin{aligned}
 a''&=a+a',& b''&=b+b',\\
 p''&=p+p'+aa',&q''&=q+q'+bb',\\
 c''&=c+c'+ap'+pa'+bq'+qb'.
 \end{aligned}
\]
For the last line, the product on \(A_3\) first has
cubic term \(bq'+qb'\); the unit in \(zw\) removes
that term and adds it to the cubic term on \(A_2\).
In particular
\begin{equation}\label{two:fine-two}
                    [2](a,b,p,q,c)=(0,0,a^2,b^2,0).
\end{equation}
The reduced subgroup killed by two is therefore
\(a=b=0\).  The image of every homomorphism from
\(\Ga\) lies in that reduced subgroup, since
\(\Ga\) is reduced and is itself killed by two.
Its tangent vectors have normalization
representatives
\[
                 (0,\ ps^2+cs^3,\ qt^2,\ 0).
\]
The canonical cotangent pairing is the sum of the
branch residues of their products with a
differential.  The bounds~\eqref{two:eta-poles}
make each such residue zero.  Thus \(\overline\eta\)
annihilates the tangent image of any \(\Ga\) at a
point with trivial stabilizer.

For an effective stabilizer \(C_3\), pull back to the
fine local cover.  Pullback followed by norm is
multiplication by three, and the residue pairing
upstairs is three times the pairing downstairs.
The pulled-back additive image is still contained
in the reduced two-torsion described above.
The fine residue pairing vanishes, and three is a
unit in \(k\).  This proves the same annihilator
statement at every nonwild point.

\subsection{The cotangent annihilator at wild points}
\label{two:wild-annihilator}

If \(M\) has a prime factor congruent to \(3\pmod4\),
all effective stabilizers are odd
\cite[Lemma 6.9]{CNS24}, so the preceding subsection
already applies everywhere.  We may therefore assume
that \(M>1\) and every prime factor of \(M\) is
congruent to \(1\pmod4\).
We first obtain a factorization on the original
elliptic curve.  Choose an odd integer \(a\) with
\(a^2\equiv-1\pmod M\), and put
\[
       b=-\frac{a^2+1}{2M},\qquad
       h=\begin{pmatrix}a&b\\2M&-a\end{pmatrix}.
\]
The integer \(b\) is odd, because \(a^2+1\equiv2
\pmod8\).  The matrix \(h\) belongs to
\(\Gamma_0(2M)\), has determinant one and trace zero,
and represents the diagonal coset in the quotient
\(\F_2^2\) of~\eqref{two:middle-cover}.
Its fixed point in the upper half-plane gives a
fixed point of \(\sigma\) on the generic source.
Thus the degree-two map
\(\rho:X_0(8M)\to Y_{8M}\) is ramified.

It follows that
\(\rho^*:J(Y_{8M})\to J_0(8M)\) is injective.
Indeed, a nontrivial element of its kernel would be
a nontrivial line bundle of order two whose
associated étale double cover of \(Y_{8M}\) becomes
trivial on \(X_0(8M)\).  The degree-two map would
then factor through that étale double cover, and
the equal degrees would make the factor an
isomorphism, contrary to ramification.
Since \(\sigma i=i\), the connected image of \(i\)
lies in the identity invariant abelian subvariety,
which is the image of \(\rho^*\).  Hence there is
an actual homomorphism
\begin{equation}\label{two:actual-factorization}
                     j:E\longrightarrow J(Y_{8M}),
                            \qquad i=\rho^*j .
\end{equation}
Néron functoriality extends this factorization
integrally, and~\eqref{two:Picard-comparisons}
identifies its special fibre with the actual
Picard pullback.  Equation~\eqref{two:global-U}
puts \(j_k(\Ga)\) in the product of the local
unipotent groups \(U_{\mathcal Y,P}\).

\begin{lemma}\label{two:wild-local}
 For an effective \(C_2\) completed pair
 \((A^{C_2},C^{C_2})\) as in
 \eqref{two:completed-pair}, a canonical special
 differential on the source that vanishes on one
 normalized branch annihilates
 \[
             \Lie(\rho^*:U_{\mathcal Y,P}\to U_{\mathcal X,P}).
 \]
\end{lemma}
\begin{proof}
We first work on the actual coarse level-\(40\)
curves.  The tame curve \(X_0(5)_k\) is
\(\mathbf P^1\), and the transitive action on its
six supersingular cyclic markings was proved in
Subsection~\ref{two:residue-lift}.  Hence the
actual special fibre \(X_0(40)_k\) has four
normalized \(\mathbf P^1\) components, all meeting
over one singular point, and no other singular
point.  Each component has multiplicity one.
Its genus is three, so the normalization units
sequence has local constant torus \(\Gm^3\)
and local unipotent dimension three.  The four
global component constants kill exactly that
torus.  Therefore
\[
                    \operatorname{Pic}^0(X_0(40)_k)=U_{\mathcal X,P}.
\]
Similarly, \(\mathcal Y_{40,k}\) has two
normalized \(\mathbf P^1\) components and a
single singular point.  Its genus is one, so
its connected Picard group is its
one-dimensional local unipotent group, identified
with the additive reduction of~\eqref{two:E40}
by~\eqref{two:Picard-comparisons}.

Duality identifies the full dual of
\(\Lie U_{\mathcal X,P}\) with
\(H^0(X_0(40)_k,\omega)\).  The local expression
of the pairing is
\begin{equation}\label{two:local-residue-pairing}
                 ([f_j],\alpha)\longmapsto
                              \sum_j\operatorname{Res}(f_j\alpha_j).
\end{equation}
The tangent space of \(U_{\mathcal X,P}\) is
the positive-jet quotient of the normalization.
Two local canonical differentials give the same
functional on this tangent space if and only if
their difference has at most simple poles on
every branch.  To check both implications,
test~\eqref{two:local-residue-pairing} on each
individual positive monomial \(t_j^n\), \(n\geq1\).
The resulting residues recover precisely the
coefficients of \(t_j^{-n-1}dt_j\), that is, all
principal parts of order at least two.

Let \(\alpha\) be a local canonical differential
vanishing on a chosen branch.  There is a unique
global canonical \(\alpha_0\) inducing the same
functional on \(\Lie U_{\mathcal X,P}\).
Their difference has at most simple poles.
On the chosen branch, \(\alpha_0\) therefore has
at most a simple pole at its one singular point.
The residue theorem on this normalized
\(\mathbf P^1\) makes that residue zero.
The restriction is holomorphic, and hence zero.

Suppose first that the chosen branch is the
infinity branch.  Lift \(\alpha_0\) to a global
canonical differential on \(X_0(40)_R\).
Such a lift exists by relative duality and
base change: the reduced connected special
fibre has \(H^0(\calO)=k\), so \(H^1(\omega)=R\)
and reduction on \(H^0(\omega)\) is surjective.
Its canonical lattice is \(L_{40}\) by
Subsection~\ref{two:forty}.  Since the special
restriction at infinity is zero, this lift has
\(q\)-expansion whose coefficients all belong to \(2R\),
and hence belongs to \(2S_{40}\).

Let \(i_0=\rho_{40}^*:E_{40}\to J_0(40)\).
The exact quotient~\eqref{two:elliptic-quotient}
and the trace--pullback identity give
\[
 i_0^*(F\,dq/q)=i_0^*(V\,dq/q)=0,\qquad
                       i_0^*(G\,dq/q)=2\omega_{40}.
 \]
The first two equalities also follow from the
anti-invariance of their differential lines
under \(\sigma\); the third is the degree-two
trace of the pulled-back differential
\(\omega_{40}\).  By~\eqref{two:modular-basis},
\[
 i_0^*\eta_0=\omega_{40},\qquad
 i_0^*(x\eta_0)=0,\qquad
 i_0^*(x^2\eta_0)=\omega_{40}.
\]
Consequently
\[
                           i_0^*(2S_{40})\subseteq2R\omega_{40}.
\]
The reduction of the lifted \(\alpha_0\) therefore
annihilates the special tangent image of
\(\rho_{40}^*\); so does \(\alpha\), since their
functionals are the same.

The assertion holds for any chosen branch.
The actual deck transformations exchange the
two members of each paired set, and Fricke
exchanges the two paired sets.  Fricke conjugates
\(\mathsf{s}\) to \(\mathsf{t}\), hence normalizes \(\sigma\).
These transformations descend to the diagonal
quotient and commute with its Picard pullback
in the corresponding square.  They act
transitively on the four branches and transport
the proved assertion to every one of them.

Finally, \eqref{two:completed-pair} identifies
the whole completed source--target pair for
every effective wild point with the level-\(40\)
pair, after an unramified extension and a
conjugacy of the \(C_2\) stabilizer.  The proof
there established the map as well as the two
rings.  Normalization, the positive-jet
quotient, and residue pairing are functorial
under this identification.  The just-proved
annihilator therefore transports to every
odd \(M\), proving the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{two:depth-three}]
The case \(M=1\) has \(X_0(8)\) of genus zero,
so there is no elliptic quotient to consider.
For \(M>1\), start with any \(g\in S\) and make
the odd projection defined at the beginning of this section.
It preserves \(i^*g\).  The highest-term
argument gives the canonical \(8g\), and the
global residue lift constructs the canonical
\(\eta\) satisfying~\eqref{two:eta-q}.
Via~\eqref{two:Picard-comparisons}, the reduction
of \(i\) is an actual homomorphism from
\(\mathcal E_k^0=\Ga\) to the special Picard
group.  Its image lies in the local unipotent
product~\eqref{two:global-U}.

At nonwild points,
Subsection~\ref{two:nonwild-annihilator} shows
that \(\overline\eta\) annihilates the relevant
tangent image.  If wild points occur, the
factorization~\eqref{two:actual-factorization}
reduces their contribution to the local images
of \(U_{\mathcal Y,P}\).  The differential
\(\overline\eta\) vanishes on the normalized
infinity component by~\eqref{two:eta-q}.
That component passes through every
supersingular gluing point.
Lemma~\ref{two:wild-local} therefore annihilates
each wild contribution.  The component
constants contribute only to a torus, whose
tangent is absent from the image of \(\Ga\);
no further term remains.

Thus \(i^*\eta\) has zero reduction as an
invariant differential on \(\mathcal E^0\):
\[
                         i^*\eta\in2R\omega_E.
\]
By~\eqref{two:eta-q}, this says
\(4i^*g\in2R\omega_E\), or
\(2i^*g\in R\omega_E\).  Faithfully flat
unramified descent gives the assertion over
\(\Z_2\).  The lattice identity of
Lemma~\ref{prelim:lattice} gives the stated
valuation bound.
\end{proof}

\subsection{An exact coefficient certificate}\label{two:certificate}

We specify all arithmetic needed for
\eqref{two:square-identity} and~\eqref{two:weight16},
so that the modular equations used in the proof can
be reproduced without a modular-forms database.
Expand
\[
 F=q\prod_{n\geq1}(1-q^{2n})^2(1-q^{10n})^2,\qquad
 V(q)=F(q^2),\qquad G=\sum_{n\geq1}a_nq^n.
\]
The coefficients of \(G\) are determined by
\(a_1=1\), multiplicativity for relatively prime
arguments, \(a_2=0,\ a_5=1\), and
\[
 a_{\ell^e}=
 \begin{cases}
 a_\ell a_{\ell^{e-1}}-\ell a_{\ell^{e-2}},
                                      &\ell\nmid10,\ e\geq2,\\
 a_\ell^e,                            &\ell\mid10.
 \end{cases}
\]
For a good odd prime, counting points on
\eqref{two:E40} gives
\[
        a_\ell=-\sum_{x\in\F_\ell}
                           \left(\frac{x^3-7x-6}{\ell}\right).
\]
The value \(a_5=1\) follows also from split
multiplicative reduction: the cubic modulo five
has double root \(3\), simple root \(4\), and
square tangent coefficient \(3-4=4\).
Additive reduction gives \(a_2=0\).
Here are all required prime coefficients through \(100\):
\[
\begin{array}{c|rrrrrrrrr}
\ell&2&3&5&7&11&13&17&19&23\\ \hline
a_\ell&0&0&1&-4&4&-2&2&4&4\\[2pt]
\ell&29&31&37&41&43&47&53&59&61\\ \hline
a_\ell&-2&-8&6&-6&-8&4&6&-4&-2\\[2pt]
\ell&67&71&73&79&83&89&97&&\\ \hline
a_\ell&8&0&-6&0&-16&-6&-14&&
\end{array}
\]
The following integer-arithmetic program performs the two finite
comparisons.  Lists are coefficient vectors modulo \(q^{101}\).
The program computes the prime coefficients from the cubic.
The two printed lists of nonzero residual
coefficients are both empty, in fact through
degree \(100\), exceeding the necessary bounds.
\begingroup\small
\begin{verbatim}
B = 100
one = [1] + [0]*B
def lin(*terms):
    return [sum(c*a[n] for c,a in terms)
            for n in range(B+1)]
def mul(a,b):
    c = [0]*(B+1)
    for i,ai in enumerate(a):
        if ai:
            for j in range(B+1-i):
                c[i+j] += ai*b[j]
    return c
def power(a,e):
    r = one[:]
    while e:
        if e % 2:
            r = mul(r,a)
        a = mul(a,a)
        e //= 2
    return r
def deriv(a):
    return [n*a[n] for n in range(B+1)]

F = [0,1] + [0]*(B-1)
for step in (2,10):
    for n in range(step,B+1,step):
        h = one[:]
        h[n] = -1
        F = mul(F,mul(h,h))
V = [F[n//2] if n % 2 == 0 else 0
     for n in range(B+1)]
primes = [p for p in range(2,B+1)
          if all(p % d for d in range(2,p)
                 if d*d <= p)]
ap = {}
for p in primes:
    if p == 2:
        ap[p] = 0
    elif p == 5:
        ap[p] = 1
    else:
        def chi(v):
            r = pow(v % p,(p-1)//2,p)
            return -1 if r == p-1 else r
        ap[p] = -sum(chi(x**3-7*x-6)
                     for x in range(p))
expected = [0,0,1,-4,4,-2,2,4,4,-2,-8,6,
            -6,-8,4,6,-4,-2,8,0,-6,0,-16,-6,-14]
assert [ap[p] for p in primes] == expected

def coefficient(n):
    result = 1
    for p in primes:
        e = 0
        while n % p == 0:
            n //= p
            e += 1
        if not e:
            continue
        if p in (2,5):
            result *= ap[p]**e
        else:
            prev,cur = 1,ap[p]
            for j in range(2,e+1):
                prev,cur = cur,ap[p]*cur-p*prev
            result *= cur
    assert n == 1
    return result
G = [0] + [coefficient(n) for n in range(1,B+1)]
A = lin((1,G),(-1,F))
W = lin((2,V))
bracket = lin((1,mul(deriv(A),V)),
              (-1,mul(A,deriv(V))))
R4 = lin((1,power(G,2)),(-1,power(F,2)),
         (-4,power(V,2)))
R16 = lin((16,mul(power(A,2),power(bracket,2))),
          (-1,power(A,8)),
          (-8,mul(power(A,6),power(W,2))),
          (2,mul(power(A,4),power(W,4))),
          (-8,mul(power(A,2),power(W,6))),
          (-1,power(W,8)))
assert all(c == 0 for c in R4[:25])
assert all(c == 0 for c in R16[:97])
print([(n,c) for n,c in enumerate(R4) if c])
print([(n,c) for n,c in enumerate(R16) if c])
\end{verbatim}
\endgroup
All factors beyond the displayed truncation
begin too late to affect these coefficients.
The genus and holomorphic weight computations
in Subsection~\ref{two:forty}, together with
the bounds \(4\cdot72/12=24\) and
\(16\cdot72/12=96\), turn these finite
coefficient identities into identities of
modular forms.  Thus the certificate proves
the two equations used in the integral
model computation.

\end{document}